\documentclass[11pt,a4paper]{amsart}
\newcommand{\topic}{Asymmetric Spin Clocks}
\newcommand{\romanid}{III}
\newcommand{\papertitle}{Asymmetric Spin Clocks}
\usepackage{amssymb,mathtools}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmr.tex}
\fi
\usepackage{microtype,booktabs,tabularx,capt-of,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={\papertitle},pdfauthor={Leoveanu-Condrei Claudiu},
  pdfsubject={Gap amplification for local Hamiltonians: \topic},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\calclayout
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\proofref}[1]{\unskip\enspace{\normalfont\small\hyperref[#1]{\mbox{(Proof, p.~\pageref*{#1}.)}}}}

\newcommand{\id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\D}{\mathcal D}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\DeclareMathOperator{\ran}{ran}

\definecolor{ink}{HTML}{182D40}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{9A401B}
\definecolor{slate}{HTML}{42586A}
\colorlet{leftface}{sea}
\colorlet{rightface}{rust}
\newcommand{\platehead}[2]{%
  \clearpage\pdfbookmark[2]{#2}{#1}
  \noindent{\sffamily\bfseries\small\color{sea}PROOF MAP\hfill\romanid\enspace/\enspace\MakeUppercase{\topic}}\par
  \vspace{4pt}\noindent{\Large\bfseries\color{ink}#2}\par\medskip}
\newcommand{\applink}[1]{\hyperref[#1]{\textsf{\bfseries\ref*{#1}}\,\textsf{p.\,\pageref*{#1}}}}
\newenvironment{mapindex}{\par\medskip\noindent
  \begin{minipage}{\linewidth}\small\sffamily
  \color{ink}\renewcommand{\arraystretch}{1.13}
  \begin{tabular*}{\linewidth}{@{}p{.115\linewidth}@{\extracolsep{\fill}}lp{.115\linewidth}l@{}}
  \toprule
  \multicolumn{4}{@{}l}{\textbf{Technical appendices}}\\[2pt]}
  {\bottomrule\end{tabular*}\end{minipage}}
\tikzset{
  route/.style={-{Stealth[length=2.2mm]},line width=.85pt,draw=ink!75},
  note/.style={font=\small\sffamily,align=center,text=ink},
  labeltext/.style={font=\small\sffamily\bfseries,text=ink,align=center},
  branch/.style={draw=sea!45,fill=sea!4,inner sep=5pt,align=center,
    text width=6.55cm,font=\small,text=ink},
  wide/.style={branch,text width=14.05cm},
  charge/.style={draw=rust!55,fill=rust!4}
}

\hypersetup{pdfsubject={A normalized promise gap for the local Hamiltonian problem}}
\usetikzlibrary{decorations.pathreplacing}
\newcommand{\swap}{\mathrm{SWAP}}
\newcommand{\phys}{\mathrm{phys}}
\newcommand{\cnot}{\mathrm{CNOT}}
\newcommand{\tof}{\mathrm{Toffoli}}
\newcommand{\inlen}{L_{\mathrm{in}}}

\newcommand{\Q}{\mathbb Q}

\title{Asymmetric Spin Clocks}
\author{Leoveanu-Condrei Claudiu}
\date{}
\thanks{\copyright\ 2026 Leoveanu-Condrei Claudiu. Article and figures:
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\begin{document}
\pdfbookmark[0]{\papertitle}{title}
\begin{abstract}
We map an $N$-gate bounded-error QMA verifier to a five-local qubit
Hamiltonian with promise gap $\Theta(1/(N^2H^5))$ in ground energy
per check, where $H=1+\ceil{\log_2 N}$. At fixed locality this improves
on the $\Theta(N^{-3})$ unary Feynman--Kitaev benchmark by a factor
of $\Theta(N/H^5)$ in the original gate count. We reuse one bank per
depth. Two spin arrays advance each layer, but only one controls gates.
A signed midpoint correction extends the energy lower bound to all
physical states.
The deterministic polynomial-time reduction prints $\Theta(N^2H^2)$
equally weighted positive contractions with rational complex entries
on $O(NH)$ qubits. One qubit occurs in a constant fraction of the list.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:question}

In a unary Feynman--Kitaev history, disagreement between the endpoints
can spread over $\Theta(N)$ transitions. The promise gap is of order
$N^{-2}$ in the sum. Taking the mean over the checks costs another
factor of $N$. Can a five-local clock reduce that loss?

We visit the same physical layer many times but pay for it only once
per child and direction. Even if every gate uses the same wire, we can
parallelize the \emph{movement} of data. We route the wires needed by
each half of the computation into a smaller bank. Both halves reuse
that bank and its clock arrays.

Consider a layer of $r$ disjoint gates on at most two qubits each.
We use two arrays of $r$ flags with Pauli sums $Y_A,Y_B$ and put
$T=Y_A+Y_B$. Each flag in $A$ controls one gate. A term of $T^2$
can couple two such flags and hence two work gates.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,>=Stealth,
  flag/.style={circle,draw=ink!65,fill=white,inner sep=0pt,minimum size=5.1mm,text=ink},
  wire/.style={line width=.42pt,draw=slate!43},
  active/.style={line width=1.5pt,line cap=round}]
\foreach \s/\title/\tone/\arity in
  {0/Symmetric square $T^2$/rust/7,7.55/Asymmetric product $Y_B T$/sea/5}{
 \begin{scope}[xshift=\s cm]
 \node[labeltext] at (3.3,3.54) {\title\quad\textcolor{\tone}{\arity{} qubits}};
 \foreach \i/\x/\y in {1/1.03/1.96,2/3.3/2.29,3/5.57/1.96}{
   \coordinate (a\i) at (\x,\y);
   \coordinate (b\i) at (\x,{2.48-\y});
 }
 \foreach \i in {1,2,3}{
   \foreach \j in {1,2,3}{\draw[wire] (a\i)--(b\j);}
 }
 \draw[wire] (b1)--(b2)--(b3)--cycle;
 \ifdim\s pt=0pt
   \draw[wire] (a1)--(a3)--(a2);
   \draw[active,rust] (a1)--(a2);
 \else
   \draw[active,sea] (a2)--(b3);
 \fi
 \foreach \i in {1,2,3}{
   \def\hue{slate!55}
   \ifnum\i=2 \def\hue{\tone}\fi
   \ifdim\s pt=0pt \ifnum\i=1 \def\hue{rust}\fi\fi
   \foreach \dx in {-.19,.19}{
     \draw[\hue] (a\i) -- ($(a\i)+(\dx,.65)$);
     \fill[\hue] ($(a\i)+(\dx,.65)$) ++(-.083,-.083) rectangle ++(.166,.166);
   }
   \node[flag,draw=\hue] at (a\i) {$A_{\i}$};
   \node[flag] at (b\i) {$B_{\i}$};
 }
 \ifdim\s pt=0pt
    \node[flag,draw=rust,fill=rust!9] at (a1) {$A_1$};
    \node[flag,draw=rust,fill=rust!9] at (a2) {$A_2$};
 \else
    \node[flag,draw=sea,fill=sea!9] at (a2) {$A_2$};
    \node[flag,draw=sea,fill=sea!9] at (b3) {$B_3$};
 \fi
 \end{scope}
}
\end{tikzpicture}
\captionof{figure}{Excerpts for $r\ge4$. Circles are flags, squares are
work qubits. Each count includes one stage qubit not shown.}
\label{fig:pairs}
\end{center}

The product $Y_BT$ removes all $A$--$A$ edges. Each remaining pair
touches at most one work gate, so five qubits suffice. But $Y_BT$ can
have negative energy: at width four, Pauli $Y$ eigenvectors with
$Y_A=4$ and $Y_B=-2$ give $Y_BT/2=-2$. Exchanges between the arrays
restore positivity and vanish on symmetric flags before the gates act.
We group terms by flag pair and scale by $1/r^2$. The resulting norm
bounds sum to eight at every width (\S\ref{sec:prices}).

\clearpage
\section{Main theorem and prior work}\label{sec:result}

An instance is a unitary verifier with $N\ge1$ gates from Hadamard,
$T_{\mathrm{gate}}=\operatorname{diag}(1,e^{\mathrm i\pi/4})$, controlled NOT, $X$ and
Toffoli. Each input wire is fixed to zero, fixed to one or part of an
arbitrary joint witness. Acceptance is outcome one on a designated output
wire. Write $p$ for the maximum acceptance probability and set
\[
 H=1+\ceil{\log_2 N}.
\]
The gate count precedes compilation and padding. Appendix~\ref{sec:compiler}
specifies the binary input.

A check $h_i$ specifies an ordered tuple of distinct qubits and a local
matrix, extended by identity. The tuple fixes the order of the tensor
factors; its site numbers need not be increasing. Count repetitions in
both the length $m$ of the list and the number of occurrences incident
to a qubit. Write
\[
 K=\frac1m\sum_{i=1}^m h_i,\qquad e(K)=\lambda_{\min}(K).
\]

\begin{theorem}[Asymmetric spin clock]\label{thm:main}
One deterministic algorithm, polynomial in the input bit length, writes
an explicit uniform list of checks $0\preceq h_i\preceq\id$ on at most
five qubits each, with entries in $\Q+\mathrm i\Q$, and rational thresholds
$0\le A<B\le1$. For every verifier,
\[
 \begin{aligned}
 p\ge 2/3&\quad\Longrightarrow\quad
      \langle\psi,K\psi\rangle\le A &&\text{for some unit vector }\psi,\\
 p\le 1/3&\quad\Longrightarrow\quad
      \langle\psi,K\psi\rangle\ge B &&\text{for every unit vector }\psi .
 \end{aligned}
\]
Uniformly in the verifier,
\[
  B-A=\Theta\!\left(\frac1{N^2H^5}\right),\qquad
  m=\Theta(N^2H^2).
\]
The maximum incidence is $\Theta(N^2H^2)$. The list uses $O(NH)$ qubits
and the entire output takes $O(N^2H^3)$ bits. For $N\ge 2^{69}$,
\[
 B-A>\frac{1}{120N^3}.
\]
Moreover, $N^3(B-A)$ eventually exceeds every fixed factor.
\proofref{proof:main}
\end{theorem}

The NO bound ranges over the full physical Hilbert space. One constant
suffices for all size and gap bounds at every $N\ge1$. Only the last
comparison needs a cutoff depending on the factor. A malformed string
gives one zero check on one qubit and thresholds $0,1/2$.

\subsection{The energy scale}
Write $S$ for the squared norm of a flat history transporting a unit
work vector and $R=R_+$ for the trial resistance (\S\ref{sec:path}).
Put $D=SR$. For $x>0$, write $[x]_2=\min\{2^j:j\in\Z,\ 2^j\ge x\}$.
We round $19/(8D)$ up to a multiple of $1/X_*$ to set the vacuum energy $c$:
\begin{equation}\label{eq:headline-scale}
 X_*=[32D]_2,\qquad c=\frac{1}{X_*}\ceil{\frac{19X_*}{8D}}.
\end{equation}
The raw Hamiltonian $F_{\phys}$ charges one for rejection at the output
position. With the path thresholds $A_0,B_0$ of Appendix~\ref{app:profiles}
and the list normalizer $Z$ of \S\ref{sec:prices}, we obtain
\begin{equation}\label{eq:printed}
 K=\frac{\id}{2}+\frac{F_{\phys}}{2Z},\quad
 A=\frac12+\frac{A_0}{2Z},\quad B=\frac12+\frac{B_0}{2Z},\quad
 B-A>\frac{17}{100SRZ}.
\end{equation}

\begin{theorem}[Variational ceiling]\label{thm:ceiling}
For every verifier, independently of $p$, the same algorithm gives
$S,R,Z>0$ and
\[
  0\le e(K)-\frac12\le\frac{c}{2Z}<\frac{\pi^2}{8SRZ}.
\]
\proofref{proof:ceiling}
\end{theorem}

\subsection{Comparison with earlier work}\label{sec:comparison}

The Feynman--Kitaev construction encodes successive configurations in a
history state~\cite{feynman,ksv,kkr}. We use the relative
normalization of~\cite{aav}. Bausch and Crosson prove an inverse-square lower
bound on the unary clock's unsatisfiability penalty in sum
units~\cite[Theorem~7]{bc}. Caha, Landau and Nagaj obtain an inverse-square
sum separation for a verifier whose error has already been
reduced~\cite[Theorem~1]{cln}.

Section~\ref{app:unary} uses the original $2/3,1/3$ promises without
repetition; see also \cite[Question~3.5]{gharibian}. With
$T_{\rm c}\ge N$ transitions and $m_0\ge2T_{\rm c}$ projectors the
unary mean gap certified there is
$1/[60m_0(T_{\rm c}+1)^2]\le1/(120N^3)$. The cutoff $2^{69}$ concerns
this guarantee, not the first crossing. Lemma~\ref{lem:unary-ceiling}
bounds the gap on NO inputs by $O(N^{-3})$ even after reweighting
the same projectors.

\begin{table}[!htb]
\caption{Two reductions of the same verifier. Each gap is the distance
between the thresholds for that output, in units of energy per check.}
\label{tab:prior}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
& Unary Feynman--Kitaev & Theorem~\ref{thm:main}\\
\midrule
Qubits per check & At most five & At most five\\
Normalized promise gap & $\Theta(N^{-3})$ & $\Theta(1/(N^2H^5))$\\
Occurrences & $\Theta(N)$ & $\Theta(N^2H^2)$\\
Maximum incidence (worst case) & $\Theta(N)$ & $\Theta(N^2H^2)$\\
Physical qubits & $O(N)$ & $O(NH)$\\
\bottomrule
\end{tabularx}
\end{table}

A work wire can occur in every unary transition. Here a stage qubit
occurs in a constant fraction of a much longer list.

We compare at the original gate count. Averaging disjoint copies changes
the output size without changing the mean gap~\cite[Appendix~B]{abn}.
The space-time domain-wall clock uses eight-local terms~\cite[\S3.2]{bt}.
The compressed clocks of~\cite[Theorem~3.1 and Proposition~3.2]{chls}
save qubits but allow polynomial coefficients for absolute thresholds.

\section{Technical overview: the price of a transition}\label{sec:overview}

A history of squared norm $S$ dilutes a unit boundary charge by $1/S$.
The resistance $R$ measures how cheaply the work vector can change
along the path. We test initialization at strength $[128/R]_2$ and
rejection at unit strength. The mean above the baseline is the raw
sum divided by $2Z$.

For the unary clock the history has $\Theta(N)$ positions, the links
have constant conductance and the mean divides the sum by $\Theta(N)$.
Here $S$ and $R$ rise to order $NH^2$ in exchange for $Z=\Theta(H)$.
The gain comes from distinguishing a physical interaction from a visit
to it. A layer of width $r$ contributes order $r$ to both path sums
on every visit. Its total interaction strength is bounded by an absolute
constant, paid once for each child and direction.

Why does the longer list not erase the gain? We print $k_i$ copies of
$\tfrac12(\id+\lambda B_i/k_i)$ for each signed piece $B_i$.
The copies contribute $k_i(\lambda/k_i)=\lambda$ times the piece
before the factor $1/2$. Thus the mean has divisor $2Z$ with
$Z=m/\lambda$, while every copy pays its half-identity.
Section~\ref{sec:prices} shows how to choose $k_i$ and $\lambda$.

The \hyperlink{proofmap.2}{proof map on p.~\pageref*{fig:map}} separates
these two savings. Register reuse reduces the number of physical layers.
The spin operator bounds the price of each layer independently of its width.

\platehead{proofmap}{Asymmetric spin clocks: construction and proof}
\noindent The clock visits a physical layer at many different times.
Visits determine the history mass and resistance. Only the stored
interactions enter the price of the list.
\par\medskip
\noindent\makebox[\linewidth]{%
\begin{tikzpicture}[x=1cm,y=-1cm]
\node[wide] (in) at (7.4,.64)
  {\textsf{\textbf{Verifier}}\quad $N$ gates,\quad $H=1+\ceil{\log_2N}$,\quad
   acceptance $p\ge 2/3$ or $p\le 1/3$\\[3pt]
   Rational gates change the acceptance probability by at most $4/10^5$
   on each input state.};
\node[branch,minimum height=2.15cm] (banks) at (3.68,2.96)
  {\textsf{\textbf{Shared banks}\quad\S\ref{sec:banks}}\\[3pt]
   Route only the touched wires.\\
   Store at most $151$ layers per depth.\\
   Total width over visits: $\Theta(NH^2)$.};
\node[branch,minimum height=2.15cm] (center) at (11.12,2.96)
  {\textsf{\textbf{Spin transfer}\quad\S\ref{sec:transfer}}\\[3pt]
   One flag array controls work.\\
   A width-$r$ center has total price $8$\\
   for $r^2+\binom r2$ signed pieces.};
\draw[route] (in.south -| banks) -- (banks);
\draw[route] (in.south -| center) -- (center);
\node[wide] (path) at (7.4,5.36)
  {\textsf{\textbf{Comparison path}\quad\S\ref{sec:path}}\qquad $S,R=\Theta(NH^2)$
   \qquad $D=SR$\\[3pt]
   The mass $S$ includes the minimizing mediators. The YES trial uses $R$;\\
   the NO bound uses $R_-\le10R/9$.};
\draw[route] (banks) -- (path.north -| banks);
\draw[route] (center) -- (path.north -| center);
\node[branch,minimum height=2.3cm] (yes) at (3.68,7.77)
  {\textsf{\textbf{Completeness}\quad\S\ref{sec:complete}}\\[3pt]
   Turn an initialized witness toward\\
   the accepting subspace.\\
   Raw energy $\le A_0\le 19/(50D)$.};
\node[branch,charge,minimum height=2.3cm] (no) at (11.12,7.77)
  {\textsf{\textbf{Soundness}\quad\S\ref{sec:soundness}}\\[3pt]
   Charge format errors from both ends.\\
   Compare the endpoint subspaces.\\
   Raw floor $B_0>A_0+17/(50D)$.};
\draw[route] (path.south -| yes) -- (yes);
\draw[route] (path.south -| no) -- (no);
\node[wide] (output) at (7.4,10.32)
  {\textsf{\textbf{Physical list}\quad\S\ref{sec:prices}}\qquad
   $K=\id/2+F_{\phys}/(2Z)$\qquad $Z=\Theta(H)$\\[3pt]
   One excitation gives the marked form. The correction controls the other sectors.\\
   Replication at scale $\lambda$ gives $m$ checks and divisor $Z=m/\lambda$.};
\draw[route] (yes.south) -- (output.north -| yes);
\draw[route] (no.south) -- (output.north -| no);
\node[branch,minimum height=2.32cm] (gap) at (3.68,13.07)
  {\textsf{\textbf{Promise gap}\quad Theorem~\ref{thm:main}}\\[3pt]
   $B-A>17/(100SRZ)$\\[3pt]
   $\Theta(1/(N^2H^5))$};
\node[branch,charge,minimum height=2.32cm] (cap) at (11.12,13.07)
  {\textsf{\textbf{Ceiling}\quad Theorem~\ref{thm:ceiling}}\\[3pt]
   The vacuum is a trial for every $p$.\\[3pt]
   $0\le e(K)-1/2<\pi^2/(8SRZ)$};
\draw[route] (output.south -| gap) -- (gap);
\draw[route] (output.south -| cap) -- (cap);
\end{tikzpicture}}
\begingroup\captionof{figure}{The same three quantities control the
promise and the variational ceiling. The width of a layer enters $S$
and $R$ linearly, while its contribution to the price before rounding
is bounded independently of width.}
\label{fig:map}\par\endgroup
\begin{mapindex}
\applink{sec:compiler}& Compiler and unary clock &\applink{sec:boundary}& Norm and endpoints\\
\applink{sec:spin}& Spin comparison &\applink{sec:physical}& Sectors and prices\\
\applink{sec:contact}& Contacts and slices &\applink{app:profiles}& Tests and ceiling\\
\applink{sec:traversal}& Traversal and leaf gates &\applink{sec:machine}& Bit cost and assembly\\
\end{mapindex}
\clearpage

\subsection{One layer in isolation}\label{sec:isolation}

A gate flag records whether its gate has been applied. Undo those
controlled gates as a change of coordinates. The two extreme flag
words now carry work vectors in the same frame. Between them the clock
uses the uniform superpositions $\ket{2j}$ of strings with $2j$ ones,
$0\le j\le r$. The coefficient on each slice is a fixed positive scalar
times a work vector $g_j$. A correct computation has constant $g_j$,
not constant slice amplitudes.

Two ordinary positions bracket the update. Each must communicate with
just one of the extreme words. A direct test of the word would involve
$2r$ qubits. Instead we introduce one auxiliary position, a
\emph{mediator}, per flag at each end. At a mismatch the corresponding
mediators can absorb the entire discrepancy between the ordinary and
update amplitudes. At a match none is available, so the endpoint link
remains.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,text=ink,font=\small]
\foreach \j/\low/\top/\value in {0/4/6/6,1/{16/7}/{176/21}/{176/21},
  2/{72/35}/{216/35}/{216/35},3/{16/7}/{176/21}/{176/21},4/4/6/6}{
  \pgfmathsetmacro{\x}{2.15*(\j+1)}
  \fill[sea!19] (\x-.57,.86) rectangle (\x+.57,{.86+.25*(\top)});
  \fill[sea] (\x-.57,.86) rectangle (\x+.57,{.86+.25*(\low)});
  \draw[sea,thin] (\x-.57,.86) rectangle (\x+.57,{.86+.25*(\top)});
  \node[above] at (\x,{.88+.25*(\top)}) {$\value$};
  \pgfmathtruncatemacro{\weight}{2*\j}
  \node[below,text=sea] at (\x,-.35) {$\ket{\weight}$};
}
\foreach \j/\price in {0/{1/4},1/{1/2},2/{9/14},3/{9/14},4/{1/2},5/{1/4}}{
  \draw[ink,line width=.9pt] ({2.15*\j},0) -- node[above] {$\price$}
    ({2.15*(\j+1)},0);
}
\foreach \j in {0,...,4}{
 \node[circle,fill=sea!5,draw=sea,minimum size=7.6mm] at ({2.15*(\j+1)},0) {$g_{\j}$};
}
\foreach \x/\v in {0/x,12.9/y}{
 \node[draw=ink,minimum size=6mm,fill=white] at (\x,0) {$\v$};
}
\node[note] at (.43,1.8) {Mass};
\fill[sea] (3.65,3.75) rectangle +(0.28,0.22);
\node[anchor=west,font=\footnotesize\sffamily] at (4.02,3.86) {Update};
\filldraw[fill=sea!19,draw=sea] (6.70,3.75) rectangle +(0.28,0.22);
\node[anchor=west,font=\footnotesize\sffamily] at (7.07,3.86) {Mediators};
\end{tikzpicture}
\captionof{figure}{A width-four passage. Edge labels are trial conductances;
their reciprocals add to give the resistance. The bars give the masses
at unit profile with minimizing mediators, excluding positions $x,y$.}
\label{fig:layer}
\end{center}

Every bottom layer has width four. In Figure~\ref{fig:layer} the two
contacts contribute resistance eight. The four internal links add
$2+14/9+14/9+2$, giving $R_4^+=136/9$. The bars sum to $S_4=524/15$.
When the verifier has one or two gates, twelve layers are each traversed
four times. The two leaves contribute thirteen tree and gate links apiece,
with resistance eight per link. Consequently
\[
 S=1+26+48(1+524/15)=8759/5,\qquad
 R=208+48(136/9)=2800/3.
\]

\subsection{Why the leading constant matters}

A flat history need not be a good YES trial: with unit rejection price
its raw energy can be of order $1/S$. Instead, we let the work vector
turn from an initialized input toward a vector accepted with certainty.
For a normalized history this costs order $1/(SR)$ in the raw sum. On NO inputs the
two endpoint subspaces are farther apart. The lower bound must hold even
for a vector that misses both subspaces and carries mass off the path.

We therefore count the minimizing mediator mass exactly. The spin
interaction controls the discarded spin components. Separate penalties
control format errors and deviations from the minimizing mediators.
This leaves coefficient one on the retained mass in Lemma~\ref{lem:mass}.
The YES trial and the NO lower bound have the same order. Their
constants separate them:
\[
 DA_0\le 19/50,\qquad DB_0\ge 192/265 .
\]
The lower bound already includes the cost of the omitted components
(\S\ref{sec:endpoints}).

\clearpage
\section{Construction of the asymmetric spin clock}\label{sec:construction}

\subsection{One bank per height}\label{sec:banks}
Retain the operands and the output wire, replace the gates by rational
unitaries as in Lemma~\ref{lem:rational}, and pad with identities to
$n=2^h$ instructions, $h=\max(1,H-1)$. Split each nonleaf block into
consecutive halves. At height $k$ above the leaves, all blocks of size
$b=2^k$ share one work bank. It contains $4b$ data qubits, a program of
$P_b$ bits and, for $b\ge64$, two scratch arrays of $4b$ qubits each.

Each half requests at most $3b/2$ distinct operands. The router chooses
distinct destinations among the $2b$ data slots of the next bank
(Lemma~\ref{lem:routing}). The compiler relabels every occurrence of
each operand in that half accordingly. The parent program stores
two tables of $E_b$ switch marks followed by the two child programs,
left before right in each pair. Thus $P_1=6$ and
$P_b=2E_b+2P_{b/2}$ for $b>1$.

A load routes the requested data and transfers the chosen subprogram.
Each switch color takes three parallel layers of two-qubit gates.
A disabled switch acts as identity; an enabled one exchanges the two
data bits with a minus sign on $\ket{11}$. On initialized work the
receiver is blank, so the sign never intervenes in the transfer.
The inverse load returns the updated data and restores the program.
The right call therefore receives the left call's updates, even if it
uses different destinations (Lemma~\ref{lem:compiler}).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily,text=ink,
 bank/.style={draw=slate!55,fill=ink!3,align=center,minimum width=4.4cm,
   inner sep=4pt,font=\footnotesize\sffamily}]
\node[bank] (parent) at (2.25,2.88)
  {\textbf{Parent: 8 data slots}\\$2\times14$ marks, $2\times6$ code bits};
\node[bank] (child) at (2.25,.78)
  {\textbf{Child: 4 data slots}\\6 code bits};
\draw[route,draw=sea] ([xshift=-1.05cm]parent.south)
  -- node[right,font=\footnotesize\sffamily,text=sea] {load}
  ([xshift=-1.05cm]child.north);
\draw[route,draw=rust] ([xshift=1.05cm]child.north)
  -- node[left,font=\footnotesize\sffamily,text=rust] {unload}
  ([xshift=1.05cm]parent.south);
\begin{scope}[shift={(5.12cm,1.02cm)},x=.75cm,y=.49cm]
  \foreach \c in {0,...,3}{
    \node[font=\footnotesize\sffamily\bfseries] at ({3*\c+1.5},4.52) {Color \c};
    \foreach \i in {0,...,2}{
      \pgfmathtruncatemacro{\col}{3*\c+\i}
      \node[font=\footnotesize] at ({\col+.5},-.50) {$\col$};
      \foreach \j in {0,...,3}{
        \draw[fill=sea!11,draw=white] (\col,\j) rectangle ++(1,1);
      }
    }
  }
  \foreach \i in {0,1,2}{
    \foreach \j in {0,1}{
      \pgfmathtruncatemacro{\bitindex}{2*\i+1-\j}
      \draw[fill=rust!14,draw=white] ({9+\i},\j) rectangle ++(1,1);
      \node[text=rust,font=\footnotesize] at ({9.5+\i},{\j+.5}) {$\bitindex$};
    }
  }
  \foreach \cut in {3,6,9} \draw[slate!60] (\cut,0) -- (\cut,4);
  \draw[slate!60] (0,0) rectangle (12,4);
  \node[font=\footnotesize\sffamily,text=sea] at (4.5,2)
    {Switch gates};
  \node[font=\footnotesize\sffamily,text=sea] at (10.5,3) {Switches};
  \node[font=\footnotesize\sffamily,text=slate] at (6,-1.37) {Forward layer index};
\end{scope}
\end{tikzpicture}
\captionof{figure}{A load into the four-slot leaf bank. Each column is
one layer. The last color has only two switches, leaving two slots in
each of its three layers for the program swaps (code bits $0$--$5$).}
\label{fig:banks}
\end{center}

A width counts disjoint gate slots, not bank qubits. Above the bottom
level the program swaps occupy a final layer padded with identities to
$u_b=2^{\ceil{\log_2 P_{b/2}}}$. Write $t=k-1$ for the receiving height
and $\delta=3b/4+1$ for the intermediate sizes. The forward list at
$t$ is as follows; $l\times r$ denotes $l$ successive layers of width $r$.
\begin{center}
\small
\begin{tabular}{@{}ccc l@{}}
\toprule
Parent $b$ & $E_b$ & Colors & Forward widths in order\\
\midrule
$2$ & $14$ & $4$ & $12\times4$\\
$4,8,16,32$ & $4b\delta$ & $2\delta$ & $6\delta\times(2b),\ 1\times u_b$\\
$\ge64$ & $196b$ & $50$ & $144\times(4b),\ 6\times(2b),\ 1\times u_b$\\
\bottomrule
\end{tabular}
\end{center}

Store one layer per receiving height $t$ and forward index $i$ starting
at zero. Its flags serve both children, both directions and all calls
at that height. Concatenate the width lists in increasing $t$ to obtain
$\mathcal P$. Put $J=|\mathcal P|$, $T_0=\sum_{\mathcal P}r$,
$Q_2=\sum_{\mathcal P}r^2$, $r_*=\max\mathcal P$ and
\[
 V=\sum_{t=0}^{h-1}2^{h-1-t}\sum_{r\text{ at }t}r .
\]
\begin{lemma}[Stored and traversed widths]\label{lem:widths}
For $b=2^k$ the program length is $\Theta(b(k+1))$. All widths are
powers of two at least four, and $12h\le J\le151h$. Counting stored
slots and then slots along the recursive traversal gives
\[
 T_0=\Theta(nH),\qquad Q_2=\Theta(n^2H^2),\qquad 4V=\Theta(nH^2).
\]
\proofref{proof:widths}
\end{lemma}

\subsection{A spin clock for a parallel layer}\label{sec:transfer}
A \emph{marked} vector has one amplitude per stage label, each on the
same work banks, traversal bits and flags. Physically this direct sum
has exactly one occupied stage qubit. An update label specifies the
layer, the child and the direction. Its center acts only there.

\begin{definition}[Center and gauge]\label{def:center}
For width $r$ take two arrays $A,B$ of $r$ flag qubits each. Put
\[
 Y=\begin{pmatrix}0&-\mathrm i\\ \mathrm i&0\end{pmatrix},\qquad
 Y_A=\sum_{i=1}^r Y_{A_i},\qquad Y_B=\sum_{j=1}^r Y_{B_j},
\]
where a subscript specifies the site of action. Write $T=Y_A+Y_B$,
$D_y=Y_B-Y_A$ and set
\[
 K_\times=\sum_{i,j=1}^r(\id-\swap_{A_i B_j}),\qquad
 C_r=\frac{Y_BT/2+4K_\times}{r^2}.
\]
Locally write $U_1,\ldots,U_r$ for the chosen child's disjoint
forward gates, including padding identities. Define
\[
 \mathcal U_i=(\ket{0}\bra{0})_{A_i}+(\ket{1}\bra{1})_{A_i}U_i,
 \qquad \mathcal U=\prod_{i=1}^r\mathcal U_i .
\]
The center at the update is $\mathcal U C_r\mathcal U^*$.
\end{definition}

The gauge is identity on empty arrays and applies the whole layer on
full arrays. Unloading uses the same gauge but enters at the full end.
Each pair in the center sees at most one $A$ flag, so only one work gate
can survive conjugation. Two flags, two work qubits and the stage guard
suffice (Figure~\ref{fig:pairs}).

\subsection{Local contacts}\label{sec:contacts}
Each update has two contacts, one targeting the empty word and one the
full word. Fix a word of its $2r$ flags. Write $u$ for the update
amplitude and $x$ for the ordinary neighbor's amplitude. The selector
$W_e$ acts on the ordinary side toward the update. With
$b_*=\ceil{r^{1/4}}$ and $I$ the set of flags disagreeing with this end,
the main contact square is
\[
 \frac{1}{r b_*^2}\norm{b_*W_e x-u+b_*^{-1}\sum_{i\in I}z_i}^2 .
\]
There is a private mediator $z_i$ per flag at each end. Further squares
equalize the participating mediators and pin the others to zero.
Minimizing these contact squares leaves $\norm{W_e x-u/b_*}^2/r$ at
the target and zero elsewhere (Lemma~\ref{lem:optimizer}). Separate
format penalties on $x$ remain in force.

In the symmetric even coordinates of \S\ref{sec:isolation}, write the
coefficient of $\ket{2j}$ after undoing the gauge as $b_*a_j y_j$, with
\[
 \beta_i=4^{-i}\binom{2i}{i},\qquad
 a_j^2=\beta_j\beta_{r-j}/\beta_r,\qquad a_j>0.
\]
For $0\le j<r$ the trial and lower comparison conductances are
\[
 c_j^+=\frac{b_*^2a_j^2(2j+1)(2r-2j)}{4r^2},\qquad
 c_j^-=\frac9{10}c_j^+ .
\]
The mass includes both sets of optimal mediators. At $j=0,r$ we omit
only the fraction with zero denominator. Thus
\[
 \begin{aligned}
 M_{r,j}&=b_*^2a_j^2\left(1+\frac{b_*^2}{2j}+\frac{b_*^2}{2(r-j)}\right),\\
 S_r&=\sum_{j=0}^r M_{r,j},\qquad
 R_r^\pm=2r+\sum_{j=0}^{r-1}\frac{1}{c_j^\pm} .
 \end{aligned}
\]
Each contact adds $r$ to either resistance. $S_r$ excludes the ordinary neighbors.

\begin{lemma}[Cost of a layer]\label{lem:layer}
For every dyadic width $r\ge4$,
\[
 2r\le S_r\le\frac{51}{5}r,\qquad
 \frac{15}{4}r\le R_r^+\le10r .
\]
\proofref{proof:layer}
\end{lemma}

\Needspace{16\baselineskip}
\subsection{Unrolling the path}\label{sec:path}
At height $t+1$ the labels $v_{t+1,0},v_{t+1,1},v_{t+1,2}$ mark the
start, midpoint and end of a call. On each load the child choice $a$
travels in the sequence label until the final contact writes it to the
traversal bit $p_t$. The same bit selects the unload.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,text=ink,
 stop/.style={draw=slate!70,rounded corners=2pt,fill=ink!3,
   minimum width=1.48cm,minimum height=.62cm},
 descent/.style={sea,thick,->}, ascent/.style={rust,thick,->}]
\node[stop] (start) at (0,0) {$v_{t+1,0}$};
\node[stop] (turn) at (6,0) {$v_{t+1,1}$};
\node[stop] (finish) at (12,0) {$v_{t+1,2}$};
\foreach \a/\x/\u/\v in {0/0/start/turn,1/6/turn/finish} {
 \node[stop,draw=sea,fill=sea!7] (l\a) at ({\x+1.45},-2.08) {$v_{t,0}$};
 \node[stop,draw=sea,fill=sea!7] (r\a) at ({\x+4.55},-2.08) {$v_{t,2}$};
 \draw[descent] (\u) -- node[sloped,above,font=\footnotesize\sffamily]
   {load \a} (l\a);
 \draw[ascent] (r\a) -- node[sloped,above,font=\footnotesize\sffamily]
   {unload \a} (\v);
 \draw[ink,thick,->] (l\a) -- node[above,font=\footnotesize\sffamily]
   {call} (r\a);
 \node[font=\small] at ({\x+3},-2.65) {$p_t=\a$};
}
\draw[decorate,decoration={brace,amplitude=4pt,mirror},slate]
  (.7,-2.97) -- (11.3,-2.97) node[midway,below=6pt,font=\footnotesize\sffamily]
  {One child bank at height $t$, two traversal prefixes};
\end{tikzpicture}
\captionof{figure}{Two visits to the same child labels. The ancestor
bits stay fixed. On both the load and the unload sequence $p_t=0$ in
the intended format; inside the child call $p_t=a$.}
\label{fig:traversal}
\end{center}

The selectors are $\ket0\bra0$ at the parent, $\ket0\bra a$ at the
child and $\id$ at internal connectors. In forward order, layers already
loaded have full arrays and later ones have empty arrays. An update
leaves its own pair free. Unloading retraces these cuts. At height zero
two depth-six trees read the leaf program coherently. Twelve selected
tree edges and one gate edge have conductance $1/8$ each; disabled
edges pin their children (Lemma~\ref{lem:tree}).

Let $\mathcal O$ list the widths as traversed. A stored layer at $t$
occurs $4\cdot2^{h-1-t}$ times: two children and two directions for
each parent prefix. Ordinary positions have mass one. Starting with the
first root, count one new ordinary position per passage and thirteen
per leaf. Thus
\[
 \begin{aligned}
 S&=1+13n+\sum_{r\in\mathcal O}(1+S_r),\\
 R_\pm&=104n+\sum_{r\in\mathcal O}R_r^\pm,\qquad
 R=R_+\le R_-\le\tfrac{10}{9}R,\qquad D=SR .
 \end{aligned}
\]

The marked form $F$ adds sparse pins to the centers, contacts and tree
charges. With $[x]_2=\min\{2^j:j\in\Z,\ 2^j\ge x\}$ for $x>0$, set
\[
 \eta=[12/R]_2,\qquad \alpha=[64/D]_2,\qquad \gamma=[128/R]_2 .
\]
At both root endpoints test all flags and traversal bits for zero at
price $\eta$ per bit.
Each contact tests its own flags on its ordinary neighbor at price
$\eta+b_*^4\alpha$ per disagreement; a parent contact also tests $p_t$
for zero at price $\eta$. These are not tests of the entire format at
every stage. The initial root charges $\gamma$ per failed work bit and
the final root charges one for output zero. Appendix~\ref{sec:traversal}
specifies the register and proves the path comparison;
Appendix~\ref{sec:boundary} accounts for the mass and the endpoints.

\clearpage
\section{Completeness}\label{sec:complete}

A flat history of an initialized unit vector would pay the rejection
probability divided by $S$. Instead we vary the work vector so that both
endpoint tests vanish. The cost is then entirely in the links.

Number the path positions $0,\ldots,\ell$ in traversal order. Write
$U^{(i)}$ for the accumulated work unitary: $U^{(0)}=\id$,
$U^{(i+1)}=V_e U^{(i)}$ on edge $e=(i,i+1)$ of Lemma~\ref{lem:path},
and $U^{(\ell)}=U$. In the initial work frame the two endpoint
projections are
\[
 P_{\rm in},\qquad Q=U^*(\id-Q_{\rm rej})U,
\]
where $P_{\rm in}$ imposes the work initialization and $Q_{\rm rej}$
tests for output zero. For a profile $g$ in this frame put
\[
 \mathcal M(g)=\sum_i M_i\norm{g_i}^2,\qquad
 \D_\pm(g)=\sum_{e=(i,i+1)}c_e^\pm\norm{g_{i+1}-g_i}^2 .
\]

\begin{proposition}[Transported witness]\label{prop:yes}
On a YES instance some marked unit vector has energy at most $A_0$
for $F$.\proofref{proof:yes}
\end{proposition}

On YES inputs of height one, an initialized witness is accepted
with certainty by the rational circuit. At larger heights we choose
unit vectors in $\ran P_{\rm in}$ and $\ran Q$ with inner product
$t_Y=2041/2500$. Only the first must be initialized. The second can be
adjusted within the accepting space to attain precisely this overlap.

Appendix~\ref{app:profiles} gives a profile of positive mass with
endpoints on these two lines and $\D_+(g)\le A_0\mathcal M(g)$.
The lift transports $g_i$ by $U^{(i)}$, restores the even slice factors
and the gauge, and fills in the minimizing mediators. Its squared norm
is $\mathcal M(g)$, not necessarily $S$: the endpoint constraints
allow even a zero endpoint value.

\section{Soundness}\label{sec:soundness}

\subsection{The negative direction}\label{sec:negative}
The exchange term must offset the negative direction in $Y_BT/2$
without changing the trial energy. Let $P$ project onto the subspace
symmetric in all $2r$ flags.

\begin{lemma}[Exchange comparison]\label{lem:spin}
For $r\ge4$, in the frame with the gauge undone and with arbitrary
finite spectators,
\[
 \begin{aligned}
 r^2 C_r&\succeq\tfrac9{40}PT^2P+\tfrac9{14}K_\times,\\
 P(r^2 C_r)P&=\tfrac14 PT^2P,\qquad
 K_\times\succeq\tfrac r2(\id-P).
 \end{aligned}
\]
\proofref{proof:spin}
\end{lemma}

The equality is a compression, not an invariance assertion. The
lower bound retains nine tenths of the trial conductance on internal
cuts while still charging departures from symmetry. Contacts and
tree links lose nothing.

\subsection{Reading an arbitrary state}\label{sec:read}
First minimize the contact squares at the given primary amplitudes.
Keep the error from this minimum separate. The minimizing mediators
themselves have two parts: the update contribution belongs in the
mass, while the ordinary contribution requires a separate estimate.
Put $C_{\rm res}=r_*\ceil{r_*^{1/4}}^4$.

\begin{lemma}[Mass and endpoint comparison]\label{lem:mass}
Every profile with $g_0\in\ran P_{\rm in}$ and $g_\ell\in\ran Q$
has a marked lift $\Phi(g)$ with
\[
 \norm{\Phi(g)}^2=\mathcal M(g),\qquad
 \langle\Phi(g),F\Phi(g)\rangle=\D_+(g).
\]
Conversely, for any marked vector $\psi$ put $E=\langle\psi,F\psi\rangle$.
One can choose a profile $g$, a decomposition $\psi=\xi+\mu+\rho$
and nonnegative charges $E_{\rm p},E_{\rm rem},E_{\rm med},E_{\rm res}$
summing to $E$, with
\[
 \begin{aligned}
 E_{\rm p}&\ge\D_-(g)+\gamma\norm{(\id-P_{\rm in})g_0}^2
                         +\norm{(\id-Q)g_\ell}^2,\\
 \norm{\xi}^2&\le\mathcal M(g)+\tfrac3{16}D E_{\rm rem},\\
 \norm{\mu}^2&\le\alpha^{-1} E_{\rm med},\qquad
 \norm{\rho}^2\le C_{\rm res} E_{\rm res}.
 \end{aligned}
\]
At the midpoint $m_*=v_{h,1}$, $\norm{g_{\ell/2}}\le\norm{\Pi_*\psi}$,
where $\Pi_*$ projects onto the entire marked summand at $m_*$.
\proofref{proof:mass}
\end{lemma}

Here $\xi$ includes all primary amplitudes and the update contributions;
$\mu$ is the ordinary contribution and $\rho$ the error. These three
vectors need not be orthogonal. The separate charges let us add their
mass multipliers by weighted Cauchy--Schwarz.

\subsection{Testing the endpoints}\label{sec:endpoints}
On NO inputs $\norm{P_{\rm in}Q}\le t_N$, with $t_N=0$ at height one
and $2887/5000$ otherwise. The lower path test uses endpoint rates
$\gamma,1$. For $k>0$, a pass at level $k/(4096D)$ bounds the profile
mass by $4096D/k$ times the sum of its link and endpoint energies.
Let $k_N$ be the last passing index. Reflection gives $k_N\ge3072$ for $h\ge2$; at height one
$k_N=9612$ (\S\S\ref{sub:two-tests}--\ref{sub:small-grid}).

The inverse bound $4096D/k_N$ covers both the profile and the remaining
mass in $\xi$. The two other mass multipliers satisfy
$\alpha^{-1}+C_{\rm res}\le3D/64$ (\S\ref{sub:footprint}). Thus
\[
 B_0=\left(4096D/k_N+\alpha^{-1}+C_{\rm res}\right)^{-1},
 \qquad DB_0\ge(4/3+3/64)^{-1}=192/265 .
\]
Subtracting $DA_0\le19/50$ leaves $D(B_0-A_0)\ge913/2650>17/50$.
Dividing the raw gap by $2Z$ gives~\eqref{eq:printed}.
Without a promise we compare the profile with its midpoint value instead.

\begin{lemma}[Marked soundness and midpoint bound]\label{lem:boundary}
For every verifier, $F\succeq0$ and $F+d\Pi_*\succeq c\id$, where
$d=[6/R]_2$. On NO instances $F\succeq B_0\id$.
\proofref{proof:no}
\end{lemma}

\subsection{From one excitation to every state}\label{sec:sectors}
Use one qubit for each of the $t_*$ stage labels. Set $\sigma_i^-=\ket0\bra1$
on qubit $i$, $\sigma_i^+=(\sigma_i^-)^*$, $n_i=\sigma_i^+\sigma_i^-$
and $\mathcal N=\sum_i n_i$. For the marked blocks $F_{ij}$ put
\[
 \begin{aligned}
 \widehat F&=\sum_{i,j}\sigma_i^+\sigma_j^-\otimes F_{ij},\\
 F_{\phys}&=\widehat F+c(\id-\mathcal N)
                 +d\,n_{m_*}(\mathcal N-\id).
 \end{aligned}
\]
The correction can be negative. The midpoint bound compensates for
it by testing $F$ on the tuple obtained by lowering each stage qubit
in turn.

\begin{lemma}[Physical sectors]\label{lem:sectors}
$F_{\phys}$ preserves stage number, equals $c\id$ on the vacuum sector,
agrees with $F$ at one excitation and is at least $c\id$ at two or more.
It is positive semidefinite on the full space and, on NO instances,
$F_{\phys}\succeq B_0\id$ there.\proofref{proof:sectors}
\end{lemma}

\section{Complexity and limitations}\label{sec:cost}

\subsection{The cost of a uniform list}\label{sec:prices}
Write $F_{\phys}=\sum_{i=1}^s B_i$ as a list of signed Hermitian pieces.
The \emph{price} $w_i$ bounds $\norm{B_i}$ on the entire local space;
it does not multiply $B_i$. The distinction between count and price
is already visible at one width-$r$ center. Group the exchange with
the Pauli product on the same pair of flags. The center now has
$r^2+\binom r2$ pieces of total price exactly eight. We pay for four
centers per stored layer, not for every visit on the unrolled path.

We choose the replication scale (the \emph{pitch}) $\lambda$ and copy counts $k_i$ by
\[
  W=H+\ceil{\sum_i w_i},\qquad
  \lambda=\max\{8,s/W\},\qquad k_i=\ceil{\lambda w_i}.
\]
In list order print $k_i$ copies of the following check on the support
of $B_i$:
\[
  \frac12\left(\id+\frac{\lambda}{k_i}B_i\right),
  \qquad m=\sum_i k_i,\qquad Z=\frac{m}{\lambda}.
\]
The copy count cancels in the signed part of the mean. Every copy
still contributes its half-identity, giving~\eqref{eq:printed}.

\begin{lemma}[Size and strength]\label{lem:prices}
In the expansion of Appendix~\ref{sec:physical}, the prices are positive
rationals and $\lambda\norm{B_i}\le\lambda w_i\le k_i$ for every $i$.
The printed checks are positive contractions on at most five qubits
with entries in $\Q+\mathrm i\Q$. The counts and normalizer satisfy
\[
 \begin{gathered}
   s\le m<2s,\qquad W\le Z<2W,\qquad W<93J,\qquad Z<21444H,\\
   9m<2(76Q_2+128T_0^2).
 \end{gathered}
\]
Both $m$ and the maximum incidence are $\Theta(N^2H^2)$, on $O(NH)$
qubits. The exact small counts are given in \S\ref{sub:small-costs}.
\proofref{proof:prices}
\end{lemma}

Thus the mean divides the raw gap by $2Z=\Theta(H)$ even though
the printed list has $\Theta(N^2H^2)$ occurrences.

\subsection{Incidence and small instances}\label{sub:small-costs}
All cross pairs at one center share its update qubit. A widest center
therefore puts a constant fraction of the list on a single site.
At height one the largest incidence occurs instead on leaf data qubits.

Both $N=1$ and $N=2$ use twelve width-four layers. Write $q$ for the
qubit count and $f$ for the number of retained free tags. The pitch
is $\lambda=8$, and the exact costs are
\[
  q=1272,\qquad s=4803-f,\qquad m=7680-2f,\qquad Z=960-f/4.
\]
There are $5\,528\,676-32f$ complex table entries. The maximum incidence
is $568$ independently of $f$: leaf data slot $2$ (numbered from zero)
participates in $512$ center checks, $54$ gate checks and two
initialization checks.
The small-instance endpoint test gives
\[
  A=\frac12,\qquad B=\frac12+\frac{7209}{10\,282\,669\,184\,Z}.
\]
For example, apply a single $X$ to the only wire, initialized to
zero and measured at the end. Here $f=0$. The spin clock prints
$7680$ checks with gap $7.30\times10^{-10}$ to three significant
figures. With nine idle steps the unary clock has $21$ checks and
certified gap $1/152460$. The improvement is asymptotic.

\subsection{Writing the matrices}
The output gives dense local matrices, not instructions for recovering
their entries. In each piece, sites are listed in order of first
appearance before cancellation. Both matrix indices use that order.
Write $\inlen$ for the original input length. Appendix~\ref{sec:machine}
defines the latch that records a fetch of a designated address.

\begin{proposition}[Uniform generation]\label{prop:printer}
One deterministic bit RAM with a fixed designated address halts on every
string within $C_0(1+\inlen)^a$ bit work for fixed integers $C_0>0$,
$a\ge0$. The latch is set exactly when both initial counts have canonical
positive encodings and are at most $\inlen$. The verifier encoding is
injective. Outside its image the machine prints the fixed malformed
record. On every encoding it prints the ordered list, $X_*$ and the
thresholds of Theorem~\ref{thm:main}. Each rational component of a local
entry uses $O(H)$ bits, each threshold uses $O(N^2H^2)$ bits, and the
whole word uses $O(N^2H^3)$ bits.
\proofref{proof:printer}
\end{proposition}

The two potentially long threshold fractions are written only once.

\subsection{A ceiling for this construction}\label{sec:limit}
By Lemma~\ref{lem:sectors}, every sector other than the marked one
costs at least $c$. One costs \emph{exactly} $c$, even when the
verifier rejects every initialized witness.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,text=ink,
    stage/.style={draw=ink,line width=.6pt,fill=white},
    occupied/.style={stage,fill=sea,draw=sea}]
\fill[sea!5] (5.45,-1.69) rectangle (8.85,1.05);
\draw[ink!20] (.05,-.16) -- (14.2,-.16);
\draw[ink!20] (.05,-.93) -- (14.2,-.93);
\node[anchor=west,labeltext] at (.05,.72) {Stage number};
\node[anchor=west] at (.05,-.56) {Lift $\widehat F$};
\node[anchor=west] at (.05,-1.32) {Sum $F_{\phys}$};
\foreach \x/\a in {3.98/{a=0},7.15/{a=1},11.56/{a\ge2}}{
  \node at (\x,.72) {$\a$};
  \begin{scope}[shift={(\x,.22)}]
    \draw[slate!48] (-.88,0) -- (.88,0);
    \foreach \i in {-2,-1,0,1,2}
      \draw[stage] ({.44*\i},0) circle (2.65pt);
    \draw[rust,line width=.85pt] (0,0) circle (4.6pt);
  \end{scope}
}
\foreach \x in {6.71,10.68,11.56}
  \draw[occupied] (\x,.22) circle (2.65pt);
\node at (3.98,-.56) {$0$};
\node at (7.15,-.56) {$F$};
\node at (11.56,-.56) {$\succeq ac\,\id-d\,n_{m_*}$};
\node at (3.98,-1.32) {$c\,\id$};
\node at (7.15,-1.32) {$F$};
\node at (11.56,-1.32) {$\succeq c\,\id+(a-2)d\,n_{m_*}$};
\end{tikzpicture}
\captionof{figure}{Stage number $a$ and the midpoint correction.
Filled sites are occupied; the ring marks $m_*$. The right panel
shows $a=2$, where the signed star exactly cancels the loss in the
middle row. For $a>2$ the surplus is nonnegative.}
\label{fig:profiles}
\end{minipage}
\end{center}

\begin{lemma}[Vacuum trial]\label{lem:trial}
For any verifier and any unit vector $\xi$ on the nonstage qubits,
$\Omega=\ket{0}^{\otimes t_*}\otimes\xi$ satisfies
\[
   F_{\phys}\Omega=c\Omega,\qquad
   K\Omega=\left(\frac12+\frac{c}{2Z}\right)\Omega.
\]
In particular,
\[
   e(K)-\frac12\le\frac{c}{2Z}<\frac{\pi^2}{8SRZ}.
\]
\proofref{proof:trial}
\end{lemma}

Thus Theorem~\ref{thm:ceiling} bounds the minimum, not every energy.
For this list no stronger NO analysis alone can increase the order of
the separation above the paid baseline.

\section{Open problems}\label{sec:open}

\subsubsection*{Fewer interactions}
Can a five-local clock keep the same normalized gap with a nearly linear
number of checks? The pair expansion has bounded total price, but a sparse
replacement must still control the negative spin directions and the
mediator mass near both endpoints.

\subsubsection*{Removing logarithmic losses}
Can one reach an inverse-square normalized promise gap at fixed locality
in the original gate count? Here $H^2$ enters through the mass, $H^2$
through the resistance and $H$ through the list normalizer. Reducing the
number of visits addresses only the first two losses.

\subsection*{Formalization and disclosure}
A single Lean~4 theorem covers Theorems~\ref{thm:main}
and~\ref{thm:ceiling}, including the bit algorithm, the all-state NO
bound and the comparison with $1/(120N^3)$. Its proof uses propositional
extensionality, classical choice and quotient soundness. The kernel
checks the proof against the formal statement. The accompanying
correspondence table explains how that statement relates to the
article. The unary benchmark and ceiling in \S\ref{app:unary} are
paper proofs only.

GPT 6.3 Astra and Gemini 4 Neon assisted with the mathematical argument,
formalization, writing, figures and verification. The author approved
the plan and the formal statement. Automated reviews of the proofs
and exposition are distinct from human peer review.

\clearpage
\appendix
\section{The recursive verifier}\label{sec:compiler}

Divide the gate list into consecutive halves. A half needs only the
wires it touches, and their destinations need not be prescribed:
once we know the placement we can rewrite every instruction of the
half. The two halves borrow the same smaller bank in turn. We first
establish the verifier margins, then prove that the routing network
can make all the transfers for a half simultaneously, and finally
give the gates and count the stored and traversed layers.

\subsection{The input and its promise}

The input is a binary string of length $\inlen$. Write a positive integer
with $k$ binary digits as $1^k0$ followed by those digits, most significant
first, without a leading zero. The first two integers are the wire count
$w\ge 1$ and the gate count $N\ge 1$. Next come $w$ two-bit tags in wire order:
$00$ fixes $\ket{0}$, $01$ fixes $\ket{1}$, and $10$ leaves a witness
qubit free. The remaining fields are $N$ gate records in execution order
and one final integer specifying the output wire.

Each record starts with a three-bit binary opcode. Codes $0$ through $4$
stand, in order, for
\[
 H_{\mathrm{gate}}=\frac{1}{\sqrt{2}}
 \begin{pmatrix}1&1\\1&-1\end{pmatrix},\quad
 T=\operatorname{diag}(1,e^{i\pi/4}),\quad \cnot,\quad X,\quad \tof.
\]
The opcode determines how many positive wire indices follow:
$1,1,2,1,3$, respectively. Indices run from $1$ to $w$ and must be
distinct within a record. Controls come first and are unchanged. The
last operand is the target: $X$ flips it unconditionally, $\cnot$ if
its control is one, and $\tof$ if both controls are one. Gates act as
the identity on all other wires.

Before allocating any table indexed by the counts, check that both are
present, canonical, and at most $\inlen$. Exactly these strings proceed
to body validation, even if the body is malformed. Every genuine
input passes since $2w+3N\le\inlen$. The unary lengths delimit the
integers, and the counts and opcodes then determine all field boundaries,
so decoding is unique. Missing or noncanonical fields, unused codes,
invalid indices, repeated operands within a gate, and even a single
trailing bit invalidate the string. Every malformed string, including
one that fails the header test, gives the same one-qubit zero check,
with scale field zero and thresholds $0,1/2$. A gate-free computation
can be encoded with an $X$ on a fresh, ignored wire, not with a zero
count.

An initialized vector $\psi$ is a unit vector supported on the basis
words consistent with the fixed tags. The free wires may be entangled.
For the product $G_{\mathrm{ex}}$ of the exact gates, first gate on the
right, acceptance is $\norm{Q_1 G_{\mathrm{ex}}\psi}^2$, where $Q_1$
projects onto output one. This probability attains a maximum $p$ by
continuity on the nonempty compact sphere of initialized vectors. A
mixed witness cannot do better: its acceptance is an average over its
pure spectral components. The cases are $p\ge 2/3$ (YES) and $p\le 1/3$
(NO). Both occur for every $N$: flip a second wire $N$ times and measure
a first wire fixed to one or zero. A valid input between the cutoffs
still goes through the compiler.

This alphabet suffices for bounded-error QMA by
\cite[Definition~2.1 and Lemma~3.1]{gr}. Split each paired Hadamard
into its two one-qubit gates, tag the proof wires free and the ancillas
zero, and keep the output wire. This preserves acceptance exactly.
We count $N$ in the resulting verifier, before the clock compiler runs.

\subsection{Retained wires and rational gates}

Retain the output, even if untouched, and every operand, in increasing
wire order. There are at most $3N+1$ such wires. The optimum does not
change: both the evolution and the measurement act trivially on the
discarded factor. Tracing it out therefore preserves acceptance and gives
a state supported on the retained tags. Conversely, tensoring with any
consistent basis word on the discarded factor preserves acceptance.
The partial trace also covers entangled inputs.

Write $f$ for the number of free retained tags. In particular,
$f\le 3N+1$, so $f\le7$ when $N\le2$. Put
\[
 H=1+\ceil{\log_2 N},\qquad h=\max(1,H-1),\qquad n=2^h.
\]
Thus $N\le n\le2N$ and $h=1$ exactly when $N\le2$.

\begin{lemma}\label{lem:rational}
On the retained wires the compiler uses exact unitaries over $\Q(i)$
with $O(H)$-bit entry components. Write $G_{\mathrm{rat}}$ for their
ordered product and $Q_1$ for the retained output-one projection. Set
\[
 (t_Y,t_N)=
 \begin{cases}
 (1,0),&h=1,\\
 (2041/2500,\,2887/5000),&h\ge2.
 \end{cases}
\]
On YES some initialized unit vector $u$ satisfies
$\norm{Q_1G_{\mathrm{rat}}u}\ge t_Y$.
On NO every vector $u$ supported on the retained tags satisfies
$\norm{Q_1G_{\mathrm{rat}}u}\le t_N\norm{u}$.
\end{lemma}

\begin{proof}
Bisect $[0,1]$ for the root $t_0=\sqrt{2}-1$ of $(1+t)^2=2$, using
rational comparisons. After $k=\ceil{\log_2(10^5 N)}$ bisections the
interval has width $2^{-k}\le 1/(10^5 N)$. Use its midpoint $t$ and put
\[
 (c_0,s_0)=\phi(t)=\frac{(1-t^2,2t)}{1+t^2},\qquad
 \widehat H_{\mathrm{gate}}=\begin{pmatrix}c_0&s_0\\s_0&-c_0\end{pmatrix},
 \qquad \widehat T=\operatorname{diag}(1,c_0+is_0).
\]
Keep the three permutations unchanged. Since $c_0^2+s_0^2=1$, the new
matrices are unitary. Writing $t=u/v$ with $v=2^{k+1}$ gives numerators
$v^2-u^2,2uv$ over $v^2+u^2\le 2^{2k+3}$. Thus $k\le H-1+17$ gives the
claimed bit bound.

At $t_0$ both coordinates are $1/\sqrt{2}$. The error in operator norm
for either replacement is the chord length $\norm{\phi(t)-\phi(t_0)}$:
the Hadamard difference has orthogonal columns of this length, and the
phase difference has just one nonzero entry. Since
$\norm{\phi'(t)}=2/(1+t^2)$, the error is at most $2/(10^5N)$, also
after tensoring with spectators. Telescoping the product, each difference
has unitary factors on either side, so the two final unit vectors $y,z$
differ by at most $2/10^5$. Hence
\[
 \abs{\norm{Q_1y}^2-\norm{Q_1z}^2}
 \le (\norm{Q_1y}+\norm{Q_1z})\norm{Q_1(y-z)}\le 4/10^5.
\]
For $h\ge2$ the claims follow by homogeneity and
\[
 t_Y^2\le 2/3-4/10^5,\qquad t_N^2\ge 1/3+4/10^5.
\]

For $h=1$ we need exact conclusions. All non-Hadamard gates, rational
or exact, permute the basis up to phases, with the same permutation
in the two versions. Without a Hadamard the optimum is therefore one
if an allowed basis word leads to acceptance, zero otherwise, in both
versions. Two Hadamards on one wire cancel in both versions, since
$\widehat H_{\mathrm{gate}}^2=\id$ as well. If they act on distinct
wires, at least one is off the output; commute it to the end
and drop it when evaluating acceptance, since it is unitary and
commutes with $Q_1$.

It remains to consider one Hadamard between two possibly empty
products of the other gates. Transport the allowed basis set forward
through the first permutation and the accepting basis set backward
through the second. The phases do not affect either coordinate
subspace. Group the words into pairs differing just on the Hadamard
wire. The squared acceptance norm is a sum over pairs, so the optimum
is the largest pair optimum among pairs with an allowed input.
With no accepting coordinate the contribution vanishes in both
versions. If both outputs accept, any allowed input succeeds; if both
inputs are allowed and one output accepts, take its inverse image
under the corresponding two-by-two unitary. In the only remaining
case one input is allowed and one output accepts, giving exactly
$1/2$ for the exact gate.

Thus an exact optimum at least $2/3$ requires a perfect pair or
a perfect basis word, also attainable rationally, possibly by a
different witness. An exact optimum at most $1/3$ forces zero
acceptance throughout the allowed subspace, rationally as well.
\end{proof}

\subsection{The routing problem}

Append $n-N$ identities with no operands to the internal schedule.
Use one work bank at each height $0,\ldots,h$. At size $b=2^k$ the
height-$k$ bank has $4b$ data slots and a program register; for
$b\ge64$ it also has two scratch arrays of $4b$ qubits each. Put
the retained wires in the first root slots in their sorted order;
$3N+1\le4n$. For $b>1$ a request is the set of parent slots touched
by one half of the block. Each of these at most $3b/2$ slots needs
a distinct destination among the $2b$ child slots.

\begin{lemma}\label{lem:routing}
For every dyadic $b\ge2$ the following ordered tables admit disjoint
routes for any request of size at most $3b/2$. Routes are disjoint at
each time, including their destinations. The table stores one mark
per switch, including unused switches. Each color is a matching from
one array to another. With $\delta=3b/4+1$ in the middle row, the
counts per child are
\[
\begin{array}{c|c|c|l}
 b & \text{switches }E_b & \text{colors} & \text{switches per color}\\ \hline
 2 & 14 & 4 & 4,4,4,2\\
 4,8,16,32 & 4b\delta & 2\delta & 2b\text{ each}\\
 b\ge64 & 196b & 50 & 48\text{ of }4b,\ \text{then two of }2b .
\end{array}
\]
The marks and destinations are computable deterministically in
polynomial time in $b$.
\end{lemma}

\begin{proof}[Direct routing and the shear estimate]
Indices start at zero. Store marks by color, then in the stated
order within a color. The empty request uses all-zero marks.

\smallskip\noindent
\emph{Direct tables.}
At $b=2$ the rows of (parent, child) pairs are
\[
\begin{array}{llll}
 (0,0)&(1,1)&(2,2)&(3,3)\\
 (2,0)&(4,1)&(6,2)&(7,3)\\
 (3,0)&(5,1)&(7,2)&(6,3)\\
 (4,2)&(5,3).
\end{array}
\]
Every row is a matching. Every parent has a neighbor, and the only
parents confined to single children are $0,1$, confined to different
children. For the six pairs of children $01,02,03,12,13,23$ the
parents whose entire neighborhoods lie in the pair are respectively
$01,02,03,14,15,67$, writing two indices side by side. Hence every
set of at most three parents has at least as many neighbors as members.

For $4\le b\le32$ write each parent as $2ba+i$, with $a\in\{0,1\}$
and $0\le i<2b$. For $0\le j<\delta$, color $(a,j)$ sends
$2ba+i$ to $(i+j)\bmod 2b$ for all $i$. Use lexicographic color order and
increasing $i$ within each matching. For any $x$ selected parents,
$0<x\le3b/2$, there are $z\ge\ceil{x/2}$ distinct residues. The
union of their translates by $0,\ldots,\delta-1$ has size at least
$\min(2b,z+\delta-1)$: each extension unions the current set with
its unit shift, adding at least one unless already full. This gives
at least $x$ neighbors since $\delta-1\ge\floor{x/2}$.

Both tables thus satisfy Hall's inequality on every subset of the
request. To find the matching, add requested parents in increasing
order. Search depth first in table order, skipping children already
seen in this search. At a newly seen occupied child, explore its mate's choices
before the pending alternatives. At the first free child install the
forward edges of the path, removing all old mates of its child slots.
The children on the path are distinct, hence so are their old mates;
this adds one match without losing any parent. With $k$ old matches
at most $(k+1)E_b$ choices are examined, since each mate is expanded
at most once. Failure would leave a reached set of parents containing
the distinct mates of all its neighbors and also the unmatched start,
contrary to the neighbor inequalities. Mark just the final matching.

\smallskip\noindent
\emph{The six-step network.}
For $b\ge64$ put $M=4b=L_1L_2$ with dyadic sides
$L_2\in\{L_1,2L_1\}$. At each time $0,\ldots,6$ identify the $M$
slots in row-major order $xL_2+y$ with
$\Z_{L_1}\times\Z_{L_2}$. From each time to the next take all eight
shears
\[
 (x,y)\longmapsto (x\pm(2y+e),y)
 \quad\text{or}\quad (x,y\pm(2x+e)),\qquad e=0,1 .
\]
They are well defined since $L_1\mid 2L_2$ and $L_2\mid 2L_1$.
On the square this is the Margulis--Gabber--Galil graph
\cite[Construction~8.1 and Theorem~8.2]{hlw}. We give the contraction
argument also for the rectangles needed here, then bound cuts through
six steps with unit capacities.
Opposite signs give inverse permutations. Order the ports by changed
coordinate ($x$ first), then by $e$, then by sign ($+$ first).
Even coincident arcs keep distinct ports. Each step uses one color
per port. Finally fold time-$6$ slot $i$ to child $\floor{i/2}$,
in two colors, even sources then odd. Within each color take
increasing sources. This gives $6\cdot8+2$ colors and
$(6\cdot8+1)M$ switches.

Join the source to each requested time-$0$ slot and every child to
the sink. At times $1,\ldots,6$ split each slot into input and output,
with an edge from input to output. Shears go from the preceding slot
(or its output) to the next input; folds leave the last outputs.
\emph{Every edge has capacity one}, including each shear and fold.
To bound each cut we need expansion that survives deletions at
intermediate times. We first estimate the contraction in one step.

\smallskip\noindent
\emph{Contraction of the eight shears.}
Let $\mathsf A$ average a function over the eight images of each
slot. This is a symmetric stochastic operator. We claim
\[
 \norm{\mathsf A|_{\mathbf 1^\perp}}\le 5\sqrt2/8,\qquad
 \mu=(5\sqrt2/8)^2=25/32.
\]
Use the orthonormal characters $M^{-1/2}\exp(2\pi i(ux+vy))$,
with frequencies $u,v$ multiples of $1/L_1,1/L_2$ respectively
modulo one. Orthogonality follows by summing geometric series.
Substitution couples $(u,v)$ to
\[
 (u,v\pm2u),\qquad (u\pm2v,v).
\]
These arcs preserve nonzero frequencies. Combining the two offsets
for each sign gives coefficients of modulus
$\cos(\pi u)/4$ for the first two arcs and $\cos(\pi v)/4$ for the
others, using representatives in $[-1/2,1/2]$. For example, the
first pair uses $(1+\exp(\pm2\pi i u))/8$. Keep arcs separate even
when destinations agree.

For each arc $a:i\to j$ write $w_a$ for the coefficient modulus.
Set $m_a=1/\sqrt2$ if the changed coordinate moves farther from
the nearest integer, $\sqrt2$ if it moves closer, and $1$ on a tie.
The reverse arc has the same modulus and reciprocal weight. Pairing
these arcs in the last equality bounds the absolute quadratic form by
\[
 \sum_{a:i\to j}w_a|z_i z_j|
 \le \frac12\sum_{a:i\to j}w_a
       (m_a|z_i|^2+m_a^{-1}|z_j|^2)
 =\sum_i |z_i|^2\sum_{a:i\to j}w_am_a.
\]
Here $z$ has zero constant coefficient. By self-adjointness it suffices
to bound four times each outgoing sum by $5\sqrt2/2$. Sign changes
permute the distances and exchanging the coordinates preserves the
sum, so for this numerical estimate take $1/2\ge u\ge v\ge0$, $u>0$.

If $u+v<1/2$ and $u>v>0$, both changes of $v$ increase its distance,
since $v<2u-v<2u+v<1-v$. Also $u<u+2v<1-u$. Three increases
therefore give the bound $3/\sqrt2+\sqrt2$, using cosines at most
one. If $v=0$ or $u=v$ in this region there are two increases and
two ties, giving at most $2/\sqrt2+2$.

If $u+v\ge1/2$ and $v<u<1/2$, we still have $v<2u-v<1-v$.
Bound the other three weights by $\sqrt2$ and use
$\cos(\pi u)\le\sin(\pi v)$. The resulting bound is
\[
 (1/\sqrt2+\sqrt2)\sin(\pi v)+2\sqrt2\cos(\pi v)
 \le\sqrt{9/2+8}=5\sqrt2/2 .
\]
At $u=1/2$ the first cosine vanishes, leaving at most $2\sqrt2$.
For $u=v\ge1/4$ both minus changes tie, giving at most
$2(1+\sqrt2)/\sqrt2$. This proves the contraction.
\end{proof}

\noindent\textit{Six steps with deletions.}
Let $\Gamma X$ denote the shear neighbors of $X$. For $x=|X|\le3M/8$,
delete arbitrary sets $D_i$ of $d_i$ slots at times $i=1,\ldots,6$.
With $X_0=X$ and $X_i=\Gamma X_{i-1}\setminus D_i$, we claim
\[
 |X_6|\ge 2\left(x-\sum_{i=1}^6d_i\right).
\]

\begin{proof}[Proof of the deletion bound]
For $p=|X|/M$, the vector $\mathsf A\ind{X}$ has sum $Mp$ and
squared norm at most $M[p^2+\mu(p-p^2)]$ by splitting off the mean.
Its support is $\Gamma X$, since opposite ports are inverses.
Cauchy--Schwarz on the support gives
\[
 \frac{|\Gamma X|}{M}\ge F_1(p),\qquad
 F_j(p)=\frac{p}{\mu^j+(1-\mu^j)p}.
\]
This holds also for $X=\varnothing$. Substitution gives
$F_j=F_1^{\circ j}$. On $[0,1]$, $F_1$ is increasing, concave,
at least the identity and zero at zero.

Assume $\sum_i d_i<x$, since otherwise there is nothing to show.
Write $p=x/M$, $\rho=d_1/x$ and $d'=x-d_1$. First account for
$D_1$ only: we seek a lower bound $a_2$ on $|\Gamma X_1|$ with
\[
 a_2\ge d',\qquad M F_4(a_2/M)\ge 2d'.
\]

For $\rho\ge1/16$, put $a=1/(\mu+(1-\mu)p)$. Then
$|X_1|\ge x(a-\rho)$, so take $a_2=M F_1(p(a-\rho))\ge d'$.
The ratio of the target $2d'$ to the resulting guarantee is
\[
 \frac{2p(1-\rho)}{F_5(p(a-\rho))}
 =2(1-\rho)\left(\frac{\mu^5}{a-\rho}+(1-\mu^5)p\right)
 \le\frac{66335385765}{66571993088}<1 .
\]
Indeed the expression increases with $p$ and decreases with $\rho$,
since $a\ge1$ makes $(1-\rho)/(a-\rho)$ nonincreasing. Substitute
$p=3/8,\rho=1/16$.

For $\rho<1/16$ we need a stronger uniform argument: at
$p=3/8,\rho=0$ we have $F_6(p)<2p$ since $\mu^6>1/5$.
Use two steps together. Set
\[
 c'=\mu/2,\qquad v=\ind{D_1^c}\cdot\mathsf A\ind{X},
 \qquad w=\mathsf A v-c'\ind{X},
\]
where the dot denotes pointwise multiplication. The positive entries of
$w$ lie in $\Gamma X_1$, and their sum is at least the sum of $w$,
hence at least $(1-c'-\rho)x>0$ since $\mathsf A\ind{X}\le\mathbf 1$.
Symmetry gives $\langle\mathsf A v,\ind{X}\rangle=\norm{v}^2$.
Using the contraction on the mean-zero part of $v$ and $\sum v\le x$,
we obtain the cancellation
\[
 \begin{aligned}
 \norm{w}^2
 &\le(\mu-2c')\norm{v}^2+(1-\mu)x^2/M+(c')^2x\\
 &=x\bigl((c')^2+(1-\mu)p\bigr).
 \end{aligned}
\]
Cauchy--Schwarz on the positive entries bounds $|\Gamma X_1|$
below by $x(1-c'-\rho)^2/((c')^2+(1-\mu)p)$. Take $a_2$ to be
the larger of this and $d'$, also a lower bound since taking
neighbors cannot decrease size. Now
\[
 \frac{2d'}{M F_4(a_2/M)}
 \le 2(1-\rho)\left(
 \frac{\mu^4((c')^2+(1-\mu)p)}{(1-c'-\rho)^2}
 +(1-\mu^4)p\right).
\]
The right side increases with $p$ and is convex in $\rho$, since
$(1-\rho)/(1-c'-\rho)^2=1/(1-c'-\rho)+c'/(1-c'-\rho)^2$.
At $p=3/8$ the values of the right side for $\rho=0,1/16$ are
$6005355413/6379536384$ and $3252656955/3288334336$, both below one.

In either case set $a_{i+1}=M F_1(a_i/M)$ for $2\le i<6$.
Thus $d'\le a_i\le M$ and $a_6\ge2d'$. To account for all later
deletions, we have
\[
 |X_i|\ge a_i\left(1-\frac{\sum_{j=2}^i d_j}{d'}\right)
 \qquad(2\le i\le6).
\]
At time two subtract $d_2$ and use $a_2\ge d'$. For the induction
apply monotonicity and $F_1(\theta z)\ge\theta F_1(z)$ for
$0\le\theta,z\le1$ by concavity, then subtract $d_{i+1}$ using
$a_{i+1}\ge d'$. At time six this proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:routing}]
Fix a side containing the source but not the sink. Call an edge
crossing if it leaves this side. Of the $r_0$ requested slots at time
zero, let $X$ be those on the source side. Then $x=|X|\le3M/8$ and
$r_0-x$ source edges cross.
At time $i$ delete every slot whose split edge crosses the cut
and every slot receiving a crossing shear. These deletions cost
at most the number of crossing splits and incoming shears at that
time: charge each deleted slot to one such edge, which identifies
its slot uniquely. By induction the output of each slot in $X_i$
is on the source side, since neither the incoming shear from a
surviving predecessor nor the split can cross there.

The surviving time-six outputs fold to at least $|X_6|/2$ distinct
children. For each such child on the source side charge its edge to
the sink; for each other such child charge one crossing fold from a
surviving output. These edges have not been counted. By the deletion
bound the cut costs at least
\[
 (r_0-x)+\sum_i d_i+|X_6|/2\ \ge\ r_0 .
\]

Start with zero flow. Use breadth-first search, traversing unused
edges forward and used edges backward, marking vertices seen on
enqueue. Scan residual choices in original edge order, also for
backward arcs. List source edges by increasing requested slot, then
the remaining edges by tail in time and slot order, input before output
within a slot, children last, using port order at each tail. Toggle
the edges on the first path found to the sink. This preserves
conservation at internal vertices and raises the flow by one.
If no path exists, every original edge leaving the reached set is
saturated and every entering edge unused. Summing conservation gives
a cut costing exactly the flow value. Thus $r_0$ augmentations
succeed. The network has $O(b)$ vertices and edges, so even repeated
list scans take polynomial time.

All source edges are now used. By acyclicity, conservation and the
unit split and sink edges, each requested slot starts one path.
The paths are disjoint at every time and end at distinct children.
Mark the used shears and folds in the switch table and read off each
destination by following its path.
\end{proof}

\subsection{The program and the bank schedule}

For each half request just its distinct operand slots, in increasing
order in the current coordinates. Relabel every occurrence of each
operand by the destination from Lemma~\ref{lem:routing}. Recursively
compile the relabeled halves. Store the two mark tables followed by
the two child programs, left before right in each pair. A half
consisting entirely of padding still has its full table and program.
Thus the program lengths satisfy
\[
 P_1=6,\qquad P_b=2E_b+2P_{b/2}\quad(b>1).
\]

A leaf has four data slots. List the rational gates in opcode order,
within each opcode listing the distinct ordered operand tuples
lexicographically. Append the identity. There are
$3\cdot4+4\cdot3+4\cdot3\cdot2+1=49$ entries. Store the zero-based
index in six bits, most significant first. Code $48$ is padding, and
codes $49$ through $63$ also act as the identity. Write $G_z$ for the
resulting gate on the four slots at word $z$. Writing the program factor
first, the leaf operation is $\sum_z\ket{z}\bra{z}\otimes G_z$.

\smallskip\noindent
\emph{Directed switches.}
For sender $u$ and receiver $v$, in data order $(u,v)$ and basis
order $00,01,10,11$, let $\mathsf B$ have columns
\[
 \ket{00},\quad \zeta(\ket{01}+\ket{10}),\quad
 \zeta(\ket{01}-\ket{10}),\quad\ket{11},\qquad \zeta=(1+i)/2 .
\]
They are orthonormal. With mark $m$, the three gates in chronological
order are
\[
 \mathsf B^*_{uv},\qquad \mathrm{CZ}_{mu},\qquad \mathsf B_{uv}.
\]
The middle gate has phase $-1$ just when $m=u=1$. At mark zero
the product is identity. At mark one it is
$\mathsf B(\operatorname{diag}(1,-1)\otimes\id)\mathsf B^*$,
which fixes $00$, exchanges $01,10$, and \emph{negates} $11$.
Thus the triple is not a controlled swap on unrestricted data. We use
the sign-free map $\ket{x}\ket{0}\mapsto\ket{0}\ket{x}$ at mark one,
and its inverse on the image. All three gates are exact unitaries
over $\Q(i)$. For clarity, in a matrix-unit expansion write the two
factors of $\mathsf B$ in sender, receiver order. Taking the formal
adjoint reverses those factors, so the first appearances for
$\mathsf B^*$ are receiver, sender, although the displayed matrix
convention is unchanged. For $\mathrm{CZ}$ the mark comes first.

\smallskip\noindent
\emph{Forward layers.}
For child $a=0,1$, run the colors in order using its own marks.
Color $j$ occupies layers $3j,3j+1,3j+2$, one for each gate of the
triple, in table order within the layer. The switch triples within
a color are disjoint, including their marks. A direct table connects
parent to child. In the large network the first step goes from
parent data to the first parent scratch array; times $1,3,5$ use
this array, times $2,4,6$ the second. The fold goes from the second
array to the child data. Even a shear fixing a slot index connects
different qubits.

Swap the selected subprogram bit by bit with the child program,
parent bit first in each $\swap$. Bit $k$ of the child exchanges
with bit $2E_b+aP_{b/2}+k$ of the parent. For $b>2$ use one final
layer in increasing bit order, padding with identities of empty
support to width $u_b=2^{\ceil{\log_2 P_{b/2}}}$. For $b=2$ there
is no additional layer. Color three has only two switches: append
the swaps for bits $2j,2j+1$ to layer $9+j$ for $j=0,1,2$.
These swaps are disjoint from all marks and data, so they commute
with the entire switch calculation.

In particular, at the bottom, per child, the eight parent data slots
occur in $3,3,6,6,6,6,6,6$ forward gates respectively, and the four
child data slots in $6,6,8,8$. Indeed a sender occurs three times
per incident switch and a receiver twice. Each child program bit
occurs once per child; each parent program bit occurs once across
the two children, as a mark or a swap operand.

Let $\Lambda_{b,a}$ be the product of the forward layers, first
layer on the right. After the call unload by taking the adjoints
in reverse chronological order, including the interleaved swaps.
With $U_1$ the leaf operation the work recursion is
\[
 U_b=(\Lambda_{b,1}^*U_{b/2}\Lambda_{b,1})
     (\Lambda_{b,0}^*U_{b/2}\Lambda_{b,0}).
\]
The same lower banks serve both calls.

\begin{lemma}\label{lem:compiler}
The compiler succeeds on every valid input. The product $U=U_n$
is unitary on the entire work space. Let $J_0$ insert arbitrary
retained data in the root, write the compiled root program, and
set all unused root slots, all scratch and all lower banks to zero.
Then
\[
 UJ_0=J_0G_{\mathrm{rat}}.
\]
With $P_{\rm in}$ imposing this initialization and the fixed retained
tags, and $Q_{\rm rej}$ projecting onto zero at the retained root
output, set $Q=U^*(\id-Q_{\rm rej})U$. On YES some unit
$x\in\ran P_{\rm in}$ has $\norm{Qx}\ge t_Y$; on NO
$\norm{QP_{\rm in}}\le t_N$.
\end{lemma}

\begin{proof}
The request bound counts operand occurrences and so applies after
every relabeling. Distinct operands remain distinct; every placed
leaf belongs to the menu. Hence the recursion succeeds. Each layer
is a product of disjoint unitaries, and the leaf is unitary on every
program sector. The recursion proves full-space unitarity without
assuming consistent marks or blank banks.

Now fix the compiled word. Within each color disjointness lets us
group the three sublayers into complete triples. Unmarked triples
then cancel, even if other colors use the same slots. Within a
single routing step the \emph{marked} switches are disjoint across
all colors by Lemma~\ref{lem:routing}. Starting with blank scratch
and child data, the first step moves exactly the requested qubits
to distinct blank receivers and leaves zeros at their sources.
For a direct table this finishes the data transfer. In the large
network every path continues exactly once at each step. After
each shear step only its path slots in the receiving array carry
data; the other scratch array is blank. Indeed each sending scratch
array is emptied before it is reused, and no other slots are written
by enabled transfers. The fold empties the last array. This argument
tracks logical qubits, not the values of their bits. It applies at
completed steps, not to partial sublayers.

On basis words this gives a bijection from arbitrary parent data
with blank auxiliaries and the prescribed program onto the
corresponding loaded words: the untouched parent slots and assigned
child slots are arbitrary, the vacated parent slots, unassigned
child slots and scratch are blank, and the chosen subprogram has
exchanged places with the blank child program. There is no phase.
Hence the load is an isometry onto the span of those words, also
with arbitrary entangled spectators. Its adjoint accepts arbitrary
updates within that span.

Induct on block height, starting with the controlled leaf. The child
now has exactly the program compiled in its coordinates. By induction
it performs its instructions and restores its program, scratch and
lower banks. The instructions act only on assigned slots, so unused
child slots remain blank. The inverse load therefore returns the
program and updated data and clears the child. In the parent
coordinates this is the desired half product: each relabeled gate
uses the same ordered operands under the slot identification. The
second half consequently receives the updated values on all shared
wires. This proves the block action and hence the claimed identity
at the root, since padding acts trivially.

The initial space is precisely the image under $J_0$ of the retained
tag subspace: fix the nonfree retained tags, unused root slots, root
program, root scratch and lower banks, omitting only the $f$ free
bits. Of the $D_{\rm work}$ work qubits, $D_{\rm work}-f$ therefore
receive single-bit tests. Since
$(\id-Q_{\rm rej})J_0=J_0Q_1$, unitarity gives
$\norm{QJ_0u}=\norm{Q_1G_{\mathrm{rat}}u}$. Lemma~\ref{lem:rational}
gives both bounds, using $\norm{P_{\rm in}}\le1$ on NO. In particular
at height one the YES vector is accepted with certainty and
$QP_{\rm in}=0$ on NO.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:widths}}\label{proof:widths}

\begin{proof}
A stored layer is indexed by the receiving height $t$, with parent
size $b=2^{t+1}$, and a forward index starting at zero. Its width
counts disjoint gate slots, not the qubits in a bank. Write $\ell_b$
for the number of layers and $T_b$ for their total width at this
size. The switch counts of Lemma~\ref{lem:routing} and the program
swaps give the following ordered lists, writing $m\times r$ for
$m$ consecutive layers of width $r$:
\[
\begin{array}{c|c|l}
 b&\ell_b&\text{forward widths}\\ \hline
 2&12&12\times4\\
 4,8,16,32&6\delta+1&6\delta\times(2b),\ u_b\\
 b\ge64&151&144\times(4b),\ 6\times(2b),\ u_b .
\end{array}
\]
Here $\delta=3b/4+1$ in the middle row. Thus $T_2=48$ and
$T_b=3E_b+u_b$ for $b>2$. All widths are dyadic and at least four.
Above the bottom the only widths below sixteen are the twenty-four
width-eight layers at $b=4$.

For $b=2^j$ let $w_j=T_b/b$ and let $z_j$ be the largest width
at that size divided by $b$. Direct substitution gives
\[
\begin{array}{c|rrrrr}
 j&1&2&3&4&5\\ \hline
 P_b/b&20&52&108&212&412\\
 w_j&24&64&116&220&428\\
 z_j&2&16&32&64&128
\end{array}
\]
Thereafter $P_b/b$ increases by $392$ per doubling. For $j\ge6$,
\[
 P_{b/2}/b=196(j-5)+10,\qquad
 z_j=u_b/b=[196(j-5)+10]_2,\qquad w_j=588+z_j ,
\]
where $[x]_2$ rounds up to a power of two. In particular
$P_b=\Theta(b(1+\log_2 b))$. Since $[x]_2<2x$ for $x>0$, the
formulas and table give
\[
 12(j+1)\le w_j\le392j,\qquad 12\le\ell_b\le151.
\]

Let $\mathcal P$ concatenate the width lists in increasing $t$.
Both children and both directions share each stored layer, as do
all $n/b$ parent blocks of size $b$. Thus in the traversal list
$\mathcal O$ each such layer occurs $4n/b$ times, and
$|\mathcal O|=\sum_{j=1}^h(4n/2^j)\ell_{2^j}$. Consequently
\[
 \begin{aligned}
 12h\le J&=|\mathcal P|=\sum_{j=1}^h\ell_{2^j}\le151h,\\
 T_0&=\sum_{r\in\mathcal P}r=\sum_{j=1}^h 2^j w_j,\qquad
 \sum_{r\in\mathcal O}r=4V=4n\sum_{j=1}^h w_j .
 \end{aligned}
\]
In particular $48\le4J\le T_0\le V$. Keeping the last summand
for the lower bound on $T_0$ and using $\sum_{j=1}^h2^j<2n$
for its upper bound gives
\[
 \begin{aligned}
 12n(h+1)&\le T_0\le784nh,\\
 6n(h+1)^2&\le V\le196nh(h+1).
 \end{aligned}
\]
For the second line sum the two bounds on $w_j$, using
$h(h+3)\ge(h+1)^2$. Thus in particular the total traversed width
is at most $784n(h+1)^2$.

The maximum $r_*=\max\mathcal P$ is $nz_h$ since the $z_j$ are
nondecreasing. It is $4$ at height one and $u_n$ for $h\ge2$.
The table and formula imply $r_*\ge4n(h+1)$ for $h\ge2$, and
$r_*\ge26n$ for $h\ge3$. Thus $r_*^2\le Q_2=\sum_{r\in\mathcal P}r^2
\le T_0^2$ gives
\[
 12n^2(h+1)^2\le Q_2\le784^2 n^2(h+1)^2,
\]
using $Q_2=192$ at height one.

We will also need $4r_*\le V$. For $h\ge5$ put $k=h-5$.
Summing $w_j\ge588+196(j-5)+10$ for $6\le j\le h$ gives
\[
 V/n\ge852+696k+98k^2 .
\]
For $k\ge8$ this is at least $8(196k+10)>4z_h$:
the difference in the first comparison is $68$ at $k=8$ and
increases thereafter. For the remaining heights, the table gives
$V/n=24,88,204,424,852$ through height five. For heights six
through twelve the same recurrence gives
\[
\begin{array}{c|rrrrrrr}
 h&6&7&8&9&10&11&12\\ \hline
 z_h&256&512&1024&1024&1024&2048&2048\\
 V/n&1696&2796&4408&6020&7632&10268&12904 .
\end{array}
\]
In each case $V/n\ge4z_h$.

Finally count one bank per height, in order from leaf to root,
with data, program and then the two scratch arrays when present:
\[
 D_{\rm work}=\sum_{j=0}^h
 \left(4\cdot2^j+P_{2^j}+8\cdot2^j\ind{j\ge6}\right)
 \le 2T_0+10 .
\]
Indeed $2T_b-P_b\ge4E_b\ge12b$ for $b>2$ by
$u_b\ge P_{b/2}$; the bottom has $2T_2-P_2=56\ge24$.
The leaf contributes ten. At height one
$(J,T_0,V,D_{\rm work})=(12,48,48,58)$, and at height two
these values are $(37,304,352,282)$. With $T_0\ge48$ and
$4J\le T_0$, the register counts derived in \S\ref{sub:register-counts} give
\[
 t_*=254+8J-h+16T_0\le24T_0,\qquad
 q=254+D_{\rm work}+8J+18T_0\le28T_0 .
\]
Since $h\le H\le h+1\le2h$, these estimates give the claimed
orders. Also $D_{\rm work}=\Theta(nH)$ since the root program alone
has length $\Theta(nH)$. There are $2n-1$ blocks to compile.
Even constructing their ordered tables
separately and repeating a route search for each operand takes
polynomial time in $\inlen$.
\end{proof}

\subsection{The unary Feynman--Kitaev benchmark}\label{app:unary}
We use the unary clock of \cite[arXiv v2, eqs.~(5)--(7), (16)--(17),
(49)--(51)]{cln} with fixed exterior bits. We restore the factor $1/2$
to make propagation a projector and derive the mean gap at the original
gate count $N$, without repetition.

Keep only the operands and the output. Expand each Toffoli exactly into
one- and two-qubit gates: conjugate a controlled-controlled $Z$ by
Hadamards on the target, and implement its phase using
\[
 4xyz=x+y+z-(x\oplus y)-(y\oplus z)-(z\oplus x)+(x\oplus y\oplus z).
\]
Compute each parity with $\cnot$ gates, apply $T$ or $T^*$ according to
its sign, and uncompute. With at most nine idle steps the length is
$T_{\rm c}=\Theta(N)$ with $T_{\rm c}\ge10$. Use the circle approximation
of Lemma~\ref{lem:rational} at this length to obtain unitaries $U_j$ over
$\Q(i)$ within $1/(1000T_{\rm c})$ per gate in operator norm. Telescoping
bounds the final state error by $1/1000$, hence the acceptance error by
$2/1000$. Thus the original YES promise ($\ge 2/3$ for some initialized
witness) gives acceptance at least $0.65$, and the NO promise ($\le 1/3$
for every such witness) gives acceptance at most $0.35$.

Legal times are $1^t0^{T_{\rm c}-t}$. Penalize each adjacent $01$, test
each fixed input bit when the first clock bit is zero, and penalize
rejection when the last is one. For each $j$ add the propagation projector
\[
 \frac12\begin{pmatrix}\id&-U_j^*\\-U_j&\id\end{pmatrix}
\]
in the basis of clock bit $j$, active only when its left and right
neighbors are $1$ and $0$, respectively, with those values supplied at
missing ends. This gives $m_0=\Theta(T_{\rm c})$ projectors of locality at
most five: there are $T_{\rm c}-1$ adjacency tests, $T_{\rm c}$ transitions,
at most $3N+1$ input tests and one output test. The guarded flips preserve
legality, so the illegal subspace is invariant and the sum costs at least
one there.

On legal slices undo the first $t$ gates to obtain work vectors $x_t$.
Let $P$ project onto valid initializations and $Q$ onto acceptance pulled
back through the full circuit. The sum energy $E=\sum_{j=0}^{T_{\rm c}+1}e_j$
consists of the input cost $e_0\ge\norm{(\id-P)x_0}^2$ and
\[
 e_j=\tfrac12\norm{x_j-x_{j-1}}^2\quad(1\le j\le T_{\rm c}),
 \qquad e_{T_{\rm c}+1}=\norm{(\id-Q)x_{T_{\rm c}}}^2.
\]
On NO, $\norm{QP}\le\sqrt{0.35}<3/5$. For $\mathcal Vx=(Px,Qx)$ the diagonal
blocks of $\mathcal V\mathcal V^*$ are projections and the off-diagonal
blocks have norm $\norm{QP}$. Hence $P+Q=\mathcal V^*\mathcal V\preceq(8/5)\id$. Telescoping from each end
and applying Cauchy--Schwarz gives
\[
 \tfrac25\norm{x_t}^2
 \le \norm{(\id-P)x_t}^2+\norm{(\id-Q)x_t}^2
 \le (2t+1)\sum_{j=0}^t e_j
   +\bigl(2(T_{\rm c}-t)+1\bigr)\sum_{j=t+1}^{T_{\rm c}+1}e_j .
\]
After summation over $t$ the coefficient of each $e_j$, endpoints included,
is $(T_{\rm c}+1)^2+2j(T_{\rm c}+1-j)\le 3(T_{\rm c}+1)^2/2$.
Since $\sum_t\norm{x_t}^2$ is the squared norm of the legal component and
the illegal sector costs at least one, the sum energy of every unit vector
is at least $4/[15(T_{\rm c}+1)^2]$.

On YES choose an initialized unit $u$ with $a=\norm{Qu}$ and $a^2\ge0.65$, so $a>4/5$.
Interpolate linearly from $u$ to $Qu/a$ in $T_{\rm c}$ equal steps. Both
endpoint costs vanish. The two unit endpoints have inner product $a$,
so $E=(1-a)/T_{\rm c}$ and each slice has squared norm at least $(1+a)/2$.
The resulting Rayleigh quotient is at most
\[
 \frac{2(1-a)}{T_{\rm c}(T_{\rm c}+1)(1+a)}
 \le \frac{1}{4(T_{\rm c}+1)^2}\qquad(T_{\rm c}\ge10).
\]
Dividing the threshold difference by $m_0$ gives the uniform mean gap
$1/[60m_0(T_{\rm c}+1)^2]=\Theta(N^{-3})$. Replacing each projector $h$
by $(\id+h)/2$ to put the baseline at $1/2$ halves this gap.

\begin{lemma}[Ceiling for the unary checks]\label{lem:unary-ceiling}
Let $L=T_{\rm c}$ and let $h_1,\ldots,h_{m_0}$ be the unshifted
projectors above. For any weights $w_i\ge0$ with $\sum_i w_i=1$, put
$K_w=\sum_i w_i h_i$. If $\rho$ is the total weight of the propagation
checks, then
\[
 e(K_w)\le\frac{3\rho}{L(L+1)(2L+1)}.
\]
For the uniform mean this is $3/[m_0(L+1)(2L+1)]$.
\end{lemma}

\begin{proof}
Choose any initialized unit vector $u$. In the frame with the gates
undone, use the legal history $x_t=(1-t/L)u$, $0\le t\le L$.
The input tests vanish at $t=0$, the final amplitude is zero, and
the clock is legal throughout. Each propagation projector contributes
$\tfrac12\norm{x_t-x_{t-1}}^2=1/(2L^2)$ before normalization. The
squared norm of this history is
\[
 \sum_{t=0}^L (1-t/L)^2=\frac{(L+1)(2L+1)}{6L}.
\]
Dividing $\rho/(2L^2)$ by this norm squared gives the claimed
Rayleigh quotient. For equal weights $\rho=L/m_0$.
\end{proof}

On a NO input, $0\le A_w<B_w\le e(K_w)$ implies
$N^3(B_w-A_w)<3/2$, since $L\ge N$ and $\rho\le1$.
By Theorem~\ref{thm:main}, $N^3(B-A)$ eventually exceeds $3/2$.
Thus the spin clock eventually beats every such reweighting on NO
inputs, even with input-dependent weights. This bound concerns only
the specified unary checks.

\section{The spin comparison}\label{sec:spin}

Use the center and gauge of Definition~\ref{def:center}, with
$\ell=2r$ flags and $r\ge4$. We first identify the local operators,
then bound their sum on the entire space.

Each $\mathcal U_i$ is unitary, acting as $\id$ and $U_i$ on the two
orthogonal control sectors.  These factors commute by disjointness.
At a flag word the gauge applies exactly the $U_i$ with $A_i=1$, leaving
the word unchanged.  Suppose the two ends carry the same work vector $w$
in the frame with the gauge undone.  In physical coordinates they then
carry $w$ at the all-zero word and $(\prod_i U_i)w$ at the all-one word.
Traversing from full to empty gives the inverse with the same forward gates.

\subsection{Dressing the local terms}
Each choice of child and direction for a physical layer has its own
update label.  Let $\Pi$ project onto this label.  In the qubit realization
$\Pi$ tests the corresponding stage bit for $1$ and tests no other bit.
Thus load and unload have distinct guards even though they use the same
arrays.  The full contribution is
\[
  \Pi\mathcal U C_r\mathcal U^*=(\Pi\mathcal U)C_r(\Pi\mathcal U)^*,
\]
since the guard commutes with the gauge and the flag operators.  Thus on
any vector $\psi$ the contribution is the form of $C_r$ on
$\mathcal U^*\Pi\psi$, without renormalization.  The guard applies to the
exchanges as well as to the spin product.

For a cross pair, put
\[
  G_{ij}=4(\id-\swap_{A_i B_j})
        +\tfrac12 Y_{A_i}Y_{B_j}+\tfrac12\delta_{ij}\id .
\]
Then the guarded center is
\[
 \frac{\Pi}{r^2}\left(
   \sum_{i,j}\mathcal U_i G_{ij}\mathcal U_i^*
   +\sum_{i<j}Y_{B_i}Y_{B_j}\right).
\]
Indeed, the mixed Pauli products sum to $Y_BY_A/2$, and the $r$
identity halves and the unordered pairs give $Y_B^2/2$. All controls
except $\mathcal U_i$ commute with $G_{ij}$ and cancel against their
adjoints; all cancel on the second sum. Hence at most one work pair
joins the stage bit and the two flags. Appendix~\ref{sec:physical}
bounds the norm of each piece.

\subsection{The cost of breaking symmetry}
Let $P$ be the orthogonal projection onto the vectors fixed by all
permutations of the $\ell$ flags.  For a set $M$ of flag sites let $K_M$
sum $\id-\swap_{ab}$ over unordered pairs of distinct sites in $M$, and
write $K_{\mathrm{all}}=K_{A\cup B}$. Each summand is positive since
a swap is a Hermitian involution. We first prove
\[
 K_{\mathrm{all}}\succeq \ell(\id-P).
\]
All flag identities and inequalities below extend to arbitrary finite
spectator registers: expand in an orthonormal spectator basis and sum
the resulting flag forms.

Identify a computational word with its set $M$ of
ones.  Write $\mathcal V_k$ for the span of the words of weight $k$.
Permutations preserve weight and act transitively within each slice:
match the two sets of ones and then their complements.  An invariant
vector is therefore constant on each slice, and the vectors
\[
  \ket{k}=\binom{\ell}{k}^{-1/2}\sum_{|M|=k}\ket{M},
  \qquad 0\le k\le\ell,
\]
form an orthonormal basis of the symmetric subspace.  Thus $P$ averages
separately on every slice, and the orthogonal complement is the direct
sum of the zero-sum spaces $\mathcal V_k^0=\mathcal V_k\ominus\C\ket{k}$.
For a spectator space $\mathcal E$ this gives
\[
  \ran(P\otimes\id_{\mathcal E})=
    \left\{\sum_{k=0}^\ell \ket{k}\otimes w_k : w_k\in\mathcal E\right\}.
\]
A vector $\sum_M\ket{M}\otimes v_M$ is orthogonal to this space precisely
when $\sum_{|M|=k}v_M=0$ for every $k$.

For $0\le k<\ell$, let $B_k:\mathcal V_k\to\mathcal V_{k+1}$ be the
inclusion matrix, sending $\ket{M}$ to the sum over all ways of adding
one site.  Its adjoint deletes one site.  The row and column sums of
$B_k$ are $k+1$ and $\ell-k$, respectively, so inclusion and deletion
take constants to constants and zero sums to zero sums.  Set
$B_{-1}=B_\ell=0$ and $G_k=B_{k-1}B_{k-1}^*$.  On $\mathcal V_k$ we have
\[
  \left.K_{\mathrm{all}}\right|_{\mathcal V_k}
       =k(\ell-k+1)\id-G_k,\qquad
  B_k^*B_k=G_k+(\ell-2k)\id .
\]
Indeed, $G_k$ counts common deletions and $B_k^*B_k$ common extensions.
Their diagonals are $k$ and $\ell-k$.  For two distinct words, both
counts are one if the words differ by replacing a single site, and zero
otherwise: the only possible common sets are the intersection and union.
Exactly $k(\ell-k)$ swaps move a given word, and each replacement occurs
once, giving the diagonal and the negative off-diagonal entries of the
exchange sum.

For $1\le k\le r$ we claim that on $\mathcal V_k^0$ the norm of $G_k$
is at most
\[
  \lambda_k=k(\ell-k+1)-\ell=(k-1)(\ell-k).
\]
At $k=1$, $B_0^*$ sums the coefficients, so $G_1$ vanishes there.
If the claim holds at $k<r$,
the second Gram identity gives, for $y\in\mathcal V_k^0$,
\[
  \norm{B_k y}^2\le (\lambda_k+\ell-2k)\norm{y}^2
     =\lambda_{k+1}\norm{y}^2.
\]
Apply this to $y=B_k^*x$ for $x\in\mathcal V_{k+1}^0$.  Then
\[
  \norm{G_{k+1}x}^2
     \le \lambda_{k+1}\langle x,G_{k+1}x\rangle
     \le \lambda_{k+1}\norm{x}\,\norm{G_{k+1}x}.
\]
Cancel the last norm when nonzero to obtain the induction step.  The
first Gram identity now gives $K_{\mathrm{all}}\succeq\ell\id$ on these
zero-sum spaces.  Complementing every bit commutes with every swap and
identifies the slice at $k$ with that at $\ell-k$, including their uniform
lines.  This covers the upper half, and the two extreme slices have no
zero-sum component.  Since swaps preserve the slices and fix each uniform
vector, the asserted lower bound follows on the whole space.

\subsection{Proof of Lemma~\ref{lem:spin}}\label{proof:spin}

\begin{proof}
We need the exchange between arrays, not the sum over all pairs.
To isolate it, use all three Pauli axes.
Write $\sigma^x=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$,
$\sigma^y=Y$ and $\sigma^z=\operatorname{diag}(1,-1)$.  For distinct sites,
\[
  2\swap_{ab}=\id+\sigma^x_a\sigma^x_b+Y_aY_b+\sigma^z_a\sigma^z_b .
\]
Indeed, $\id+\sigma^z_a\sigma^z_b$ doubles $\ket{00}$ and $\ket{11}$
and annihilates $\ket{01}$ and $\ket{10}$.  The other two terms cancel
on the first pair and exchange the last two vectors with coefficient two.

Let $\mathbf J_M$ be the triple of Pauli sums on $M$, with its square
meaning the sum of the three coordinate squares.  For $t=|M|$ the
diagonal sites contribute $3t\id$ and each unordered pair occurs twice:
\[
  \mathbf J_M^2=3t\id+2\sum_{\substack{a,b\in M\\a<b}}(2\swap_{ab}-\id)
      =t(t+2)\id-4K_M .
\]
Put $\mathbf T=\mathbf J_A+\mathbf J_B$ and
$\mathbf D=\mathbf J_B-\mathbf J_A$; their $y$ coordinates are $T$ and
$D_y$. The mixed products cancel axis by axis in
$\mathbf D^2+\mathbf T^2=2(\mathbf J_A^2+\mathbf J_B^2)$. Keeping
the within-array exchanges in this identity gives
\[
 \begin{aligned}
 \mathbf D^2
   &=4r(r+2)\id-8(K_A+K_B)-\mathbf T^2\\
   &=4r\id-4K_{\mathrm{all}}+8K_\times ,
 \end{aligned}
\]
since $\mathbf T^2=2r(2r+2)\id-4K_{\mathrm{all}}$ and
$K_A+K_B=K_{\mathrm{all}}-K_\times$.

For any $v$ write $v_\parallel=Pv$, $v_\perp=(\id-P)v$ and
$\kappa=\langle v,K_\times v\rangle$. As $K_\times P=0$,
$\kappa$ is also the exchange form on $v_\perp$. Dropping two
Hermitian squares and using the all-pairs bound gives
\[
 \norm{D_y v_\perp}^2
 \le\langle v_\perp,\mathbf D^2 v_\perp\rangle
 \le 8\kappa-4r\norm{v_\perp}^2 .
\]
Thus $K_\times\succeq (r/2)(\id-P)$ and
$\norm{D_y v_\perp}^2\le8\kappa$.

The total $T$ commutes with $P$ by permutation invariance, and with
$D_y$ because the single-site $Y$ operators commute. Exchanging the
arrays fixes every symmetric vector and reverses the sign of $D_y$,
so $PD_yP=0$. Consequently
\[
 r^2 C_r=\tfrac14(T^2+TD_y)+4K_\times,\qquad
 P(r^2 C_r)P=\tfrac14 PT^2P .
\]
This is a compression, not an assertion that the center preserves
symmetry. The mixed term between the two spaces still has to be paid.

For symmetric $z$, two identities locate and bound its image:
\[
 K_\times D_y z=2rD_y z,\qquad
 (2r-1)\norm{D_y z}^2=4r^2\norm{z}^2-\norm{Tz}^2 .
\]
Indeed, moving a cross swap through $D_y$ and using that it fixes $z$
gives
\[
 (\id-\swap_{A_i B_j})D_y z=2(Y_{B_j}-Y_{A_i})z .
\]
Sum over $i,j$ for the first identity. For the second, let $\rho$ be
the common value of $\langle z,Y_aY_b z\rangle$ for ordered distinct
sites. The signs in $D_y$ sum to zero and their squares sum to $\ell$,
so the off-diagonal sign products sum to $-\ell$. Thus
\[
 \norm{D_y z}^2=\ell\norm{z}^2-\ell\rho,\qquad
 \norm{Tz}^2=\ell\norm{z}^2+\ell(\ell-1)\rho .
\]
Eliminating $\rho$ gives the claim.

Set $x=\norm{Tv_\parallel}$ and $y=\norm{Tv_\perp}$. Apply these identities to
$z=Tv_\parallel$. For $w=D_y Tv_\parallel$, Cauchy--Schwarz in the positive form of
$K_\times$ gives
\[
 \begin{aligned}
 \abs{\langle Tv_\parallel,D_y v_\perp\rangle}^2
   &=\frac{\abs{\langle w,K_\times v_\perp\rangle}^2}{(2r)^2}
     \le\frac{\norm{w}^2\kappa}{2r}\\
   &\le\frac{2r}{2r-1}x^2\kappa\le\tfrac87 x^2\kappa .
 \end{aligned}
\]
Here the last step uses $r\ge4$. Since $TD_y$ is Hermitian with zero
symmetric compression, its two mixed terms are conjugates. Hence
\[
 \begin{aligned}
 \abs{\langle v,TD_y v\rangle}
   &\le 2\abs{\langle Tv_\parallel,D_y v_\perp\rangle}
       +y\norm{D_y v_\perp}\\
   &\le 2x\sqrt{8\kappa/7}+y\sqrt{8\kappa}\\
   &\le x^2/10+(80/7)\kappa+y^2+2\kappa ,
 \end{aligned}
\]
by completing two squares. Now $\norm{Tv}^2=x^2+y^2$ by orthogonality.
Substitution in the center leaves the simultaneous lower bound
\[
 \langle v,r^2 C_r v\rangle
 \ge \tfrac9{40}x^2+
       \left(4-\tfrac14\left(\tfrac{80}7+2\right)\right)\kappa
 =\tfrac9{40}\norm{TPv}^2+\tfrac9{14}\kappa .
\]
\end{proof}

\section{Paying for the endpoints}\label{sec:contact}

An update should couple to an ordinary clock position only when the two
flag arrays spell a prescribed word. Testing the word directly would read
all $2r$ flags. Instead, each disagreeing flag makes a private coordinate
available to absorb the discrepancy between the two positions. Away from
the endpoint we can then minimize the link energy to zero, but we must
still count the mass of the private coordinates.

\subsection{Local contacts}

A stage label indexes a summand in the direct sum of copies of the
work, traversal and flag space. Fix an update for a dyadic width
$r\ge4$. Each end $\epsilon\in\{0,1\}$ has an ordinary neighbor and
its own $2r$ mediator labels, one per active flag. The target word is
$\omega_\epsilon=\epsilon^{2r}$. The center acts at the update alone.

Fix one contact $e$, at end $\epsilon$, and work in physical coordinates
before undoing $\mathcal U$. Write $x,u,z_i$ for the ordinary, update
and mediator amplitudes. The partial isometry $W_e$ acts on the
\emph{ordinary} amplitude toward the update, in either traversal direction.
It is $\id$ at a connector, $\ket{0}\bra{0}$ at a parent and
$\ket{0}\bra{a}$ at a child with bit $a$, the latter two on the path bit
$p_t$ at the receiving height (Appendix~\ref{sec:traversal}).

Put $b_*=\ceil{r^{1/4}}$. At a fixed active word $\omega$, suppress the
argument in $x(\omega),u(\omega),z_i(\omega)$; these are arbitrary
vectors in the remaining registers. Write
\[
 I=\{i:\omega_i\ne\epsilon\},\qquad k=\abs{I},\qquad
 \Delta=u-b_*W_e x .
\]
The contact form at this word is $\mathcal L_\omega$, where
\[
 \begin{aligned}
 r b_*^2\mathcal L_\omega
 &=\norm{-\Delta+b_*^{-1}{\textstyle\sum_{i\in I}}z_i}^2\\
 &\quad+\frac{1}{b_*^2}\left(
     \sum_{\substack{i<j\\i,j\in I}}\norm{z_i-z_j}^2
     +\sum_{i\notin I}\norm{z_i}^2\right).
 \end{aligned}
\]
The additional charge on the ordinary vector is
\[
 (\eta+b_*^4\alpha)k\norm{x}^2+
 \ind{e\ \mathrm{parent}}\,\eta\norm{(\ket{1}\bra{1})_{p_t}x}^2 .
\]
Here the parent test occurs at the empty end of layer zero. Neither
charge depends on the mediators. Sum both the squares and the ordinary
charges over $\omega$.

No term needs a test of the whole word. Let $E_i$ project onto flag $i$
disagreeing with $\epsilon$. Before restricting to a word, the squared
row norms sum to $r b_*^2\sum_\omega\mathcal L_\omega$. The rows are
one main row, one difference per $i<j$ and one pin per $i$:
\[
 b_* W_e x-u+b_*^{-1}\sum_i E_i z_i,\qquad
 b_*^{-1} E_i E_j(z_i-z_j),\qquad b_*^{-1}(\id-E_i)z_i .
\]
Indeed the projections are diagonal and commute with $W_e$. On expanding
a square, the product of row entries $D_a^*D_b$ multiplies the stage
matrix unit $\ket{a}\bra{b}$. For $i\ne j$ the mediator cross terms
cancel between the first and second rows. The remaining diagonal
operator at $z_i$, in units of $1/(r b_*^4)$, is
\[
 E_i+\sum_{j\ne i}E_i E_j+(\id-E_i)
   =\id+\sum_{j\ne i}E_i E_j .
\]
The cancellation holds before the stage matrix units are replaced by
qubit operators, so also after that linear substitution. See
Appendix~\ref{sec:physical} for the grouping into local pieces.
At a fixed word we now abbreviate $\mathcal L_\omega$ to $\mathcal L$.

\begin{lemma}[Optimal mediators]\label{lem:optimizer}
At each word set
\[
 z_i^*=\begin{cases}
     (b_*/k)\Delta,& k>0,\ i\in I,\\
     0,&\text{otherwise},
   \end{cases}
 \qquad e_i=z_i-z_i^*.
\]
For fixed $x,u$ the tuple $z^*$ uniquely minimizes $\mathcal L$, with
the exact splitting
\[
 \mathcal L=\frac{\ind{k=0}}{r b_*^2}\norm{\Delta}^2+E_{\mathrm{res}},
 \qquad
 E_{\mathrm{res}}=\frac{k\sum_{i\in I}\norm{e_i}^2+
                      \sum_{i\notin I}\norm{e_i}^2}{r b_*^4}.
\]
The minimizing tuple and the residual satisfy
\[
 \sum_i\norm{z_i^*}^2=
 \begin{cases}
   b_*^2\norm{\Delta}^2/k,& k>0,\\
   0,& k=0,
 \end{cases}
 \qquad \sum_i\norm{e_i}^2\le r b_*^4 E_{\mathrm{res}} .
\]
\end{lemma}

\begin{proof}
For $k=0$ the first square is $\norm{\Delta}^2$ and all mediators are
pinned to zero. For $k>0$ the proposed values sum to $b_*\Delta$ on $I$
and are equal there. Subtracting them leaves the differences
unchanged and turns the first square into
$b_*^{-2}\norm{\sum_{i\in I}e_i}^2$. Expanding half the ordered sum gives
\[
 \sum_{\substack{i<j\\i,j\in I}}\norm{e_i-e_j}^2
 = k\sum_{i\in I}\norm{e_i}^2-\norm{{\textstyle\sum_{i\in I}}e_i}^2,
\]
so the squared sums cancel. Each residual coordinate has multiplicity
at least one, proving the bound and uniqueness. For $k>0$ the mass at
the minimum is $k\norm{(b_*/k)\Delta}^2$.
\end{proof}

Inserting all minimizing tuples gives a linear lift of the primary
amplitudes. The squared distance to this lift is at most the summed
residual energy times
$C_{\mathrm{res}}=r_*\ceil{r_*^{1/4}}^4$, by monotonicity in $r$.
This uses the original amplitudes, without any format restriction.
At a mismatch the part of $z^*$ due to $x$ alone has squared norm
\[
 \frac{b_*^4}{k}\norm{W_e x}^2\le b_*^4 k\norm{x}^2 .
\]
Thus the $b_*^4\alpha$ portion of the flag charge pays $\alpha$ times
this mass. The ordinary and update contributions to the same mediator
need not be orthogonal.

\subsection{The even path}\label{sub:even}

Undo the gauge on the update by putting $v=\mathcal U^*u$.
Let $\ket{k}$ be the normalized uniform vector on words of weight $k$
among the $2r$ flags. With $d_k=\sqrt{(k+1)(2r-k)}$ we have
\[
 T\ket{k}=\mathrm i d_k\ket{k+1}-\mathrm i d_{k-1}\ket{k-1},
\]
with nonexistent terms omitted. For $k<2r$ a word of weight $k+1$ has
$k+1$ preimages of weight $k$ under a single upward flip. Thus the
coefficient of $\ket{k+1}$ in $T\ket{k}$ is
\[
  \mathrm i(k+1)\sqrt{\binom{2r}{k+1}\big/\binom{2r}{k}}=\mathrm i d_k.
\]
The reverse coefficient follows by Hermiticity.

The binomial factors of \S\ref{sec:contacts} determine the slice amplitudes:
\[
 \beta_i=4^{-i}\binom{2i}{i},\qquad
 a_j^2=\frac{\beta_j\beta_{r-j}}{\beta_r},\qquad a_j>0\quad(0\le j\le r).
\]
Here $a_0=a_r=1$ and $a_{r-j}=a_j$. Since
$\beta_{i+1}/\beta_i=(2i+1)/(2i+2)$, for $j<r$ we obtain
\[
 \frac{a_{j+1}^2}{a_j^2}
 =\frac{(2j+1)(2r-2j)}{(2j+2)(2r-2j-1)}
 =\frac{d_{2j}^2}{d_{2j+1}^2}.
\]
In particular $a_jd_{2j}=a_{j+1}d_{2j+1}$. Write
$v=v_{\mathrm e}+o'+v_\perp$, where $v_\perp=(\id-P)v$ and
\[
 v_{\mathrm e}=\sum_{j=0}^r \ket{2j}\otimes b_*a_jy_j,
 \qquad o'=\sum_{j=0}^{r-1}\ket{2j+1}\otimes o_j .
\]
These coordinates exist uniquely since the uniform vectors span the
symmetric flag space and the scales are positive. All $y_j,o_j$ are
arbitrary spectator vectors.

The coefficient of $Tv_{\mathrm e}$ at weight $2j+1$ is now
$\mathrm i b_*a_jd_{2j}(y_j-y_{j+1})$. Thus
\[
 \begin{aligned}
 E_{\mathrm{int}}^+(y)
   &=\frac{\norm{Tv_{\mathrm e}}^2}{4r^2}
     =\sum_{j=0}^{r-1} c_j^+\norm{y_j-y_{j+1}}^2,
 & c_j^+&=\frac{b_*^2a_j^2d_{2j}^2}{4r^2},\\
 E_{\mathrm{int}}^-(y)
   &=\tfrac9{10}E_{\mathrm{int}}^+(y),
 & c_j^-&=\tfrac9{10}c_j^+ .
 \end{aligned}
\]
These are tridiagonal forms: the diagonal at $j$ is the sum of the
incident conductances and the entry across cut $j$ is $-c_j^\pm$.
The two symmetric parts have $T$ images of opposite parity. Put
\[
 E_{\mathrm{odd}}=\frac{9}{40r^2}\norm{To'}^2,\qquad
 E_\times=\frac{9}{14r^2}\langle v,K_\times v\rangle .
\]
Lemma~\ref{lem:spin} therefore gives
\[
 \langle u,\mathcal U C_r\mathcal U^*u\rangle
 \ge E_{\mathrm{int}}^-(y)+E_{\mathrm{odd}}+E_\times .
\]
For $v=v_{\mathrm e}$ the compression identity gives actual center cost
$E_{\mathrm{int}}^+(y)$.

The two extreme slices are even and each consists of a single word.
Thus $o'$ vanishes there, and so does $v_\perp$ since its coefficients
sum to zero on each slice. Put $V_0=\id$ and let $V_1$ be the product
of the forward gates of the layer. Restoring the physical coordinates
gives $u(\omega_\epsilon)=b_*V_\epsilon y_{\epsilon r}$, even on a
return traversal. By Lemma~\ref{lem:optimizer}, the optimized contact
squares at end $\epsilon$, summed over all words, cost exactly
\[
 \frac1r\norm{V_\epsilon^* W_e x(\omega_\epsilon)-y_{\epsilon r}}^2 .
\]
Thus each contact has conductance $1/r$ for both forms. The ordinary
pins are separate. In particular a path-bit component orthogonal to
the range of $W_e$ on the update side still contributes to this square.

\subsection{Mass and resistance}\label{sub:mass}

For an update $\mathcal U \varphi$ with zero ordinary neighbors, let $M(\varphi)$
be the squared norm of the update and both families of optimal mediators.
A word of weight $k$ has $k$ disagreements at the empty end and $2r-k$
at the full end. Hence
\[
 M(\varphi)=\sum_\omega w(\abs{\omega})\norm{\varphi(\omega)}^2,
 \qquad w(k)=1+\frac{b_*^2}{k}+\frac{b_*^2}{2r-k},
\]
where $\abs{\omega}$ is Hamming weight and a fraction with zero
denominator is omitted. In particular $w(0)=w(2r)=1+b_*^2/(2r)$:
the opposite contact still contributes. The formula for $M$ applies
whenever each ordinary neighbor vanishes away from its own target word,
as required by its format. At a match the optimizing tuple is zero for
every value of the ordinary amplitude.
For unrestricted neighbors the mass formula of Lemma~\ref{lem:optimizer}
must be used instead.

The multiplier $w$ commutes with the gauge, which is unitary at each
word, and with $P$, which averages within each weight. Thus
$M(v)=M(v_{\mathrm e})+M(o')+M(v_\perp)$. In $M(v_{\mathrm e})$ the
coefficient of $\norm{y_j}^2$ is $M_{r,j}=b_*^2a_j^2w(2j)$, since
$\ket{2j}$ is normalized. Summing the coefficients and, separately,
the reciprocal conductances gives the mass and the two resistances of
one passage. No ordinary label contributes to this mass; both contacts
contribute to each resistance. With the same omission rule,
\[
 \begin{aligned}
 S_r&=\sum_{j=0}^r b_*^2 a_j^2 w(2j)
    =b_*^2\sum_{j=0}^r a_j^2+b_*^4\sum_{j=1}^r\frac{a_j^2}{j},\\
 R_r^\pm&=2r+\sum_{j=0}^{r-1}\frac{1}{c_j^\pm}.
 \end{aligned}
\]
The mass identity uses reflection $a_{r-j}=a_j$. The cuts reflect
as well: $d_{2(r-1-j)}=d_{2j+1}$, so adjacent balance gives
$c_{r-1-j}^\pm=c_j^\pm$. In particular,
\[
 R_r^- -2r=\tfrac{10}{9}(R_r^+ -2r).
\]
Since selected tree and gate links also keep the same conductance
$1/8$ in both forms, summing gives $R_+\le R_-\le10R_+/9$.

\subsection{Proof of Lemma~\ref{lem:layer}}\label{proof:layer}

\begin{proof}
\emph{Rounding and binomial estimates.}
For dyadic widths,
\[
 r\le b_*^4\le4r,\qquad b_*^4\le2r\quad(r\ge64).
\]
Indeed at $r=4,8,16,32$ the values of $b_*$ are $2,2,2,3$.
At $64,128,256,512$ they are $3,4,4,5$, and replacing $r$ by $16r$
at most doubles the ceiling. This covers all larger powers of two.

The binomial ratio satisfies
\[
 \frac{4i+1}{4i+5}\le\left(\frac{2i+1}{2i+2}\right)^2
                  \le\frac{3i+1}{3i+4}.
\]
Clearing denominators gives differences $1$ and $i$, respectively.
Multiply the first inequalities starting at $\beta_1=1/2$ and the second
starting at $\beta_0=1$ to get
\[
 \frac5{16i+4}\le \beta_i^2\le\frac1{3i+1}\qquad(i\ge1).
\]
The ratio also gives $\sum_{i=0}^j \beta_i=(2j+1)\beta_j$ by induction.

\Needspace{9\baselineskip}
\emph{Mass.}
Use the formal series $\mathcal A(z)=\sum_{j\ge0}\beta_j z^j$.
The ratio gives $2(1-z)\mathcal A'=\mathcal A$, so
$(1-z)\mathcal A^2$ has zero derivative and constant term one.
Taking coefficients of $\mathcal A^2$ gives $\sum_{j=0}^r a_j^2=1/\beta_r$.
For the mediator part define, for every integer $n\ge0$,
\[
 \xi_n=\sum_{j=1}^n\frac{\beta_j\beta_{n-j}}{j\beta_n},\qquad
 G(z)=\mathcal A(z)\sum_{j\ge1}\beta_j z^j/j
     =\sum_{n\ge0}\beta_n\xi_n z^n .
\]
Thus $\xi_0=0$ and at width $r$ we have $\xi_r=\sum_{j=1}^r a_j^2/j$.
Differentiating and using $(1-z)\mathcal A^2=1$ yields
\[
 (1-z)G'=G/2+\frac{1-(1-z)\mathcal A}{z}.
\]
The coefficient of $z^{r-1}$ gives
$r \beta_r\xi_r=(r-\tfrac12)\beta_{r-1}\xi_{r-1}+\beta_{r-1}-\beta_r$.
Hence
\[
 \xi_r-\xi_{r-1}=\frac1{r(2r-1)} .
\]
The first increment is one; for $r\ge2$ the increment is at most
$1/(2(r-1))-1/(2r)$. Hence $1\le\xi_r\le3/2$ for $r\ge1$.
Now
\[
 S_r=b_*^2/\beta_r+b_*^4\xi_r .
\]
Both terms are at least $r$, since $b_*^2\ge\sqrt r$ and
$\beta_r\le1/\sqrt{3r+1}$. The first is at most
$2\sqrt{r(4r+1)}\le(21/5)r$, using $\beta_r^2\ge1/(4r+1)$ and $r\ge4$.
The second is at most $6r$. Thus $2r\le S_r\le(51/5)r$.
In particular $\beta_4=35/128$ and $\xi_4=533/420$ give $S_4=524/15$.

\emph{Upper resistance bound.}
Write $\tau_j=a_j^2d_{2j}^2$ and $m_0=r/2$. Then
\[
 R_r^+=2r+\frac{4r^2}{b_*^2}\sum_{j=0}^{r-1}\tau_j^{-1},
 \qquad \tau_j=\tau_{r-1-j}.
\]
For $j\ge0$,
\[
 (2j+1)\beta_j\ge\sqrt{5/4}\sqrt{j+3/4}.
\]
At zero this follows directly; otherwise square and use the lower
binomial bound and $(2j+1)^2\ge(4j+1)(j+3/4)$.
For $j<m_0$ apply the same bound at $r-j-1\ge m_0$ to obtain
\[
 2(r-j)\beta_{r-j}=(2r-2j-1)\beta_{r-j-1}\ge\sqrt{5/4}\sqrt{m_0}.
\]
Multiplying the two estimates and dividing by $\beta_r$ bounds $\tau_j$
from below. Thus
\[
 \sum_{j=0}^{m_0-1}\tau_j^{-1}
 \le \frac{4\beta_r}{5\sqrt{m_0}}
       \sum_{j=0}^{m_0-1}\frac1{\sqrt{j+3/4}}
 \le \frac85 \beta_r .
\]
Indeed, $\sqrt{j+1}+\sqrt j\le2\sqrt{j+3/4}$, so each summand in
the middle sum is at most $2(\sqrt{j+1}-\sqrt j)$. Reflecting the
cuts and using $b_*^2\ge\sqrt r$ and $\beta_r\le1/\sqrt{3r}$ gives
\[
 R_r^+\le 2r+\frac{64r^2\beta_r}{5b_*^2}
       \le \left(2+\frac{64}{5\sqrt3}\right)r\le10r .
\]

\emph{Lower resistance bound.}
The same series gives the first moment of the cut weights:
\[
 \beta_r\sum_{j=0}^{r-1}\tau_j
  =[z^r](\mathcal A+2z\mathcal A')(2z\mathcal A')
  =[z^r]\frac{z}{(1-z)^3}=\frac{r(r+1)}2 .
\]
Indeed, the two factors supply $(2j+1)\beta_j$ and $2(r-j)\beta_{r-j}$.
Cauchy--Schwarz gives
$(\sum_j\tau_j)(\sum_j\tau_j^{-1})\ge r^2$.
Writing $\nu=b_*^2/\sqrt r$ and applying the lower bound on $\beta_r$,
we obtain
\[
 \frac{R_r^+}{r}-2\ge\frac{8r^2\beta_r}{b_*^2(r+1)}
 \ge\frac{2\sqrt5}{\nu}\sqrt{\frac{4r}{4r+1}}\,\frac r{r+1}.
\]
At $r=16$ use $\nu=1$; for $r\ge64$ use $\nu\le\sqrt2$ and
evaluate the two increasing factors at $64$. In both cases the last
bound exceeds three.

At $r=4,8$ the lists of $\tau_j$ before reflection are, respectively,
\[
 (8,72/7),\qquad (16,112/5,336/13,3920/143).
\]
These follow by adjacent balance starting at $a_0=1$. Substitution gives
$R_4^+=136/9$ and $R_8^+=28912/735\ge(49/10)\cdot8$.

At $r=32$ keep the first four terms separate before applying
Cauchy--Schwarz. Here $b_*=3$ and the same recurrence gives
\[
 (\tau_0,\tau_1,\tau_2,\tau_3)
 =\left(64,\frac{1984}{21},\frac{49600}{427},
                 \frac{1438400}{10797}\right).
\]
Their sum exceeds $407$ and their reciprocals sum to
$761/17980>423/10000$. By reflection the first sixteen weights
sum to $264/\beta_{32}$, and $\beta_{32}\ge\sqrt{5/516}>123/1250$.
The remaining twelve of these sixteen therefore sum to less than
$264\cdot1250/123-407<2276$. Hence
\[
 \sum_{j=0}^{15}\tau_j^{-1}>
 \frac{423}{10000}+\frac{12^2}{2276}>\frac{27}{256}.
\]
Reflecting gives $R_{32}^+>64+(8192/9)(27/256)=160$.
This proves $R_r^+\ge5r$ for dyadic $r\ge16$ and, with the smaller
widths, $R_r^+\ge(15/4)r$ throughout.
\end{proof}

\subsection{Mass outside the path}

\begin{lemma}[Discarded components]\label{lem:hidden}
For every update, the two omitted components, each lifted with zero
ordinary neighbors and its optimal mediators, satisfy
\[
 M(v_\perp)\le7r^2 E_\times,\qquad
 M(o')\le\tfrac{100}{9}r^2 E_{\mathrm{odd}} .
\]
Both charges are available in addition to $E_{\mathrm{int}}^-(y)$.
\end{lemma}

\begin{proof}
Every nonzero denominator in $w$ is at least one, so
$w(k)\le1+2b_*^2\le1+2r\le9r/4$, since $b_*^2\le2\sqrt r\le r$.
Lemma~\ref{lem:spin} therefore gives
\[
 M(v_\perp)\le\tfrac94 r\norm{v_\perp}^2
 \le\tfrac92\langle v,K_\times v\rangle=7r^2 E_\times .
\]

For the odd part, keep all even outputs of $To'$, including both endpoints.
Their vector coefficients are
\[
 \zeta_i=\mathrm i\bigl(d_{2i-1}o_{i-1}-d_{2i}o_i\bigr),\qquad 0\le i\le r,
\]
where missing terms are zero. Multiplying by $a_i$ makes the two
appearances of each $o_j$ cancel by adjacent balance. Summing from the
left and from the right gives, for $0\le j<r$,
\[
 \sum_{i=0}^j a_i \zeta_i=-\mathrm i a_jd_{2j}o_j,
 \qquad
 \sum_{i=j+1}^r a_i \zeta_i=\mathrm i a_{j+1}d_{2j+1}o_j.
\]
Put $L_j=\sum_{i=0}^j a_i^2$ and $L'_j=\sum_{i=j+1}^r a_i^2$.
With $\tau_j=a_j^2d_{2j}^2$ as above, Cauchy--Schwarz on the two
disjoint sums yields
\[
 \norm{To'}^2=\sum_{i=0}^r\norm{\zeta_i}^2
 \ge \tau_j\left(\frac1{L_j}+\frac1{L'_j}\right)\norm{o_j}^2 .
\]
Since $\beta_{r-i}$ increases with $i$ and
$\sum_{i=0}^j \beta_i=(2j+1)\beta_j$, we have
$L_j\le(2j+1)a_j^2$. Reflecting the weights gives
$L'_j\le(2r-2j-1)a_{j+1}^2$. Use
$\tau_j=a_j^2d_{2j}^2=a_{j+1}^2d_{2j+1}^2$ to conclude
\[
 \norm{To'}^2\ge\bigl((2r-2j)+(2j+2)\bigr)\norm{o_j}^2
             =(2r+2)\norm{o_j}^2 .
\]
This bound holds at every $j$ without symmetry assumptions on $o_j$.

Finally $\sqrt{j+1}+\sqrt j\le2j+1$ for integral $j\ge0$, whence
$1/(2j+1)\le\sqrt{j+1}-\sqrt j$. The two lists of odd denominators
in $w$ are reversals of one another, so
\[
 \sum_{j=0}^{r-1}w(2j+1)
 =r+2b_*^2\sum_{j=0}^{r-1}\frac1{2j+1}
 \le r+2b_*^2\sqrt r\le5r .
\]
It follows that
\[
 M(o')=\sum_j w(2j+1)\norm{o_j}^2
 \le\frac{5r}{2r+2}\norm{To'}^2
 \le\tfrac52\norm{To'}^2=\tfrac{100}{9}r^2 E_{\mathrm{odd}} .
\]
\end{proof}

\section{From shared registers to a single path}\label{sec:traversal}

A physical label names a stage, not a time. To recover a time one
must also read the ancestor choices, and at an update one must specify
a spin slice. We first give the labels and charges, then unroll them
without assuming anything about the work state.

\subsection{Banks, sequences and neighbors}
A marked amplitude at a label is a vector on the common spectator
register: the work banks, the traversal bits $p_0,\ldots,p_{h-1}$ and
the flags. The last two families are the \emph{controls}. Fixing a
control word leaves a vector in $\mathcal H_{\mathrm{work}}$, including
all programs and scratch. The number of work qubits is
\[
 D_{\rm work}=\sum_{k=0}^h
 \left(4b+P_b+8b\ind{b\ge64}\right)\Big|_{b=2^k} .
\]
For $0\le t<h$ put $b=2^{t+1}$ and denote the number of forward
layers by $\ell_b$. Write $V_{t,i,a}$ for the work unitary of forward
layer $i$ for child $a\in\{0,1\}$, $0\le i<\ell_b$. The pair of
flag arrays at $(t,i)$ does not carry the child index.

The internal nodes are $v_{k,j}$ for $1\le k\le h$ and $j=0,1,2$.
At height zero there are only $v_{0,0},v_{0,2}$, the roots of the two
trees below. For each $t,a$ form two sequences:
\[
 v_{t+1,a}\xrightarrow{\ \mathrm{load}\ }v_{t,0},\qquad
 v_{t,2}\xrightarrow{\ \mathrm{unload}\ }v_{t+1,a+1} .
\]
Let $\delta=0$ on load and $1$ on unload. Each sequence has an update
$\mathsf u_{t,i}^{a,\delta}$ per layer and an ordinary connector
$\mathsf c_{t,i}^{a,\delta}$ at the cut between $i$ and $i+1$ for
$i+1<\ell_b$. On load take the alternating list of updates and cuts
in increasing order; on unload reverse it, using the unload labels.
Nodes, tree labels and connectors are ordinary. These and the updates
are the \emph{primary} labels.

At each update use the center of Definition~\ref{def:center} with
the forward gates for $a$, and the two contacts of
Appendix~\ref{sec:contact}. Each contact has its own $2r$ mediator
labels. With the sequence indices suppressed, its ordinary neighbor
$o$ and selector $W_e$ are
\[
\begin{array}{cclc}
 \text{End}&\text{Condition}&o&W_e\\ \hline
 \text{empty}&i=0&v_{t+1,a+\delta}&\ket0\bra0\\
 \text{empty}&i>0&\mathsf c_{i-1}&\id\\
 \text{full}&i+1<\ell_b&\mathsf c_i&\id\\
 \text{full}&i+1=\ell_b&v_{t,2\delta}&\ket0\bra a
\end{array}
\]
The matrix units act on $p_t$ and always take ordinary amplitudes
toward the update, regardless of the direction of travel. In particular
an unload begins at the full end of the last layer and leaves the first
layer at its empty end.

\subsection{Reading the leaf program}
Use labels $I_s,O_s$ for binary strings $s$ of length at most six,
identifying $I_\varnothing=v_{0,0}$ and $O_\varnothing=v_{0,2}$.
Fix the controls and denote work amplitudes by $x$. For $\tau=I,O$,
$|s|<6$ and $a=0,1$, let $Q_a$ test the value $a$ of the next program
bit, read most significant first. Put on $s\to sa$ the charge
\[
 \frac18\left(\norm{Q_a(x_{\tau_s}-x_{\tau_{sa}})}^2
             +\norm{(\id-Q_a)x_{\tau_{sa}}}^2\right).
\]
For every $|s|=6$ add $\norm{x_{O_s}-G_s x_{I_s}}^2/8$.
Here $G_s$ is the decoded rational gate on the four data slots:
the menu has twelve single-qubit placements, twelve controlled flips,
twenty-four doubly controlled flips and the identity. Unused addresses
also act as identity. The address itself specifies the gate, so its
link uses at most three data bits and no program bits.

\begin{lemma}[Coherent leaf selection]\label{lem:tree}
For each control word the tree charges split orthogonally into a path
of fourteen positions carrying $\mathcal H_{\mathrm{work}}$ and pinned
chains. The thirteen path links have conductance $1/8$. The middle
link applies the gate controlled by the leaf program; the other twelve
act by $\id$. Both roots belong entirely to the path. The squared norm
on the pinned chains is at most $1568$ times their own energy.
\end{lemma}

\begin{proof}
The projections $\Pi_w$ onto six-bit words $w$ sum orthogonally to
$\id$ and commute with every $G_s$. In word $w$, an edge whose appended
bit agrees with $w$ compares its two amplitudes; the other edge pins
only its child. The path from the input root follows the prefixes of
$w$, crosses $G_w$, and follows the same prefixes in reverse to the
output root.

At any address that is not a prefix of $w$, cut just after its
\emph{last} disagreement with $w$. The resulting prefix names a pinned
child. From there append the remaining bits of $w$ in order. The two
copies of this chain meet across the gate at the completed address,
with a pin at each outer end. This partitions the unselected positions
and charges: an enabled edge preserves the last disagreement, and a
disabled edge starts a new chain. On a chain of $\nu\le14$ vertices
undo the gate on its output side and list the resulting vectors as
$z_1,\ldots,z_\nu$ from the input pin. With $z_0=0$ the first pin and
the link differences give
\[
 \norm{z_i}^2\le i\sum_{k=1}^i\norm{z_k-z_{k-1}}^2
 \le 8\cdot14\,E_{\rm chain} .
\]
Summing over vertices gives $8\cdot14^2=1568$, with the same bound
after summing over chains and words.

For $0\le l\le6$ let $w|_l$ be the length-$l$ prefix. Reassemble
\[
 y_{\tau,l}=\sum_w\Pi_w x_{\tau_{w|_l}},\qquad G=\sum_w G_w\Pi_w .
\]
Projection onto word $w$ recovers precisely the selected block at
that distance. Thus squared norms add, both for the vectors and for
successive differences. The selected gate charges sum to
$\norm{y_{O,6}-G y_{I,6}}^2/8$, and $G$ is unitary on the orthogonal
sum. Conversely, put at $\tau_s$ the sum of $\Pi_w y_{\tau,|s|}$ over
words extending $s$. This realizes arbitrary prescribed $y_{\tau,l}$
with the pinned chains zero. At $l=0$ nothing is removed, even for
programs entangled with the other banks.
\end{proof}

\subsection{Physical order and counts}\label{sub:register-counts}
List the internal triples from the root down, then the input tree and
the output tree, each by length and lexicographically within a length.
List the updates in increasing lexicographic order of $(t,i,a,\delta)$,
each immediately followed by its cut $i$ if present. Append mediators
in update order, empty before full, in flag order. The work banks
follow in increasing height, each with data, program and then the two
scratch arrays when present. Finish with $p_0,\ldots,p_{h-1}$ and the
flag pairs in increasing $(t,i)$ order, $A$ before $B$.

There are $3h+2(2^7-1)$ node and tree labels, $4J$ updates and
$4(J-h)$ cuts. Each stored width contributes $4\cdot2\cdot2r$
mediators but only $2r$ flags. The stage and physical counts are thus
\[
 \begin{aligned}
 t_*&=254+8J-h+16T_0,\\
 q&=t_*+D_{\rm work}+h+2T_0=254+D_{\rm work}+8J+18T_0 .
 \end{aligned}
\]
For example, at $h=1$ the banks have $10$ and $48$ qubits,
$J=12$, $T_0=48$, $t_*=1117$ and $q=1272$.

\subsection{Intended formats and actual pins}
A clean primary coordinate has the following control word, with no
condition on work. Full and empty refer to both arrays of a layer.
\begin{itemize}
\item At $v_{k,j}$ require $p_s=0$ for $s<k$. Layers with receiving
height at least $k$ are full, the rest empty. In particular at every
tree label all layers are full and all traversal bits are free.
\item At an update $(t,i)$ or its cut $i$ require $p_s=0$ for $s\le t$.
All layers above $t$ are full and all below $t$ empty. At height $t$,
indices less than $i$ are full and those greater than $i$ empty.
The pair at $i$ is unrestricted at the update and full at the cut.
These are forward indices even on unload.
\end{itemize}
The remaining traversal bits are free ancestor choices. In particular
the clean word is all zero at the three root nodes, not throughout
the walk.

The following list gives the actual diagonal penalties in addition to
the centers, contact squares and tree charges. A test charges its price
times the squared norm projected onto failure at the indicated label.
\begin{itemize}
\item At both $v_{h,0}$ and $v_{h,2}$ test every control for zero at
price $\eta$ per bit.
\item For each contact, test on $o$ all $2r$ flags of its own layer
against that end at price $\eta+b_*^4\alpha$ per disagreement. At the
empty end of layer zero also charge $\eta$ on $p_t=1$ at $o$. These
charges apply before selection by $W_e$. Count each incidence separately,
even at a shared label and even when a root test also applies.
\item At $v_{h,0}$ charge $\gamma$ per failed work initialization bit:
the fixed retained tags, zeros in unused root slots, the compiled root
program, blank root scratch and all lower banks blank. The $f$ retained
free tags are unrestricted. Write $P_{\rm in}$ for the simultaneous
work pass projection. At $v_{h,2}$ charge one for the projection
$Q_{\rm rej}$ onto zero on the retained root output. Both work tests
apply on every control word.
\end{itemize}
This defines $F$. There are no format tests on updates or mediators.
An ordinary amplitude may pass its local tests and still have an
incorrect inactive flag or traversal bit. Such amplitudes cannot be
removed by a local pin estimate.

\subsection{The comparison path}
Let $F_{\rm prop}$ consist of the centers, contact squares and tree
charges including disabled-edge pins, before the additional diagonal
penalties. At clean ordinary coordinates keep the work vector, using
Lemma~\ref{lem:tree} at the trees. At each clean update background
(traversal bits and inactive flags), undo $\mathcal U$ and keep the
symmetric even coefficients $b_*a_j y_j$ as in \S\ref{sub:even}.
Call the resulting unscaled work vectors $y$ the retained coordinates.

\begin{lemma}[The rooted traversal]\label{lem:path}
One path from $v_{h,0}$ to $v_{h,2}$ visits each retained coordinate
exactly once. Its edge unitaries $V_e$ act on the entire work space
and have chronological product $U$, the compiler's work unitary.
For every marked vector $\psi$ with retained data $y$,
\[
 \sum_{e=(v,w)} c_e^-\norm{y_w-V_e y_v}^2
 \le \langle\psi,F_{\rm prop}\psi\rangle .
\]
Conversely, arbitrary $y$ have a clean realization with optimal
mediators and propagation energy equal to this sum with $c_e^+$.
Both lists use $1/8$ on the selected leaf links and $1/r$ at the
contacts; only the internal slice links differ, using $c_j^\pm$ of
\S\ref{sec:contacts}.
\end{lemma}

\begin{proof}
\emph{Contact separation.}
Complete the squares of Lemma~\ref{lem:optimizer} on the original
amplitudes, before restricting formats. Only a matching flag word
leaves a primary comparison. At an outer contact fix all other controls
except $p_t$, denoting its values by superscripts. Let $a'=0$ at the
parent and $a'=a$ at the child. Then
\[
 \norm{W_e x-u/b_*}^2=
 \norm{x^{(a')}-u^{(0)}/b_*}^2+\norm{u^{(1)}/b_*}^2 .
\]
The other ordinary slice does not enter. At a connector take $a'=0$
and replace the second term by $\norm{x^{(1)}-u^{(1)}/b_*}^2$.
In each case the two entries of the first square pass or fail their
formats together: at the parent the active pair is empty, at the child
it is full, and at a cut its value completes the same forward cut on
both sides. The second square uses only wrong formats. Thus wrong
amplitudes cannot cancel a clean comparison.

\emph{Spin and work links.}
Centers preserve the background. On each background the form bound of
Lemma~\ref{lem:spin} gives the even comparison of Appendix~\ref{sec:contact}
with its odd and exchange charges still available. Both extreme words are
even singleton slices, so neither discarded component reaches them.
Since $a_0=a_r=1$, the physical update values there are $b_* y_0$
and $b_* V_{t,i,a}y_r$. The two clean matching costs are therefore
\[
 \frac1r\norm{x_{\rm empty}-y_0}^2,\qquad
 \frac1r\norm{x_{\rm full}-V_{t,i,a}y_r}^2,
\]
where the ordinary coordinates are selected as above. The full link
acts by $V_{t,i,a}$ on load exit and by $V_{t,i,a}^*$ on unload entry.
The empty link and the internal links act by $\id$. The slice index
runs from $0$ to $r$ on load and from $r$ to $0$ on unload.

\emph{Prefixes.}
At a call of height $k$, let $s$ be the ancestor word of length $h-k$
in descent order, starting with the choice at the root. At its nodes
and on its outgoing sequences the clean traversal word in physical
order is $0^k$ followed by the reverse of $s$. At $k=0$ take the
fourteen positions from Lemma~\ref{lem:tree}, with no extra copies of
the roots. At $k=t+1$ start at $v_{k,0}$, load child zero, take the
walk for $s0$, and unload to $v_{k,1}$. Then load child one, take the
walk for $s1$, and unload to $v_{k,2}$. The sequence label specifies
$a$ up to the child contact, where $W_e^*=\ket a\bra0$ writes $p_t=a$.
Only the matching unload reads that child column, resetting $p_t$ to
zero. Thus the two subwalks have disjoint prefixes. The four sequences
have distinct labels; within each, every connector joins consecutive
updates. Conversely the free bits at any clean node, cut or update
recover the prefix of its call. Induction from the empty prefix gives
exhaustion without repetition, including every even index at each
update. Summing the separated squares gives the inequality.

\emph{Work frame.}
Let $L_{t,a}=V_{t,\ell_b-1,a}\cdots V_{t,0,a}$. The return product is
$L_{t,a}^*$. Hence the product in a call of height $k$ satisfies
\[
 U^{[0]}=G,\qquad
 U^{[t+1]}=(L_{t,1}^* U^{[t]} L_{t,1})(L_{t,0}^* U^{[t]} L_{t,0}).
\]
In the compiler notation $L_{t,a}=\Lambda_{2^{t+1},a}$ and
$U^{[k]}=U_{2^k}$. Thus $U^{[h]}=U$ even on inconsistent programs;
only its verifier interpretation requires initialization.
For the frame of \S\ref{sec:complete}, $U^{(0)}=\id$ and
$U^{(w)}=V_e U^{(v)}$ on $e=(v,w)$. Substituting $y_v=U^{(v)}g_v$
removes every edge unitary.
Within an update the frame is constant, since the local gauge has
already been undone. On either sequence it is the product of the first
$i$ forward layers times the frame at the adjacent parent node (the
landing node on unload); at cut $i$ use the first $i+1$ layers. On
unload this follows by canceling the undone suffix against $L_{t,a}$.

\emph{Realization.}
Insert the ordinary data using the inverse word decomposition of
Lemma~\ref{lem:tree}. At the update backgrounds insert only the scaled
even coefficients and restore the local gauge. Set all other primary
components to zero and insert the optimizing mediators. The clean
formats satisfy all control pins. The tree and contact comparisons are
exact, and the symmetric compression of Lemma~\ref{lem:spin} gives
$c_j^+$ at precisely the internal cuts. This proves the converse.
\end{proof}

\subsection{Ordered lists and multiplicities}
The mass list starts with $1$. A forward passage appends
$M_{r,0},\ldots,M_{r,r},1$ and the corresponding edge list appends
\[
 1/r,\ c_0^\pm,\ldots,c_{r-1}^\pm,\ 1/r .
\]
On return reverse the layer order, the slice indices and the links,
still appending one ordinary mass after each passage. A leaf appends
thirteen ones and thirteen links of conductance $1/8$. Concatenate in
the prefix order just proved; joined endpoints are counted only once.
This defines the common masses $M_v$ and both conductance lists
entry by entry. Each layer list between its ordinary endpoints is
reflection symmetric: $a_{r-j}=a_j$ and the binomial ratio in
\S\ref{sub:even} gives $c_{r-1-j}^\pm=c_j^\pm$. A leaf is symmetric,
and a child walk is bracketed by a load and its reverse. Inductively
the two halves are identical as scalar lists and each is a palindrome,
including both of its endpoints. Their common vertex is the unique
root midpoint $m_*=v_{h,1}$.

For a fixed $(t,i)$ there are $2^{h-1-t}$ parent prefixes, giving
$4\cdot2^{h-1-t}$ passages. Thus $\sum_{\mathcal O}r=4V$. The number of
ordinary positions is equivalently
\[
 3(n-1)+14n+\sum_{t=0}^{h-1}4\cdot2^{h-1-t}(\ell_{2^{t+1}}-1)
 =1+13n+|\mathcal O| .
\]
Together with the slice masses and link lists this gives the totals
in \S\ref{sec:path}. At height one there are $48$ passages of width
four, hence $1+26+48\cdot6=315$ positions.

\subsection{Columns outside the intended path}
The same prefix enumeration partitions arbitrary primary data if one
fixes only the ancestor bits, leaving the remaining bits and inactive
flags unrestricted. At tree positions apply Lemma~\ref{lem:tree} on
\emph{every} control word. At updates use all backgrounds, retaining
the same even coordinates and keeping the odd and exchange charges
separate. In each prefix block the intended column is the clean one
described above. The others need not form a second unitary walk.

Indeed, for an end $e$ write $\tau_e$ for its target flag word and
$G_e$ for the gauge there, $\id$ or $V_{t,i,a}$. On the ordinary prefix
block the map into the update backgrounds is the partial isometry
\[
 D_e=G_e^* W_e(\bra{\tau_e}\otimes\id).
\]
At a child the ordinary block already has prefix $sa$, so the selector
inserts zero into the update bit without losing a column. At a parent
it projects onto $p_t=0$. At a cut it is identity on the traversal bits.
Consequently $D_e$ identifies the clean columns unitarily and sends
wrong columns into wrong columns or zero. The matching squares on the
wrong part have total $\norm{D_e x-y}^2/r$ in this block, where $x$
denotes its wrong ordinary data and $y$ the wrong extreme slice data.
In particular the square still counts the component of $y$ outside
the image of $W_e$.

The lost squared norm $\norm{x}^2-\norm{D_e x}^2$ is the sum over
ordinary columns failing the array test or, at a parent, the bit test.
The sum of the corresponding failure projections dominates the
projection onto their union. Thus the $\eta$ portion of this incidence's
pins pays $\eta$ times the loss, on either end of either sequence.
Summing over prefixes partitions actual columns, not copies of a
whole-label bound. The $b_*^4\alpha$ portions, the original mediator
residuals and both root tests are separate. Appendix~\ref{sec:boundary}
uses this separation to control the full norm, including the mediators
induced by mismatching ordinary amplitudes.

\section{Mass and endpoint estimates}\label{sec:boundary}

\subsection{Path totals and rates}\label{sub:footprint}

Use the walk of Lemma~\ref{lem:path}. Start with one ordinary vertex.
A leaf adds thirteen links of resistance eight and thirteen more
ordinary vertices. A passage of width $r$ adds $r+1$ even slices and
one more ordinary vertex. Its $r+2$ links include both contacts.
Shared endpoints are thus counted just once. The $2^{h-1-t}$ parent
prefixes at receiving height $t$ each give four passages per stored
layer. Consequently $\sum_{r\in\mathcal O}r=4V$ and
\[
 \begin{aligned}
 \ell&=13n+\sum_{r\in\mathcal O}(r+2),&
 S&=1+13n+\sum_{r\in\mathcal O}(1+S_r),\\
 R_\pm&=104n+\sum_{r\in\mathcal O}R_r^\pm,&
 R&=R_+\le R_-\le\tfrac{10}{9}R .
 \end{aligned}
\]
Only the internal slice resistances increase, by a factor $10/9$.

Put $Y_h=n(h+1)^2$. The width bounds in \S\ref{proof:widths} give
$6Y_h\le V\le196Y_h$ and $V\ge T_0\ge48$.
By Lemma~\ref{lem:layer}, $1+S_r\le(209/20)r$ since $r\ge4$.
Hence
\[
 \begin{aligned}
 48Y_h&\le8V\le S\le1+13n+\tfrac{209}{20}\,4V\le8200Y_h,\\
 90Y_h&\le15V\le R\le104n+40V\le8000Y_h .
 \end{aligned}
\]
Indeed $1+13n\le7Y_h/2$ and $104n\le26Y_h$. In particular $S\ge192$,
$R\ge720$ and $D=SR\ge120T_0^2$. For $N\ge2$ we have $h+1=H$.

At $h=1$ the twelve width-four layers give $48$ passages. The squared
slice factors $a_j^2$ begin with $1,4/7,18/35$ and reflect, so that
$S_4=524/15$ and $R_4^+=136/9$. Substitution gives
\[
 S=\frac{8759}{5},\qquad R=\frac{2800}{3},\qquad D=\frac{4905040}{3} .
\]
Thus the same two-sided bounds with $nH^2$ in place of $Y_h$ hold
also at $N=1$.

\smallskip\noindent\emph{The largest layer.}
For $h\ge2$ we need $R\ge19V$. Compare each $R_r^+$ to $5r$.
At $t=0$ the deficit per forward list is at most $12\cdot5=60$.
At $t=1$ there are $24$ layers of width eight and one of width $64$;
all higher lists have widths at least $16$. The resistance estimates of
Appendix~\ref{sec:contact} give $R_8^+\ge(49/10)8$ and
$R_r^+\ge5r$ for dyadic $r\ge16$. Thus the second deficit is at
most $24\cdot8/10=96/5$ and there is no further deficit. With
multiplicities $2n,n$ at the first two levels,
\[
 R\ge104n+20V-120n-\tfrac{96}{5}n\ge19V,
\]
since $V\ge6n(h+1)^2\ge54n$.

For $h\ge3$ we have $4r_*\le V$ by \S\ref{proof:widths}; for $h=2$
this follows from $r_*=64$ and $V=2\cdot48+256=352$. Thus for
$h\ge2$, $R\ge76r_*$ and $D\ge152V^2\ge2432r_*^2$. At $h=1$ use
$r_*=4$ and the exact totals above. It follows for all heights that
\[
 24r_*<R,\qquad
 \max\{1568,\,7r_*^2,\,\tfrac{100}{9}r_*^2\}<D/200 .
\]
For the constant $1568$ use $T_0\ge48+256=304$ when $h\ge2$.
Also $b_*^4\le4r$: check $4,8,16,32$ directly and use
$(1+r^{-1/4})^4<4$ for $r\ge64$. By monotonicity,
\[
 C_{\rm res}=\max_{r\in\mathcal P}r b_*^4\le4r_*^2<D/32 .
\]

\smallskip\noindent\emph{Rounding.}
Since $x\le[x]_2<2x$ for $x>0$, the positive rates satisfy
\[
 \begin{aligned}
 12/R&\le\eta<24/R<1/r_*,& 64/D&\le\alpha<128/D,\\
 128/R&\le\gamma<256/R<1,& 6/R&\le d<12/R .
 \end{aligned}
\]
In particular $S/d\le D/6$ and $\alpha^{-1}+C_{\rm res}\le3D/64$.
By~\eqref{eq:headline-scale}, $32D\le X_*<64D$ and
\[
 \frac{19}{8D}\le c<\frac{19}{8D}+\frac1{X_*}
 \le\frac{77}{32D}<\frac{\pi^2}{4D} .
\]
Here $\pi>3.14$ suffices; also $2c<6/R\le d$ since $S\ge192$.
At height one, $2^{25}<32D<2^{26}$ and
$97<19\cdot2^{26}/(8D)\le98$. Rounding the four rates likewise gives
\[
 \begin{gathered}
 X_*=2^{26},\qquad c=49/2^{25},\qquad C_{\rm res}=64,\\
 \eta=1/64,\qquad \alpha=1/16384,\qquad
 \gamma=1/4,\qquad d=1/128 .
 \end{gathered}
\]

\subsection{Proof of Lemma~\ref{lem:mass}}\label{proof:mass}

\begin{proof}[Contact decomposition and exact lift]
Write a marked vector as $\psi=(x,z)$, separating primary and private
mediator labels. At each label fix the control word $\sigma$ of traversal
bits and flags, leaving a work vector. This is just an orthogonal
reindexing; in particular $\norm{\psi}^2=\norm{x}^2+\norm{z}^2$.

\smallskip\noindent\emph{Completing the contacts.}
Fix a contact $e$ with ordinary label $o$ and update $u$. On a control
word let $I$ be the set of disagreeing active flags and $k=|I|$.
By Lemma~\ref{lem:optimizer} the minimizing mediator at $i\in I$ is
\[
 z_i^*=\frac{b_*}{k}x_{u,\sigma}
       -\frac{b_*^2}{k}(W_e x_o)_\sigma .
\]
It is zero off $I$, in particular everywhere when $k=0$. Complete
these squares on the \emph{original} $x$. Put the first summands,
together with $x$, in $\xi$; put only the second summands in $\mu$.
Then $\psi=\xi+\mu+\rho$ with $\rho=(0,z-z^*)$. Each squared error
in the residual charge $E_{\rm res}$ has coefficient at least
$1/(rb_*^4)$, so $\norm{\rho}^2\le C_{\rm res}E_{\rm res}$.

Let $E_{\rm med}$ be the $b_*^4\alpha$ portion of the contact flag
pins. At fixed active word with $k>0$, sum over the other controls.
Since $W_e$ is contractive and does not change the active flags,
\[
 \sum_\sigma\sum_{i\in I}\norm{\mu_{e,\sigma,i}}^2
 =\frac{b_*^4}{k}\sum_\sigma\norm{(W_e x_o)_\sigma}^2
 \le k b_*^4\sum_\sigma\norm{x_{o,\sigma}}^2 .
\]
Each contact has its own mediators and pins. Summing proves
$\norm{\mu}^2\le\alpha^{-1}E_{\rm med}$. The $\eta$ portion is still
available, including at the same ordinary words.

\smallskip\noindent\emph{Grouping by the actual prefix.}
At $v_{k,j}$ group the controls by the first $h-k$ bits in the order
$p_{h-1},\ldots,p_0$; at the leaf trees use all $h$ bits. At an
update or connector of receiving height $t$ take only the first
$h-t-1$ bits, since the label already gives the child and direction.
Leave \emph{all} suffix bits and flags in each group.
For a prefix $s$ at height $t+1$ the child groups are the disjoint
parts $s0,s1$, obtained by reading $p_t$. Thus induction from the
empty prefix partitions the columns at every repeated label, not
just the intended columns. The four sequences at a parent use distinct
labels. Concatenation identifies their ordinary endpoints with the
corresponding nodes, counting the shared position once. This is the
walk of Appendix~\ref{sec:traversal} with all control columns retained.

Within a group call the intended controls clean and the others wrong.
At a node the remaining traversal bits are zero on the clean word,
and exactly the layers of receiving height at least $k$ are full.
At cut $i$ of level $t$ we require $p_0=\cdots=p_t=0$. All layers
above $t$ and those at $t$ through $i$ in forward order are full,
even on unload. The rest are empty. At update $i$ we omit its active
pair. The traversal bits and inactive flags form a \emph{background}.
Each update occurrence has one clean background.
In $\xi$ the mediator terms depend only on the update at the same
control word. Hence the clean and wrong parts of $\xi$ have disjoint
support, even at the mediators.

\smallskip\noindent\emph{Reading the retained amplitudes.}
Keep the ordinary work vectors. At a tree depth combine the selected
branches by orthogonal projection onto their program words, as in
Lemma~\ref{lem:tree}. This gives one work vector per control word
and depth on each tree. At depth zero it is the entire root amplitude.
For each control word the selected energy consists of the thirteen
links at $1/8$, with the controlled gate on the central link. The
unselected chains have separate energy, including their disabled-edge
pins, and squared mass at most $1568$ times that energy.

For each update background undo $\mathcal U$ and write $v$ for the
result. Read $y_j$ by dividing its symmetric coefficient at weight
$2j$ by $b_*a_j$. The two private families in $\xi$ give weight
\[
 w(k)=1+\frac{b_*^2}{k}+\frac{b_*^2}{2r-k}
\]
to the primary squared norm at flag weight $k$, omitting zero
denominators. Indeed the numbers of disagreements are $k,2r-k$.
The gauge is unitary at each word, and $w$ is constant on each
slice. Thus the even symmetric, odd symmetric and nonsymmetric parts
are orthogonal in this weighted norm. The first contributes
$\sum_j M_{r,j}\norm{y_j}^2$.

Let $o'$ be the odd symmetric part of $v$. By the simultaneous bound
of Lemma~\ref{lem:spin} and the slice calculation in
Appendix~\ref{sec:contact}, the center pays for
\[
 \sum_{j<r}c_j^-\norm{y_{j+1}-y_j}^2,\qquad
 \frac9{40r^2}\norm{To'}^2,\qquad
 \frac9{14r^2}\langle v,K_\times v\rangle
\]
together. In fact $T$ takes even and odd inputs to opposite parities.
By Lemma~\ref{lem:hidden} the last two charges control the odd and
nonsymmetric masses with multipliers $(100/9)r^2$ and $7r^2$,
respectively. Sum these two charges and the unselected tree energy
separately on clean and wrong controls, obtaining $E_{\rm hid}^0$ and
$E_{\rm hid}^\perp$. The corresponding masses satisfy
\[
 M_{\rm hid}^a\le(D/200)E_{\rm hid}^a\qquad(a=0,\perp)
\]
by \S\ref{sub:footprint}. This uses the spin comparison on each
whole background, not a claim that the center preserves symmetry.

\smallskip\noindent\emph{Both ends of a contact.}
Let $\tau_e$ be the target active word, $j_e=0$ or $r$ its slice
index, and $G_e$ the gauge there: identity at the empty end, the
forward work layer at the full end. Write $\zeta[\tau_e]$ for the
background $\zeta$ filled with this word. Each extreme slice is a
singleton and $a_0=a_r=1$, so
$x_{u,\zeta[\tau_e]}=b_*G_e y_{\zeta,j_e}$. After completion
the entire matching cost for this background is therefore
\[
 \frac1r\norm{G_e^*(W_e x_o)_{\zeta[\tau_e]}-y_{\zeta,j_e}}^2 .
\]
There is no primary link on a mismatching word. In this formula the
ordinary component transported to a clean background is exactly the
clean component of the adjacent occurrence. To see the full partition,
fix the parent prefix $s$ and view transport from ordinary to update:
\begin{itemize}
\item At a connector $W_e=\id$. Fixing the active flags to $\tau_e$
leaves exactly the background test, whether the contact is the empty
end of the next layer or the full end of the preceding one.
\item At the parent, the first layer is empty and
$W_e=\ket0\bra0$ on $p_t$. Matching ordinary words with $p_t=0$
correspond bijectively to backgrounds with $p_t=0$; all other bits
are unchanged. The parent test then agrees with the background test.
Ordinary words with $p_t=1$ are lost, and transport into update rows
with $p_t=1$ is zero.
\item At the child, the last layer is full and $W_e=\ket0\bra a$.
The child occurrence already has prefix $sa$, so every ordinary column
in it has $p_t=a$. Resetting that bit to zero and removing the full
active word gives a bijection from matching columns to backgrounds
with prefix $s$ and $p_t=0$. The inverse fills in the full word and
restores $a$. All level-$t$ flags must now be full on clean child
columns, and the remaining suffix bits must be zero, exactly as on
these clean backgrounds. No extra child bit test is needed. Rows with
$p_t=1$ on the update side still enter the square with zero transport.
\end{itemize}
Thus each nonzero transport preserves the clean or wrong classification
on its domain. In particular a wrong ordinary word cannot cancel a
clean matching amplitude. The same description holds on unload: the
full contact is now encountered first and the empty contact last.

\smallskip\noindent\emph{The clean profile and its lift.}
At each position let $y_i$ denote the clean retained work vector and
put $g_i=(U^{(i)})^*y_i$. By Lemma~\ref{lem:path} the frame is
constant across each update's internal cuts. For a contact with
ordinary and update positions $i_o,i_u$ we have
$G_e^*U^{(i_o)}=U^{(i_u)}$: the full contact applies the forward
layer on load exit and its adjoint on unload entry. The leaf gate
acts in the chronological direction. Thus the clean link sum in the
lower comparison is exactly $\D_-(g)$.
The root start, midpoint and end have clean word zero. In particular
\[
 g_0=x_{v_{h,0},0},\qquad g_\ell=U^*x_{v_{h,2},0},\qquad
 \norm{g_{\ell/2}}=\norm{x_{m_*,0}}\le\norm{\Pi_*\psi} .
\]
Let $E_{\rm in},E_{\rm out}$ be the full initial and final work
charges. Every excluded work word fails at least one initial test.
Keeping only the zero control word at each root gives
\[
 E_{\rm in}\ge\gamma\norm{(\id-P_{\rm in})g_0}^2,\qquad
 E_{\rm out}\ge\norm{Q_{\rm rej}Ug_\ell}^2=\norm{(\id-Q)g_\ell}^2 .
\]
Set $E_{\rm p}=\D_-(g)+E_{\rm in}+E_{\rm out}$.

Conversely, given a profile, write $U^{(i)} g_i$ on its clean ordinary
positions, resolving each tree depth into the selected program
components. In each clean update background put $b_*a_j U^{(i)} g_i$ on
the normalized symmetric slice $2j$ at position $i$, and restore the
forward gauge, also on unload. Set every other primary component to
zero and use the exact minimizing mediators. All control pins vanish:
those at both roots, each incident flag test and each parent bit test.
Thus $\mu=0$ because the ordinary columns match all incident flag
tests. Also $\rho=0$, and there are no wrong or hidden components.
The mass just computed is $\mathcal M(g)$. Contacts and selected leaf
links have their exact costs, while the compression in
Lemma~\ref{lem:spin} gives the internal conductances $c_j^+$.
For the stated endpoint subspaces both work charges vanish, proving
the two lift identities.
\end{proof}

\begin{proof}[Mass bound for an arbitrary marked vector]
We now bound the mass outside the clean profile. At position $i$ let $u_i$ be the direct
sum of the retained vectors on all wrong columns of that occurrence
(wrong backgrounds at updates), and put $\nu_i=\norm{u_i}$. These
spaces can change dimension across a contact. The norm calculation
above yields
\[
 \norm{\xi}^2=\mathcal M(g)+\sum_i M_i\nu_i^2
                           +M_{\rm hid}^0+M_{\rm hid}^\perp .
\]
On an internal or selected leaf link let $\delta_e$ be the norm of
the difference of the two wrong vectors after applying the indicated
work unitary, and put $q_e=0$. On a contact use the map $D_e$ of
Appendix~\ref{sec:traversal} restricted to wrong columns: select
matching active flags and apply $G_e^* W_e$ as above. Set
\[
 \delta_e=\norm{D_e u_{i_o}-u_{i_u}},\qquad
 q_e^2=\norm{u_{i_o}}^2-\norm{D_e u_{i_o}}^2 .
\]
The bijections show that $D_e$ is a partial isometry. The quantity
$q_e^2$ counts exactly the ordinary squared mass lost to a flag
mismatch or, at a parent, to $p_t=1$. At a child there is no loss
from selecting $a$, since the occurrence already fixes it. Thus
$\eta q_e^2$ is bounded by the contact's $\eta$ charges: each lost
column fails at least one such test. For a fixed physical contact
we sum only over disjoint parent prefixes, taking the child subset
$sa$ where appropriate. Different ends, directions and child labels
carry distinct pin charges even when they meet at one ordinary label.
This proves the bound on their sum without multiplying any charge by
the number of visits.

At a contact the two triangle inequalities give
\[
 \nu_{i_u}\le\norm{D_e u_{i_o}}+\delta_e\le\nu_{i_o}+\delta_e,\qquad
 \nu_{i_o}^2\le(\nu_{i_u}+\delta_e)^2+q_e^2 .
\]
On all other edges the work map is unitary. Thus on every edge, in
\emph{either} orientation $i\to j$,
\[
 \nu_j^2\le(\nu_i+\delta_e)^2+q_e^2 .
\]
Let $E_\perp$ be $\sum_e c_e^-\delta_e^2$ plus all the $\eta$ charges
at contacts and both roots. The edge sum is exactly the wrong part
of the retained link comparison, including the matching squares.
The two root charges dominate $\eta(\nu_0^2+\nu_\ell^2)$, since
every nonzero control word fails at least one bit test. In all,
\[
 E_{\rm p}+E_\perp+E_{\rm hid}^0+E_{\rm hid}^\perp
             +E_{\rm med}+E_{\rm res}\le E .
\]
Indeed the tree split is orthogonal at each control word; the even,
odd and exchange bounds are simultaneous at each background; and the
matching squares, residuals and two portions of the pins are separate
summands. No work charge pays for wrong-control mass.

\smallskip\noindent\emph{Summing the two halves.}
Read the left half from $0$ toward the midpoint and the right half
from $\ell$ toward it. For either half $I$ starting at $b$, put
\[
 E_I=\sum_{e\in I}c_e^-\delta_e^2+
       \eta\left(\nu_b^2+\sum_{e\in I}q_e^2\right).
\]
The halves have disjoint edges and different root tests, so
$E_{\rm left}+E_{\rm right}\le E_\perp$. For the segment $J_i$ from
$b$ to $i$ let $r_i=\sum_{e\in J_i}1/c_e^-$. The step bound implies
\[
 \nu_i\le\sqrt{\nu_b^2+\sum_{e\in J_i}q_e^2}
          +\sum_{e\in J_i}\delta_e
       \le\sqrt{(\eta^{-1}+r_i)E_I} .
\]
For the first inequality start at $b$ with equality. If the bound
so far is $x+y$, with $x$ the square root and $y$ the sum of
differences, the next bound is
\[
 \sqrt{(x+y+\delta_e)^2+q_e^2}
 \le\sqrt{x^2+q_e^2}+y+\delta_e
\]
by the triangle inequality in $\R^2$. The second inequality follows
by Cauchy--Schwarz with weights $\eta,c_e^-$.

Each half has the same masses and conductances and is itself
palindromic: a load is followed by a symmetric child walk and the
reverse unload, starting with the symmetric leaf path. This induction
concerns the scalar lists, not the work unitaries. The halves share
one vertex of mass one. Each therefore has mass $(S+1)/2$ and
resistance $R_-/2$. Reflection pairs distances from either end to sum
to $R_-/2$, giving $\sum_{i\in I}M_i r_i=(S+1)R_-/8$.
Counting the midpoint twice gives an upper bound. Thus
\[
 \begin{aligned}
 \sum_i M_i\nu_i^2
 &\le\frac{S+1}{2}\left(\frac{R_-}{4}+\frac1\eta\right)E_\perp\\
 &\le\frac{193}{192}\left(\frac5{36}+\frac1{24}\right)D E_\perp
 =\frac{2509}{13824}D E_\perp\le\frac3{16}D E_\perp .
 \end{aligned}
\]
Here we used $S\ge192$, $R_-\le10R/9$ and $1/\eta\le R/12$.
Set $E_{\rm rem}=E-E_{\rm p}-E_{\rm med}-E_{\rm res}$. Since the two
hidden masses each cost at most $D/200$ times their own charge,
\[
 \norm{\xi}^2-\mathcal M(g)
 \le\tfrac{3D}{16}(E_\perp+E_{\rm hid}^0+E_{\rm hid}^\perp)
 \le\tfrac{3D}{16}E_{\rm rem}.\qedhere
\]
\end{proof}

\subsection{Proof of Proposition~\ref{prop:yes}}\label{proof:yes}

\begin{proof}
Inserting the retained inputs with their fixed tags, the compiled
program and the prescribed blank slots identifies the allowed input
space isometrically with $\ran P_{\rm in}$. Indeed the inverse on
allowed basis words reads the retained slots; no free tag is pinned.
By Lemmas~\ref{lem:compiler} and~\ref{lem:path}, $U$ is unitary on all
work and executes the rational circuit on this subspace.

For $h=1$ we have $N\le2$. The small-instance conclusion of
Appendix~\ref{sec:compiler} gives a perfectly accepting initialized
unit vector $x$ for the rational circuit. Take both endpoints equal
to $x$ and the profile constant. Its mass is $S$ and its cost is
$0=A_0$.

For $h\ge2$, Lemma~\ref{lem:rational} gives an initialized unit $x$
with
\[
 z=(\id-Q_{\rm rej})Ux,\qquad
 \norm{z}^2\ge 2/3-4/10^5\ge t_Y^2 .
\]
Put $v=z/\norm{z}$. The accepting space contains two distinct basis
words, since there is a work bit other than the output. Projecting
these words off $v$ leaves at least one nonzero vector; normalize it
to an accepting unit $w\perp v$. Then $\langle Ux,w\rangle=0$ and
$\langle Ux,v\rangle=\norm{z}$. Consequently
\[
 a=\frac{t_Y}{\norm{z}},\qquad
 y=U^*\bigl(av+\sqrt{1-a^2}\,w\bigr)
\]
give a unit $y\in\ran Q$ with $\langle x,y\rangle=t_Y$ exactly.
Appendix~\ref{app:profiles} supplies $g$ of positive mass with
$g_0\in\C x$, $g_\ell\in\C y$ and $\D_+(g)\le A_0\mathcal M(g)$.
Both endpoint tests vanish by linearity. In either case divide the
lift of Lemma~\ref{lem:mass} by $\sqrt{\mathcal M(g)}$.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:boundary}}\label{proof:no}

\begin{proof}
All charges in Lemma~\ref{lem:mass} are nonnegative, so $F\succeq0$.
For the two further bounds use the following consequence of the same
decomposition. Suppose $a\ge3D/16$, $J'\ge0$ and
$\mathcal M(g)\le a(E_{\rm p}+J')$. Then
\[
 \begin{aligned}
 \norm{\xi}^2&\le a(E+J'-E_{\rm med}-E_{\rm res}),\\
 \norm{\psi}^2&\le(a+\alpha^{-1}+C_{\rm res})(E+J') .
 \end{aligned}
\]
For the second line apply the triangle inequality and then
Cauchy--Schwarz to the three bounds $\norm{v_i}\le\sqrt{a_i E_i}$:
the squared sum is at most $(\sum_i a_i)(\sum_i E_i)$. This returns
the two omitted mediator components without assuming orthogonality.

\smallskip\noindent\emph{Anchoring at the midpoint.}
Write $g_*=g_{\ell/2}$. On either half, telescope from the midpoint
and apply Cauchy--Schwarz with the lower conductances. The squared
difference at $i$ is at most its resistance distance from the midpoint
times the edge energy of that half. The same reflection sum as in
\S\ref{proof:mass}, now measured from the other end of each half, gives
\[
 \sum_i M_i\norm{g_i-g_*}^2
 \le\frac{(S+1)R_-}{8}\D_-(g)
 \le\frac3{16}D\D_-(g) .
\]
Indeed $(193/192)(5/36)<3/16$. In the weighted profile norm the
constant part has squared norm $S\norm{g_*}^2$. By the midpoint trace
and weighted Cauchy--Schwarz,
\[
 \mathcal M(g)\le
 \left(\frac Sd+\frac{3D}{16}\right)
 \left(d\norm{\Pi_*\psi}^2+E_{\rm p}\right).
\]
Use $J'=d\norm{\Pi_*\psi}^2$ and $a=S/d+3D/16$ above. By
\S\ref{sub:footprint},
\[
 c(a+\alpha^{-1}+C_{\rm res})
 \le\frac{77}{32}\left(\frac16+\frac3{16}+\frac3{64}\right)
 =\frac{5929}{6144}<1 .
\]
Thus $c\norm{\psi}^2\le E+d\norm{\Pi_*\psi}^2$ without a promise.

\smallskip\noindent\emph{The NO floor.}
On a NO instance Lemma~\ref{lem:compiler} gives
$\norm{QP_{\rm in}}\le t_N$, with $t_N=0$ at height one.
Taking adjoints gives $\norm{P_{\rm in}Q}\le t_N$. The soft endpoint
comparison of \S\S\ref{sub:two-tests} and~\ref{sub:uniform-grid}
gives, with $a=4096D/k_N$,
\[
 \mathcal M(g)\le a\bigl(\D_-(g)+\gamma\norm{(\id-P_{\rm in})g_0}^2
              +\norm{(\id-Q)g_\ell}^2\bigr)\le a E_{\rm p} .
\]
The passing index there satisfies $0<k_N/4096<\pi^2/4<16/3$,
so $a\ge3D/16$. Taking $J'=0$ in the joint estimate yields
$\norm{\psi}^2\le E/B_0$ for every marked vector, as required.
\end{proof}

\Needspace{13\baselineskip}
\section{From a block form to five-qubit checks}\label{sec:physical}

\subsection{Proof of Lemma~\ref{lem:sectors}}\label{proof:sectors}
Let $\Lambda$ be the set of stage labels, including the private mediators.
The stage register has $t_*=\abs{\Lambda}$ qubits; the work, path and
flag qubits carry the blocks $F_{ij}$. Write $s_i=\sigma_i^-$ here for
the lowering operator at $i\in\Lambda$.

\begin{proof}
For each residual stage string $z$, define a marked vector by
\[
  (L_z\Psi)_i=(\bra z\otimes\id)s_i\Psi .
\]
Inserting the resolution of the stage identity between raising and
lowering gives
\[
 \widehat F=\sum_z L_z^* F L_z,\qquad
 \sum_z L_z^* L_z=\mathcal N,\qquad
 \sum_z L_z^*\Pi_*L_z=n_{m_*}.
\]
The last identity keeps only the component $i=m_*$. Thus the bound
$F+d\Pi_*\succeq c\id$ of Lemma~\ref{lem:boundary} gives
$\widehat F\succeq c\mathcal N-dn_{m_*}$, with no restriction on
entanglement with the other registers.

Every $s_i^*s_j$ preserves stage number. In the sector with $a$ ones,
$a\ge2$, adding the correction gives
\[
 F_{\phys}\succeq
 ac\id-dn_{m_*}+(a-1)(dn_{m_*}-c\id)
 =c\id+(a-2)d n_{m_*}\succeq c\id .
\]
The lift annihilates the vacuum, where the correction is $c\id$.
With one excitation only $L_0$ survives: it identifies the occupied
site with its marked label isometrically, and the correction vanishes.
This proves the three sector statements in Figure~\ref{fig:profiles}.

The one-excitation block is positive, and on NO instances is at least
$B_0\id$ by Lemma~\ref{lem:boundary}. Here $B_0<c$: for $h\ge2$,
$k_N\le4096$ gives $B_0\le1/D$; for $h=1$, Appendix~\ref{app:profiles}
gives $B_0=7209/5141334592$ and $D=4905040/3$, so $B_0D<19/8$.
In both cases use $cD\ge19/8$. The sector bounds therefore imply the
claimed full-space bounds, since there are no cross terms between
different stage numbers.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:prices}}\label{proof:prices}
We specify the signed list first. Locality refers to the declared
support, even when the matrix acts trivially on some of its sites.
The price bounds the norm of the matrix on that support, before the
half-identity shift.

\begin{proof}[Signed decomposition and local norm bounds]
Expand each piece in words of one-site matrix units. Concatenate sums
in the indicated order, distribute products with the left word as outer
index, and take adjoints word by word, reversing the factors in each
word. Scan words and then factors from left to right, keeping each site
on its first appearance, before cancellation. This order, not numerical
site order, determines both matrix indices. Write an identity factor
as the empty word. Extension by spectator identities and a permutation
of tensor factors preserve the norm.

For a square $\norm{\sum_i D_i x_i}^2$, include the coefficients
in $D_i$. In the given coordinate order take the upper triangle row
by row, writing $s_i^*s_j\otimes D_i^*D_j$ with the stage units first
and appending the adjoint for $i<j$. This is precisely the lift of
the marked square, by linearity in its matrix units. Below, the
square of a lowering expression $L$ means $L^*L$. We group terms
of these expansions, not products of already lifted block matrices.

\smallskip\noindent
\textit{Centers.}
Use stored-layer order, then child $0,1$, and for each child load
then unload. At update $u$ use the forward gates and controls
$\mathcal U_i$ of Definition~\ref{def:center}. For each $i,j$ take
\[
 \begin{aligned}
   G_{ij}&=4(\id-\swap_{A_i B_j})
       +\tfrac12 Y_{A_i}Y_{B_j}+\tfrac12\delta_{ij}\id,\\
   B^{\rm cross}_{ij}&=\frac{n_u}{r^2}\mathcal U_i G_{ij}\mathcal U_i^*,
   & w^{\rm cross}_{ij}&=\frac{15+\delta_{ij}}{2r^2}.
 \end{aligned}
\]
Follow these by $n_uY_{B_i}Y_{B_j}/r^2$ at price $1/r^2$ for $i<j$;
both lists use $i$ as the outer index. The Kronecker terms supply
the $r\id/2$ in $Y_B^2/2$. Every control except $\mathcal U_i$
cancels from a cross term by disjointness, and none is needed on
the second list. The sum is exactly $n_u\mathcal U C_r\mathcal U^*$.

The swap commutes with $Y\otimes Y$. On its antisymmetric line
$Y\otimes Y=-\id$, so the undressed cross term before the Kronecker
addition has eigenvalue $8-1/2$. On the symmetric subspace its norm
is at most $1/2$. This proves the cross price, including the stage
projection. The other price follows from unitarity. A cross piece uses
one stage, two flags and at most two work sites, even when $i=j$;
the second list uses only three sites. Per center the price is
\[
  \frac{15r^2+r}{2r^2}+\frac{\binom r2}{r^2}=8.
\]

\smallskip\noindent
\textit{Contacts.}
After all centers, use the same update order, empty end then full end.
At end $e$ let $o,u,z_i$ denote the ordinary, update and private
mediator labels, and let $E_i$ project onto disagreement of flag $i$
with this end. Define
\[
 L_e=b_* W_e s_o-s_u,\qquad \rho_r=\eta+b_*^4\alpha .
\]
The following pieces include the contact's own format pins.

\begin{itemize}
\item Take one base piece, at price $(1+b_*^{-2})/r$:
\[
  \frac{L_e^*L_e}{r b_*^2}
  +\ind{e\ {\rm at\ parent}}\,\eta n_o [p_t=1].
\]
The indicator selects just the empty end of forward layer zero.
Without the pin, split by the number of ones on $o,u$. At zero the
square vanishes; at one the row $(b_*W_e,-\id)$ has squared norm at
most $b_*^2+1$; at two the two lowered strings are orthogonal,
giving the same bound. At a parent $W_e=[p_t=0]$. In the complementary
block the price needed is at most $1/(r b_*^2)+\eta$, still covered
because $\eta<24/R<1/r_*\le1/r$ by \S\ref{sub:footprint}.
Indeed $R\ge76r_*$ for $h\ge2$ and $R=2800/3$ for $r_*=4$ at
$h=1$. This piece uses two stages and at most one path bit.

\item For each $i$ take one hopping piece at the indicated price:
\[
 \begin{aligned}
  &\frac{L_e^* E_i s_{z_i}+s_{z_i}^* E_i L_e}{r b_*^3}
       +\rho_r n_o E_i,
  & w&=\frac{b_*+1}{r b_*^3}+\rho_r .
 \end{aligned}
\]
In the numerator pair $b_*s_o^*s_{z_i}W_e^*E_i$ with its adjoint,
then $-s_u^*s_{z_i}E_i$ with its adjoint. Append the pin last.
For distinct stages $j,k$ and a spectator contraction $D'$, the
operator $s_j^*s_k D'$ plus its adjoint has norm at most one: it
vanishes on local numbers zero and two, and the one-excitation
block has off-diagonals $D',(D')^*$ and zero diagonal. Apply this
twice and add the pin price. The support is three stages, one flag
and at most one path bit.

\item For each $i$, delete $i$ from the list of $2r$ flag indices and
partition the remainder consecutively into groups $C$ of three,
allowing a shorter final group. Take
\[
   \frac{n_{z_i}}{r b_*^4}\sum_{j\in C}
       \left(E_iE_j+\frac{\id}{2r-1}\right),
   \qquad w=\frac{2\abs C}{b_*^4(2r-1)} .
\]
The price follows by bounding each projection by one. The support
is one stage, flag $i$ and at most three other flags.
\end{itemize}

To verify the regrouping, multiply the unpinned contact of
Appendix~\ref{sec:contact} by $r b_*^4$. Its lifted main square is
the square of $b_* L_e+\sum_i E_i s_{z_i}$. For $i<j$ its mixed
mediator terms cancel those of the square of
$E_iE_j(s_{z_i}-s_{z_j})$. The main diagonal $n_{z_i} E_i$ and the
agreement pin $n_{z_i}(\id-E_i)$ sum to $n_{z_i}$. The pair squares
add $n_{z_i}\sum_{j\ne i}E_iE_j$. Splitting the constant over these
$2r-1$ neighbors gives exactly the last group of pieces. This
cancellation is an operator identity on every stage sector.

\smallskip\noindent
\textit{Trees and leaf gates.}
Go through the input tree and then the output tree in depth and
address order. At each internal parent $p$ with children $c_0,c_1$
and program-bit projections $Q_a$, put both branches in one piece:
\[
 \frac18\sum_{a=0}^1
 \left((s_p-s_{c_a})^* Q_a(s_p-s_{c_a})
                 + n_{c_a}(\id-Q_a)\right).
\]
In each program block this is one selected difference and one
disabled-child pin. The difference square has norm at most two
before scaling, by the same two-stage calculation as for a base.
Thus the four-site piece has price $3/8$. Next, in six-bit address
order, take the square of $s_{O_s}-G_s s_{I_s}$ divided by eight for
each decoded gate $G_s$. Unitarity gives price $1/4$, with two stages
and at most three data bits. These are precisely the scaled tree and
gate charges of Lemma~\ref{lem:tree}. There are $2(2^6-1)=126$
parent pieces and $64$ gate pieces, of total price $253/4$.

\smallskip\noindent
\textit{Root controls, work and output.}
At $v_{h,0}$ and then $v_{h,2}$, group the $h$ path bits followed by
the $2T_0$ flags into consecutive groups of four, with a shorter
final group if necessary. Each piece
is the stage occupation times $\eta$ times the sum of the group's
one-bit failure projections, priced at $\eta$ times its length.
At $v_{h,0}$ take one guarded failure projection at rate and price
$\gamma$ for each prescribed work bit. Use the fixed retained tags,
root blanks, program, scratch and lower banks in turn, omitting the
$f$ free tags. Finally take $n_{v_{h,2}}Q_{\rm rej}$ at price one.
Each work or output test uses just two sites. The pieces through
rejection sum to $\widehat F$.

\smallskip\noindent
\textit{Vacuum and star.}
Take $c(\id-n_{m_*})$ at price $c$. Delete $m_*$ from the stage list
and split the remainder into consecutive groups $G$ of four,
with a shorter final group if necessary.
For each group take
\[
   \sum_{i\in G}\bigl(d n_{m_*}n_i-c n_i\bigr),
   \qquad w=\abs G d .
\]
The sum including the vacuum piece is precisely
$c(\id-\mathcal N)+d n_{m_*}(\mathcal N-\id)$ since $n_{m_*}^2=n_{m_*}$.
By~\eqref{eq:headline-scale},
$0<c\le77/(32D)<6/R\le d$ since $S\ge1$. Hence each group has
norm at most $\abs G\max(c,d-c)\le\abs G d$ on all stage strings.
The first group has one-based support $(2,1,3,4,5)$: its first
factor names the midpoint, not the initial root.

All eight families are Hermitian with positive rational prices.
The gates of Lemmas~\ref{lem:rational} and~\ref{lem:compiler}, the
one-site matrix units and the Pauli matrices have entries in
$\Q+\mathrm i\Q$. All operations above preserve this property.
\end{proof}

\begin{proof}[General counts and prices]
There are four updates and eight contact ends per layer. With
$g_r=\ceil{(2r-1)/3}$, a contact end has $1+2r+2rg_r$ pieces.
Including the centers, the layer count is
\[
  16r^2\le 6r^2+14r+8+16rg_r\le22r^2 ,
\]
using $2r-1\le3g_r\le2r+1$ and $r\ge4$. For the other families we
need the following register bounds:
\[
 \begin{gathered}
  T_0\ge4J\ge48h,\qquad D_{\rm work}\le2T_0+10,\\
  t_*=254+8J-h+16T_0\le24T_0 .
 \end{gathered}
\]
Indeed the leaf bank has ten bits. At parent size $b$ the bank has
at most $12b+P_b$ bits including scratch. This is at most twice the
level width sum $T_b$ of \S\ref{proof:widths}: at $b=2$ use $P_2=40$
and $T_2=48$; otherwise $2T_b-P_b\ge4E_b\ge12b$.
The stage count includes $254$ tree vertices, $3h$ higher nodes,
$4J$ updates, $4(J-h)$ connectors and $16T_0$ private mediators.
Adding the nonstage qubits gives
\[
  q=t_*+h+2T_0+D_{\rm work}
   =254+D_{\rm work}+8J+18T_0 .
\]

Beyond the layers the exact count is
\[
  190+2\ceil{\frac{h+2T_0}{4}}+(D_{\rm work}-f)
           +2+\ceil{\frac{t_*-1}{4}} .
\]
The two ceiling contributions including their prefactors are at most
$2T_0$ and $6T_0$, respectively. Consequently
\[
  16Q_2\le s\le22Q_2+10T_0+205,\qquad
  9s<76Q_2+128T_0^2 .
\]
For the last inequality use $Q_2\le T_0^2$ and
$90T_0+1845<6T_0^2$ for $T_0\ge48$.

\smallskip\noindent
\textit{Adding the prices.}
Each end's diagonal prices sum to $4r/b_*^4$, since its groups
partition $2r-1$ neighbors for each of $2r$ indices. Leaving the
$\rho_r$ portion of the hops aside, the layer costs
\[
  32+\frac{8(1+b_*^{-2})}{r}
      +\frac{16(b_*+1)}{b_*^3}+\frac{32r}{b_*^4}\le\frac{565}{8}.
\]
For $r=4,8,16$ these totals are $97/2,221/4,565/8$. Otherwise $r\ge32$
and $b_*\ge3$, so the three terms after $32$ are at most $1,64/27,32$.
We also have $b_*^4\le4r$: check the dyadic widths through $32$
directly, then use $r^{1/4}+1\le\sqrt2\,r^{1/4}$ for $r\ge64$.

Lemma~\ref{lem:layer} gives $S\ge8V$, $R\ge15V$, and hence
$D\ge120T_0^2$ since $V\ge T_0$. Each dyadic rate is less than
twice its unrounded value. The following bounds account for all
remaining prices except the trees:
\[
 \begin{aligned}
  16T_0\eta &<384T_0/R\le128/5<48,\\
  16\alpha\sum_{\mathcal P}r b_*^4
      &\le64Q_2\alpha<8192T_0^2/D\le1024/15<69,\\
  2(h+2T_0)\eta &<48(97/48)T_0/R\le97/15<7,\\
  (D_{\rm work}-f)\gamma &<256(53/24)T_0/R<38,\\
  1+c &<2,\qquad (t_*-1)d<288T_0/R<20 .
 \end{aligned}
\]
Here the first two lines restore the hop pins; parent pins already
fit inside the bases. For the work line use $10\le(5/24)T_0$.
Adding the tree price $253/4$ gives
\[
 \sum_i w_i\le71J+989/4,\qquad W\le H+71J+248<93J,
\]
because $H\le h+1$ and $J\ge12h$. Also $W<10722H$: for $N\ge2$
use $J\le151(H-1)$, and for $N=1$ use $J=12$.

\smallskip\noindent
\textit{Pitch from height two on.}
At $h=2$ we have $J=37$ and $r_*=64$, so
$s\ge16\cdot64^2>8\cdot93\cdot37>8W$. For $h\ge3$ the root
transfer width is at least $P_{n/2}\ge26n$. Indeed $P_4=208$ at
$n=8$, and $P_b\ge2P_{b/2}$ propagates the inequality. Since
$4^h\ge11h$ by induction from $h=3$,
\[
   s\ge16r_*^2\ge10816\cdot4^h
      >8\cdot93\cdot151h>8W .
\]
Thus $\lambda=s/W$ throughout $h\ge2$. Every piece has a copy, and
rounding adds less than one copy per piece:
\[
  s\le m<s+\lambda\sum_i w_i<2s,\qquad W\le Z<2W.\qedhere
\]
\end{proof}

\begin{proof}[Exact counts and maximum incidence at height one]
Here $N\le2$, so $0\le f\le3N+1\le7$ by retaining just the operands
and output. The twelve width-four layers give $T_0=48$,
$D_{\rm work}=10+8+40=58$, $t_*=1117$ and $q=1272$.
There are $48$ centers and $96$ ends, of $22$ and $33$ pieces each.
Thus
\[
 s=1056+3168+190+50+(58-f)+2+279=4803-f .
\]
The path totals $S=8759/5$, $R=2800/3$ give $X_*=2^{26}$ and
\[
  \eta=1/64,\quad \alpha=1/16384,\quad \gamma=1/4,\quad
  d=1/128,\quad c=49/2^{25}.
\]
With $b_*=2$ the base price is $5/16$ and a hop costs
$3/32+1/64+1/1024=113/1024$. Each end thus costs
$5/16+8(113/1024)+1=281/128$. In list order the prices sum to
\[
 \begin{aligned}
 \sum_i w_i
  &=384+\frac{843}{4}+\frac{253}{4}+\frac{97}{32}
    +\frac{58-f}{4}+1+c+\frac{279}{32}\\
  &=\frac{2741-f}{4}+\frac{49}{2^{25}} .
 \end{aligned}
\]
Since $H\in\{1,2\}$, this gives $685\le W\le688$ and
$s/W\le4803/685<8$. Hence $\lambda=8$.

At this pitch the second column gives copies per piece. The next
five columns count printed occurrences by declared arity. Dividing
each family row by its copy count recovers the raw histogram.
\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lcrrrrr@{}}
\toprule
Family & Copies & $1$ & $2$ & $3$ & $4$ & $5$\\
\midrule
Cross pairs       & $4$ & & & & & $3072$\\
$B$-array pairs   & $1$ & & & $288$ & &\\
Bases             & $3$ & & $264$ & $24$ & &\\
Hops              & $1$ & & & & $704$ & $64$\\
Diagonals         & $1$ & & & $768$ & & $1536$\\
Sibling groups    & $3$ & & & & $378$ &\\
Leaf gates        & $2$ & & $32$ & $24$ & $24$ & $48$\\
Root controls     & $1$ & & $2$ & & & $48$\\
Initial work      & $2$ & & $116-2f$ & & &\\
Rejection         & $8$ & & $8$ & & &\\
Vacuum            & $1$ & $1$ & & & &\\
Star groups       & $1$ & & & & & $279$\\
\midrule
Printed & & $1$ & $422-2f$ & $1104$ & $1106$ & $5047$\\
Raw & & $1$ & $165-f$ & $1076$ & $842$ & $2719$\\
\bottomrule
\end{tabular}
\end{center}

To check the arities, all four slots of each bottom layer have two
work ports, including the interleaved program swaps. Thus all cross
pieces use five sites, with both cross prices rounding to four copies.
Exactly eight ends read $p_0$: the empty end of layer zero and the
full end of layer eleven for each child and direction. Their bases
and hops have one extra site. Each diagonal splits seven neighbors
as $3+3+1$, giving two five-site pieces and one three-site piece per
mediator. The gate menu has $3\cdot4$ single-slot codes, $4\cdot3$
ordered pairs, $4\cdot3\cdot2$ ordered triples and $16$ identities
including unused codes. Each gate adds its two stage sites. Finally
the root control groups split $97=24\cdot4+1$ at each endpoint,
whereas all $1116$ nonmidpoint stages fit into full groups of four.

Writing $m_a$ for the printed totals gives
\[
 m=\sum_a m_a=7680-2f,\qquad Z=960-f/4,\qquad
 \sum_a4^a m_a=5\,528\,676-32f .
\]
These satisfy $s\le m<2s$ and $W\le Z<2W$ over the whole stated
range of $f$. In particular the two rounding bounds hold also when
the pitch is not $s/W$.

\smallskip\noindent
\textit{Height one: maximum incidence.}
A work port of one forward gate for one child occurs in four cross
pairs in each direction and each pair has four copies. Count $32$
center occurrences per such port. In the bottom routing graph the
four receiving slots have degrees $(3,3,4,4)$; the eight sending
slots have degrees $(1,1,2,2,2,2,2,2)$. In each switch the receiver
appears in the first and last gates and the sender in all three.
Thus across the two children a leaf data bit has $12$ or $16$
forward gate ports and a root data bit has $6$ or $12$. Each leaf
program bit is swapped once per child. A root program bit has one
port in total, either a switch control or a swap.

Each leaf data bit also occurs in $3+2\cdot3+3\cdot3\cdot2=27$
gate codes, hence $54$ gate checks. It is initialized to zero and
is never the designated root output. In particular leaf slot $2$
(numbering from zero) has incidence
\[
  16\cdot32+54+2=568 ,
\]
and no leaf data bit has more. A leaf program bit at depth $j<6$
occurs in $2^{j+1}$ parent pieces across the two trees, giving at
most $2\cdot32+3\cdot64+2=258$ checks including initialization.
Root work bits have no tree contribution and at most
$12\cdot32+2+8=394$ checks, even counting both pins.

For the other sites one center has $70$ copies in all, and an end
has $35$, of which only $3+8=11$ touch either main stage or the
selector. A flag belongs to just one layer, so its incidence is
at most $4\cdot70+8\cdot35+2=562$, including both root tests.
The path bit has at most $8\cdot11+2$ checks. The midpoint has
$279$ star checks, one vacuum check and at most $2\cdot11$ contact
checks. Each other stage appears in just one star group. An update
has one center and two ends; a private mediator occurs at just one
end. An ordinary stage meets at most two ends at this height and
at most two sibling groups and one gate. Even allowing it all $50$
root controls and all $116+8$ work and rejection checks gives at
most $1+22+6+2+50+116+8<568$. This exhausts the register and the
maximizing leaf slot does not depend on the input tags.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:prices}]
The support and its order remain unchanged in every copy. Since
$\lambda\norm{B_i}\le\lambda w_i\le k_i$, each shifted matrix and
its complement are positive semidefinite. Summing the actual copies,
\[
 K=\frac1{2m}\sum_i k_i\left(\id+\frac{\lambda}{k_i}B_i\right)
   =\frac{\id}{2}+\frac{F_{\phys}}{2Z}.
\]
In both pitch regimes we have proved
\[
 \begin{gathered}
  H\le W\le Z<2W<\min\{186J,21444H\},\\
  9m<18s<2(76Q_2+128T_0^2).
 \end{gathered}
\]
By Lemma~\ref{lem:widths} and $N\le n\le2N$, the bounds on $q$ and
$s$ give $q=O(NH)$ and $m=\Theta(N^2H^2)$. One update site of a
widest layer occurs in all $r_*^2$ of its cross pieces, even on
padded slots. Each survives at least once. For $h\ge2$,
$r_*\ge u_n\ge P_{n/2}=\Theta(nH)$; at height one $r_*=4$.
Since incidence is at most $m$, the maximum has the asserted order.
\end{proof}

\subsection{Separation and description length}
Proposition~\ref{prop:yes} and the one-excitation identification give
$e(K)\le A$ on YES inputs. Lemma~\ref{lem:sectors} gives $K\succeq B\id$
on NO inputs. The path tests in Appendix~\ref{app:profiles} give
$A_0\ge0$ and $B_0-A_0>17/(50D)$. Since $B_0<c<1$ and $Z\ge1$,
these are valid thresholds $0\le A<B\le1$ and
\[
 \frac{17}{100SRZ}<B-A=\frac{B_0-A_0}{2Z}
       <\frac{77}{64SRZ}.
\]
At height one, $A_0=0$ and the value of $B_0$ in \S\ref{proof:sectors}
give the displayed thresholds of \S\ref{sub:small-costs}.
In general $S,R=\Theta(NH^2)$ by \S\ref{sub:footprint} and
$Z=\Theta(H)$, so $B-A=\Theta(1/(N^2H^5))$.

The grouping also bounds the size of the repeated numbers. The widths,
addresses, $W,s,m,k_i$ and $X_*$ have $O(H)$ binary digits by the
bounds above and~\eqref{eq:headline-scale}. The rates $\eta,\gamma,d,\alpha$
are powers of two with exponents of size $O(H)$, and $cX_*<153$
since $X_*<64D$. Each local entry uses a bounded number of arithmetic
operations on these data and the rational gate entries of
Lemma~\ref{lem:rational}, so its components still have $O(H)$ bits.

For the thresholds, the binomial coefficients in $a_j^2$ have
$O(r)$ bits by $\binom{2i}{i}\le4^i$ for $i\le r$. Thus the $O(r)$
mass and resistance summands of one stored layer have $O(r+H)$ bits
each, including the traversal multiplicity. Common denominators
formed by products give $O(Q_2+HT_0)$ bits for $S,R$ and $D$:
one sums per stored layer, not per call. The grid indices are bounded
by $16384$, so the threshold formulas preserve this
$O(N^2H^2)$ bound. The two thresholds appear once; each of the $m$
records has at most $4^5$ entries. This yields $O(N^2H^3)$ output
bits. Appendix~\ref{sec:machine} proves the bit-work bound, including
the intermediate calculations needed to choose the grid indices.

\Needspace{14\baselineskip}
\section{Scalar path tests and the vacuum ceiling}\label{app:profiles}

The path tests use only the masses, conductances and two rational
bounds on endpoint overlap. The printer never optimizes over witnesses.
A passing test will control every profile on the lower path; a failing
one will supply a trial on the upper path.

\subsection{The Schur test}\label{sub:schur}
Consider vertices $0,\ldots,L$ with $L\ge1$, masses $\mu_i\ge0$ of
positive sum and conductances $\kappa_i>0$ from $i$ to $i+1$. At level
$\sigma$ the form on vector-valued profiles is
\[
 \mathcal L_\sigma(g)=\sum_{i<L}\kappa_i\norm{g_{i+1}-g_i}^2
             -\sigma\sum_{i=0}^L\mu_i\norm{g_i}^2.
\]
For $0\le t\le1$ test strict positivity on nonzero profiles with
endpoints on two lines spanned by unit vectors $x,y$ with
$\langle x,y\rangle=t$. Such lines always exist in $\C^2$.

Initialize $(a,u,b)=(\kappa_0-\sigma\mu_0,\kappa_0,\kappa_0)$.
At each $i=1,\ldots,L-1$, put $p=b+\kappa_i-\sigma\mu_i$.
Fail if $p\le0$; otherwise replace
\[
 (a,u,b)\longleftarrow
 \left(a-\frac{u^2}{p},\ \frac{u\kappa_i}{p},
              \ \kappa_i-\frac{\kappa_i^2}{p}\right).
\]
Indeed, with $v=g_0$, the processed prefix before step $i$ contributes
$a\norm v^2-2u\operatorname{Re}\langle v,g_i\rangle+b\norm{g_i}^2$
apart from earlier squares. Adding the mass term at $i$ and its outgoing
edge gives the displayed update by removing the square
$p\norm{g_i-(uv+\kappa_i g_{i+1})/p}^2$.
After the loop put $b'=b-\sigma\mu_L$ and $w=g_L$. The remaining
form and the pass conditions are
\[
 a\norm v^2-2u\operatorname{Re}\langle v,w\rangle+b'\norm w^2,
 \qquad a>0,\quad ab'>(tu)^2.
\]
Here $u>0$ throughout. A pass suffices even for endpoints in arbitrary
subspaces with orthogonal projections $P_1,P_2$ satisfying
$\norm{P_1P_2}\le t$: since $\langle v,w\rangle=\langle v,P_1P_2w\rangle$,
its modulus is at most $t\norm v\norm w$. The scalar matrix on the two
lengths is positive definite. If both endpoints vanish, vanishing of every
removed square forces the entire profile to vanish by backward substitution.

Conversely a failure gives a nonzero profile on the prescribed lines
with $\mathcal L_\sigma(g)\le0$. At a bad pivot set $g_0=0$, $g_i=x$
and $g_j=0$ for $j>i$. Restore the earlier squares at their minima;
the value is $p\le0$. If all pivots pass but $a\le0$, use $(v,w)=(x,0)$;
otherwise on determinant failure use $((tu/a)x,y)$. Restore all removed
squares in either case. This includes equality, $t=0$ and zero endpoint
lengths. The trial has \emph{positive mass}: at zero mass its edge energy
would be zero, hence it would be constant and then zero since some
$\mu_i>0$. Thus the line test is exact and failure persists as $\sigma$
increases. At $\sigma=0$ it passes for $t<1$, since the lines have no
common nonzero constant.

\subsection{Integer evaluation}
For rational data take $C$ to be the product of the denominators of
$\sigma$, all $\mu_i$ and all $\kappa_i$. Write $w_i=C\kappa_i$ and
$z_i=w_{i-1}+w_i-C\sigma\mu_i$, setting $w_{-1}=w_L=0$.
Starting with $(\Delta_{-1},\Delta_0)=(0,1)$ and
$(\Gamma_{-1},\Gamma_0)=(1,z_0)$, use the same recurrence for both:
\[
 f_i=z_i f_{i-1}-w_{i-1}^2 f_{i-2}\qquad(i\ge1).
\]
Expansion along the last row gives the principal determinants on
$[1,i]$ and $[0,i]$, respectively, of the scaled scalar tridiagonal
matrix. Hence the interior pivots are
$\Delta_i/(C\Delta_{i-1})$; require $\Delta_1,\ldots,\Delta_{L-1}>0$.
Taking the determinant with either endpoint added to the interior,
and multiplying the coupling updates, gives
\[
 C\Delta_{L-1}(a,u,b')=
 \left(\Gamma_{L-1},\ \prod_{i<L}w_i,\ \Delta_L\right).
\]
Clearing the denominator of $t$ makes the final comparisons integral.
This is the printer's exact test, including for an empty interior.

\subsection{The two tests}\label{sub:two-tests}
Now use the retained path of Lemma~\ref{lem:path}, numbered $0,\ldots,\ell$,
with masses $M_i$ and $D=SR$. Set
\[
 (t_Y,t_N)=\begin{cases}
 (1,0),&h=1,\\
 (2041/2500,2887/5000),&h\ge2.
 \end{cases}
\]
The upper test uses $c_i^+$ and $t_Y$. The lower test uses $c_i^-$
and $t_N$ and adds two zero-mass vertices, joined to $0,\ell$ with
conductances $\gamma,1$, respectively. The line constraints now apply
to the new endpoints. More generally, for orthogonal projections
$P_{\rm in},Q$, minimizing the two new edge costs over their ranges
selects $P_{\rm in}g_0,Qg_\ell$. The resulting energy is
\[
 \mathcal E(g)=\D_-(g)+\gamma\norm{g_0-P_{\rm in}g_0}^2
                        +\norm{g_\ell-Qg_\ell}^2.
\]
For $Q=U^*(\id-Q_{\rm rej})U$ the last norm equals
$\norm{Q_{\rm rej}Ug_\ell}$. Extension leaves $\mathcal M(g)$ unchanged.
Since $\norm{QP_{\rm in}}=\norm{P_{\rm in}Q}$ by adjunction, if this
norm is at most $t_N$ a lower pass implies
$\mathcal E(g)\ge\sigma\mathcal M(g)$ for every $g$, including zero.

By Lemmas~\ref{lem:compiler} and~\ref{lem:path}, initialized work
executes the rational circuit. At $h\ge2$ the probability error of
Lemma~\ref{lem:rational} suffices since
\[
 t_Y^2<2/3-4/10^5,\qquad 1/3+4/10^5<t_N^2.
\]
On NO the acceptance bound for every initialized unit vector gives
$\norm{QP_{\rm in}}\le t_N$ by homogeneity. On YES take an initialized
unit $x$ with $s_x=\norm{Qx}\ge t_Y$. The range of $Q$ has dimension
at least two (the work register has a bit besides the output). Thus
for $v=Qx/s_x$ and a unit $w\in\ran Q$ perpendicular to $v$,
$y=(t_Y/s_x)v+\sqrt{1-(t_Y/s_x)^2}\,w$ is a unit accepting direction
of exact overlap $t_Y$, since $x-Qx\perp\ran Q$. At $h=1$ the exact
small-input margins give $QP_{\rm in}=0$ on NO and permit $y=x$ on YES.

\subsection{Angles and the grid}\label{sub:grid}
For either tested path let $r_i$ be cumulative resistance to vertex $i$
and $R'$ total resistance, including any added edges. For unit $x,y$
with overlap $t<1$, put $\theta=\arccos t$ and
$z=(y-tx)/\sin\theta$. The profile
\[
 g_i=\cos(\theta r_i/R')x+\sin(\theta r_i/R')z
\]
joins $x$ to $y$ and has mass $S$, since $x,z$ are orthonormal.
Each squared chord is at most the squared angle increment, so the
edge energy is at most $\sum_i\kappa_i(\theta/(R'\kappa_i))^2
=\theta^2/R'$. Here $R'=R$ on the upper path
and $R'=R_-+\gamma^{-1}+1\ge R$ on the lower path. Thus a level at
least $\theta^2/D$ fails.

For $h\ge2$ we have $\arccos^2 t_Y<19/50$ and $\arccos t_N<1$.
Indeed for $q(s)=1-s^2/2+s^4/24$, the difference $q(s)-\cos s$
and its first three derivatives vanish at zero, and its fourth derivative
is nonnegative. Thus $\cos s\le q(s)$ for $s\ge0$. Now
$q(\sqrt{19/50})=t_Y-23/60000$ and $q(1)=13/24<t_N$.
Hence both tests pass at zero and fail at $1/D$. Use the levels
$\sigma_k=k/(4096D)$: twelve bisections of $[0,4096]$ give adjacent
passing and failing indices in each test. Replace the left bound by
the midpoint on a pass, the right bound on a failure.
Take the first upper failure $k_Y$ and the last lower pass $k_N$.
At $h=1$ skip the upper test, set
$k_Y=0$ and bisect $[0,16384]$ fourteen times for the lower test;
$4/D$ fails since $\theta=\pi/2$. In particular, at every height
$k_N/4096<\pi^2/4$.

Set $A_0=\min(19/50,k_Y/4096)/D$. For any unit pair of overlap $t_Y$
there is a profile with
\[
 g_0\in\C x,\qquad g_\ell\in\C y,\qquad \mathcal M(g)>0,\qquad
 \D_+(g)\le A_0\mathcal M(g).
\]
At height one use the constant profile. Otherwise use the angular
profile or the failed upper test, according to which gives the minimum.
The failed-test profile need not have mass $S$.

\subsection{Reflection and the lower pass}\label{sub:reflection}
We first prove a two-projection inequality. If $P_1,P_2$ are orthogonal
projections, $\norm{P_1P_2}\le s\le1$, and $a,b>0$, then
\[
 \frac{\norm{z-P_1z}^2}{a}+\frac{\norm{z-P_2z}^2}{b}
 \ge\frac{1-s^2}{a+b}\norm z^2.
\]
By homogeneity consider a unit $z$. Write $v,w$ for the two projected
lengths and $x,y$ for the respective distances, so
$v^2+x^2=w^2+y^2=1$. If $vw\le xy$, squaring gives $x^2+y^2\ge1$.
Otherwise normalize $P_1z$ and $P_2z$. Their components along $z$
are $v,w$, and their perpendicular components have lengths $x,y$.
Thus $0<vw-xy\le s$ by the real part of their inner product. Since
$(vw-xy)^2+(xw+vy)^2=1$, in either case $(x+y)^2\ge1-s^2$.
Weighted Cauchy--Schwarz proves the inequality.

Suppose $\norm{P_{\rm in}Q}\le t\le1$. The addition map from the direct
sum of the two ranges has squared norm at most $1+t$: the cross term
for $x,y$ in the respective ranges is at most $2t\norm x\norm y$.
Its adjoint therefore gives
\[
 \norm{P_{\rm in}v}^2+\norm{Qv}^2\le(1+t)\norm v^2.
\]
On pairs take $P_1=\operatorname{diag}(P_{\rm in},Q)$ and $P_2$ the
projection onto equal pairs. Applying the last estimate to $(v,v)$
gives $\norm{P_1P_2}^2\le(1+t)/2$.

The retained masses and conductances are palindromes: each half pairs
a load with its reverse unload around the same child path, recursively,
and the leaf data are symmetric. For this estimate only, lower the
right endpoint conductance to $\gamma\le1$ (since $R\ge104n>128$).
The extended resistances are now symmetric, of total
$R_{\rm sym}=R_-+2/\gamma$. For $i\le\ell/2$ take $z=(g_i,g_{\ell-i})$.
Let $a$ be the resistance from the left virtual end to $i$, also that
from $\ell-i$ to the right virtual end; write $2b$ for the intervening
resistance. Then $2(a+b)=R_{\rm sym}$. Along any segment, telescoping
and weighted Cauchy--Schwarz bound squared displacement by resistance
times energy. The two outer segments thus pay at least
$\norm{z-P_1z}^2/a$, since projection minimizes distance. For $b>0$
the disjoint middle segment pays at least
$\norm{g_i-g_{\ell-i}}^2/(2b)=\norm{z-P_2z}^2/b$. Consequently
\[
 \mathcal E(g)\ge\frac{1-t}{R_{\rm sym}}
                   \bigl(\norm{g_i}^2+\norm{g_{\ell-i}}^2\bigr).
\]
At the midpoint $b=0$ the same conclusion follows from the estimate
on $\norm{P_{\rm in}v}^2+\norm{Qv}^2$ with $v=g_i$, using only the two
outer segments.

Weight this inequality by $M_i$ over \emph{all} indices, reversing the
pair for $i>\ell/2$. Reflection of the masses gives twice the profile mass
on the right, with the midpoint index used once. Since
$R_{\rm sym}\le(10/9+2/128)R=649R/576$, for $t=2887/5000$ we obtain
\[
 \mathcal E(g)\ge\frac{2(1-t)}{S R_{\rm sym}}\mathcal M(g)
             \ge\frac{304272}{405625D}\mathcal M(g).
\]
At $h\ge2$ apply this to the lower test lines: the product of their
projections has norm $\abs{\langle x,y\rangle}=t_N$. A failure at
$k=3072$ would give positive mass and edge energy at most
$3\mathcal M(g)/(4D)$ even before minimizing the virtual endpoints. This contradicts
$304272/405625>3/4$. Thus $3072\le k_N<4096$.

\Needspace{14\baselineskip}
\subsection{The height-one certificate}\label{sub:small-grid}
There are $48$ width-four visits, with $S_4=524/15$ and $R_4^+=136/9$.
Thus $S=8759/5$, $R=2800/3$, $D=4905040/3$ and $\gamma=1/4$.
The lower test begins with $a=u=b=1/4$. In order, the interior pairs
$(\mu_i,\kappa_i)$ are the word
$(\mathsf V^{12}\mathsf T^{13}\mathsf V^{12})^2(1,1)$, where
$\mathsf T=(1,1/8)$ and the columns below form $\mathsf V$:
\[
 \begin{array}{c|cccccc}
 \mu&1&6&176/21&216/35&176/21&6\\
 \kappa&1/4&9/20&81/140&81/140&9/20&1/4
 \end{array}
\]
Indeed each width-four visit starts with an ordinary vertex and crosses
two contacts and four internal cuts. Each half has $157$ edges, and
the last ordinary vertex leads to the right virtual end. Both virtual
masses are zero.

To certify the two adjacent outcomes without large determinants, put
$G=2^{36}$ and let $\downarrow,\uparrow$ round down and up to
multiples of $1/G$. At $k=9612$ use $\sigma=7209/5022760960$.
With each pair $(\mu,\kappa)$ compute $p=b+\kappa-\sigma\mu$ exactly
from the current rounded state and simultaneously update
\[
 (a,u,b)\longleftarrow\bigl(
 \downarrow(a-u^2/p),\ \uparrow(u\kappa/p),
 \ \downarrow(\kappa-\kappa^2/p)\bigr).
\]
Check $p>0$ before each division. The rounded $a,b$ are lower bounds
and $u$ an upper bound by induction: decreasing $b$ decreases the
pivot, and increasing $u$ only strengthens the indicated bounds.
At $k=9613$ use $\sigma=28839/20091043840$ and start $\bar b=1/4$.
For the first $314$ steps compute only
\[
 \bar p=\bar b+\kappa-\sigma\mu,\qquad
 \bar b\longleftarrow\uparrow(\kappa-\kappa^2/\bar p).
\]
As long as the exact pivots are positive this bounds $b$ from above;
an earlier nonpositive pivot already proves failure. The integer
checks are as follows (entries scaled by $G$):
\[
\begin{array}{r|rrr|r}
 \text{steps}&a&u&b&\bar b\\ \hline
 157&109206624&153983574&108615063&108611706\\
 314&699775&109200911&104639&95863\\
 315&526245&109200902&6008&\text{--}
\end{array}
\]
The minima of $\floor{Gp}$ and $\floor{G\bar p}$ are respectively
$8634566249$ and $8634561011$. At $9612$ both final diagonals are
positive, sufficient since $t_N=0$. At $9613$ the last pivot is at most
$1+95863/G-\sigma<1$, since $\floor{G\sigma}=98641$. If positive
it gives $b'=1-1/p<0$. Hence $k_N=9612$.

\subsection{Uniform arithmetic}\label{sub:uniform-grid}
At all heights the passing lower test and the angular bound give
\[
 \mathcal M(g)\le\frac{4096D}{k_N}\mathcal E(g)
 \quad(\norm{QP_{\rm in}}\le t_N),\qquad
 \frac{4096D}{k_N}>\frac{4D}{\pi^2}>\frac{3D}{16}.
\]
Set $B_0=(4096D/k_N+\alpha^{-1}+C_{\rm res})^{-1}$. At height one
$\alpha^{-1}=16384$ and $C_{\rm res}=64$, so
$B_0=7209/5141334592$. In general $3072\le k_N\le9612$, and the
rate and residual bounds of \S\ref{sub:footprint} give
$\alpha^{-1}+C_{\rm res}\le3D/64$. Therefore
\[
 DB_0\ge(4/3+3/64)^{-1}=192/265,\qquad
 DB_0<k_N/4096\le9612/4096<19/8\le Dc.
\]
Since $0\le DA_0\le19/50$ and $X_*\ge32D$ in
\eqref{eq:headline-scale}, we conclude
\[
 \frac{17}{50}<\frac{913}{2650}\le D(B_0-A_0)
 \le DB_0<Dc<\frac{19}{8}+\frac{D}{X_*}\le\frac{77}{32}.
\]

\Needspace{16\baselineskip}
\subsection{Proof of Lemma~\ref{lem:trial}}\label{proof:trial}
\begin{proof}
Take $\Omega=\ket{0}^{\otimes t_*}\otimes\xi$ with any unit vector
$\xi$ on the remaining qubits. Every stage lowering operator annihilates
$\Omega$, so $\widehat F\Omega=0$. Also $\mathcal N\Omega=n_{m_*}\Omega=0$.
Thus $F_{\phys}\Omega=c\Omega$, with no condition on the verifier.
In particular $e(F_{\phys})\le c$, and by \eqref{eq:printed} the same
vector has eigenvalue $1/2+c/(2Z)$ for $K$. Since
$Dc<77/32<\pi^2/4$ by $\pi>3.14$, the variational principle gives
\[
 e(K)-\frac12\le\frac{c}{2Z}<\frac{\pi^2}{8SRZ}.\qedhere
\]
\end{proof}

\subsection{Proof of Theorem~\ref{thm:ceiling}}\label{proof:ceiling}
\begin{proof}
Lemma~\ref{lem:sectors} gives $F_{\phys}\succeq0$ without a promise.
Using Lemma~\ref{lem:trial} and the paid shift in \eqref{eq:printed},
with $S,R,Z>0$, gives
\[
 0\le e(K)-\frac12=\frac{e(F_{\phys})}{2Z}
 \le\frac{c}{2Z}<\frac{\pi^2}{8SRZ}.\qedhere
\]
\end{proof}

\Needspace{14\baselineskip}
\section{The bit algorithm and proof of the main theorem}\label{sec:machine}

The printer computes the root program but never runs the quantum
computation.  Its output contains two potentially long fractions, the
thresholds.  We charge them separately from the entries repeated in
every copy of a check.

\subsection{The output format}
Let $\ell(u)$ count binary digits, with $\ell(0)=0$.  For $u>0$ write
$\operatorname{pos}(u)=1^{\ell(u)}0\operatorname{bin}(u)$, most significant digit
first, without leading zeros.  A reduced fraction $a/v$, $v>0$, has word
$\rho(a/v)=\ind{a<0}\,\operatorname{pos}(\abs{a}+1)\,\operatorname{pos}(v)$.
Juxtaposition denotes concatenation.  For $q$ physical qubits the answer is
\[
 \operatorname{pos}(q+1)\,\operatorname{pos}(m+1)\,\operatorname{pos}(X_*+1)\,
 \mathcal T_1\cdots\mathcal T_m\,\rho(A)\,\rho(B).
\]
Each record $\mathcal T_i$ begins with $\operatorname{pos}(a+1)$ for arity $a$,
followed by the $a$ one-based site numbers, each encoded by $\operatorname{pos}$.
To order the sites, scan the matrix-unit words of the signed piece before
cancellation.  Read the words in list order and the factors in each
word from left to right.  List each site only on its first appearance;
do not sort the addresses.

The record then gives all $4^a$ entries in $\Q+i\Q$ row by row, each
as two $\rho$ words, real part first.  Both row and column indices run
through bit strings in lexicographic order, with the first listed site
as the most significant bit.  For example, the first midpoint-star group
at height one has support $(2,1,3,4,5)$. The string $10000$ sets site~$2$
to one and the other four sites to zero.
Every copy has its own complete record.
Reserve scale zero (field $\operatorname{pos}(1)$) for malformed input: $q=m=1$,
the $2\times2$ zero matrix on site one, and endpoints $0,1/2$.

\subsection{The cost of a fetch}
The bit RAM has read-only input $x$ of length $\inlen=\abs{x}$ and an
initially empty write-only output.  Its four natural-number registers,
program counter and bit heap start at zero.  Each instruction of the finite
program $\Pi$ specifies an opcode, destination and source registers
(old values $v,u$) and a natural target.  Except on a taken branch or
halt, the counter advances by one.
\begin{itemize}
\item $0$ halts; $1$ through $5$ write, respectively,
$0,u,v+1,\floor{v/2},2v$ to the destination.
\item $6$ branches to the target if $u=0$; $7$ does so if $u$ is odd.
\item $8$ reads input position $u$ (from zero), returning $2$ past the
end; $9$ reads heap address $u$.  Both write to the destination.
\item $10$ stores $v\bmod 2$ at heap address $u$; $11$ appends
$u\bmod 2$ to the output.
\end{itemize}
A latch, initially false and invisible to the program, is set permanently
on fetching a designated address, before testing a store or reporting a
halt.  Any store with a clear latch fails.  Halt returns the latch and
the output in writing order.

Put $\ell_+(u)=1+\ell(u)$.  At counter $p$, let $z_j$ be the register
values, $\mathcal J$ the set of addresses holding ones and $o$ the output length.
Every fetch, including halt, costs $(1+\mathcal B)^2$, where
\[
\begin{aligned}
 \mathcal B={}&32+\inlen+o+\ell_+(p)+\sum_{j=0}^3\ell_+(z_j)\\
 &+\sum_{u\in \mathcal J}(1+\ell_+(u))
   +\sum_{I\in\Pi}\bigl(8+\ell_+(\mathrm{target}(I))\bigr).
\end{aligned}
\]
The last sum counts every instruction position, even with an unused
target.  An invalid fetch or insufficient budget causes failure.  The
work budget also bounds the fetch count since each charge is positive.

\subsection{Proof of Proposition~\ref{prop:printer}: framed words}\label{proof:printer}
To prove Proposition~\ref{prop:printer} we first build a program on three
stacks.  Each push, pop or top-bit test costs one, including the final
loop test.  An empty stack reads zero and stays empty on a pop.  A call
replaces the top frame $[u]=1u_1\,1u_2\cdots 1u_k\,0$ on the first
stack by its answer frame, preserving arbitrary suffixes on all three
stacks.  The empty word has frame $0$.  A scan pops marker and bit,
pushing bit then marker above a fresh zero on one or both auxiliaries.
At the delimiter this gives reversed frames; scanning back restores the
order.  Thus copying, exchanging two frames or parking one during a call
on the next costs linear overhead.  A pair has payload $[u]v$; a list
is a concatenation of frames.  Scans can split at an inner delimiter,
insert or strip markers, and save an argument for reuse after a test.

Only pushes increase length, so fixed compositions preserve polynomial
time.  For a loop return a continuation bit followed by the next state or
final answer.  Removing the first marker exposes the test bit; popping it
leaves the next frame.  With $t$ updates, state lengths at most $u$ and
cost per call at most a nondecreasing polynomial $f(u)$, the cost is
$O((t+1)(1+f(u)))$.  We bound both $t$ and $u$ in the original input
length.  Table lookup pays for scanning all skipped frames.  Only
polynomially bounded indices and counts become unary tallies; framed
tallies $0,\ldots,k-1$ take $k^2$ bits.  Convert a bounded binary count
by appending one mark per decrement; in the opposite direction
increment a binary counter during a scan.

Store magnitudes in binary, low digit first, pairing a signed numerator
with a positive denominator for fractions.  Compare and add by digit
scans; multiply by shifts and conditional additions.  For a positive
divisor try quotient bits from high to low with lower bits zero, retaining
a one if the trial product does not exceed the dividend.  For subtraction
scan with a borrow, first comparing magnitudes.  Each digit loop
has linearly many iterations with results of linear digit length.
Reduce by Euclid: if $a>0$ and $r=b\bmod a>0$, then $a\bmod r$ is less
than $r$ and at most $a-r$.  Thus two steps terminate or reduce the
first operand by at least half.  This gives polynomial cost for reduced
fractions, including
$0/1$, and for ceilings by integer division.

\subsection{Reading the verifier}
First count the input bits.  To read a positive field, count a nonempty
run of ones, require the separator and read that many digits starting
with one.  A premature end fails.  For each header field accumulate the
value by doubling and adding each digit, saturating at $\inlen+1$.
Induction gives the minimum of the cap and the true prefix value at
every step.  Save the header bit: one if both canonical counts $w,N$
are present and at most $\inlen$, zero otherwise.  A zero selects the
fixed answer at once.  Only with a one do we use the counts as loop
bounds.

Read $w$ tags from $00,01,10$ and $N$ gate records.  Three-bit opcodes
$0,\ldots,4$ require respectively $1,1,2,1,3$ operands, controls first.
Read distinct indices per gate, then a single final output index and no
trailing bits.  Test each index as a positive field with the same capped
comparison, now against $w$.  All other tags and opcodes fail.  These
scans require only polynomially many steps even on a truncated string:
no field scan passes the end, and the saved fields and unread suffix
partition the input up to fixed framing overhead.

Each reader consumes exactly its own encoding, proving unique recovery
by induction; conversely a successful parse re-encodes to the input.
On encodings, $2w+3N\le\inlen$ by the tags and opcodes alone, so the
bounds never reject a verifier.  Any failure selects the fixed answer
without changing the header bit.  No promise test is made.

On success scan the wire range for operands and the output.  Use their
zero-based ranks among survivors but read tags at the original addresses.
Since $\ceil{\log_2 N}=\ell(N-1)$, set $H=1+\ell(N-1)$, $h=\max(1,H-1)$
and pad only the internal gate list with identities to $n=2^h\le2N$.
Bisect $[0,1]$ exactly $\ell(10^5N-1)$ times for the rational gates.
At midpoint $p/v$ retain the right half if $(p+v)^2<2v^2$, the left
otherwise; the grid denominator doubles.  Write the midpoint of the
resulting interval after all bisections as $p/v$.  The circle
coordinates have numerators $v^2-p^2,2pv$
over $v^2+p^2$, all of $O(H)$ bits.

\subsection{Computing the program}
Use increasing indices and lexicographic tuples unless otherwise stated.
For either half of a block of size $b=2^{t+1}$ scan the $4b$ slots,
retaining just those touched in the half.  There are at most $3b/2$.
Here are the search orders for Lemma~\ref{lem:routing}.  The order of
a search matters because it can change the program bits.

For $b=2$ use the four rows of the bottom table in
Appendix~\ref{sec:compiler}, in their given order.  For $4\le b\le32$
use rows indexed by copy $a=0,1$ and offset $j=0,\ldots,3b/4$, with
entries $(2ba+i,(i+j)\bmod 2b)$ for $0\le i<2b$.  Flatten by rows.
Process touched slots in increasing order.  With $\mu$ mates installed,
start a fresh search from the next slot with its edges in table order,
first listed first examined.  Carry each edge's path.  Skip seen
children.  At a new occupied child mark it seen and prepend the
extensions from its matched parent in table order.
At the first free child replace the mates on that path by its proposed
edges.  Only the initial parent and at most $\mu$ occupied children
generate extensions: at most $(\mu+1)E_b$ pops, with at most $\mu+1$
proposed edges per path.  Mark the final matched edges in table order.

For $b\ge64$ build the unit-capacity network on the $4b$ row-major
slots of the dyadic rectangle.  Number the shears by changed coordinate
(first, then second), offset ($0,1$), sign ($+,-$), in that order.
List source edges to the touched slots, then the first shear edges by
slot and direction.  At each of the next five levels, for each slot
list its split edge followed by its eight outgoing shear edges.  At
the sixth list the split then the fold to $\floor{i/2}$ for each
slot $i$.  Finish with the $2b$ child-to-sink edges.

Start with zero flow.  For each unit of demand, start a fresh first-in,
first-out queue at the source.  For each nonsink vertex removed scan
the edge list in order, following unused edges forward and used ones
backward.
Mark vertices on insertion, starting with the source, and carry the
path with each vertex.  On removing the sink toggle the path edges.
There are $54b+2$ vertices (six split levels), $O(b)$ edges and at most
$3b/2$ searches.  Each search removes each vertex at most once and
copies paths of length less than $54b+2$.  Both these searches and the
small-table searches therefore cost polynomial time with sequential
scans.  Lemma~\ref{lem:routing} ensures success in both cases.

For the large table write the shear marks by step, direction, then
source slot, followed by fold marks for even slots and then odd slots,
each in child order.  This puts $48\cdot4b+4b=196b$ bits in the table.
Find each requested destination by tracing its six marked shears and
fold, or by reading its mate in a small table.  Relabel the operands.

Start a pending list with the padded root.  Remove the first block.
If internal, append its two mark tables to the program prefix and
prepend both placed halves to the list, left first in each case.
At a leaf append just the six-bit menu index, high digit first.  In
opcode order list all distinct ordered operand tuples from slots
$0,\ldots,3$ lexicographically within each opcode.  Padding uses the
next code, $48$; the remaining codes also act as identity.

The pending programs form the unwritten suffix by
Lemma~\ref{lem:compiler}.  The sum of $2b-1$ over pending blocks starts
at $2n-1$ and drops by one per visit.  Their at most $n$ gate records
take $O(n^2)$ bits even with tally operands.  The prefix grows to
exactly $P_n$ bits by $P_1=6$, $P_b=2E_b+2P_{b/2}$.  These lengths and
the rounded $u_b$ are computed bottom up in $h$ steps, with
$P_n=O(nH)$ by Lemma~\ref{lem:widths}.  Bounding the state and the
number of block visits separately avoids composing polynomial bounds
through $h$ levels.

\subsection{Addresses and exact path sums}
Order the stored layers by receiving height $t=0,\ldots,h-1$ and then
forward index.  Within each layer use the four visits in child then
direction order (left before right, load before unload).  This is
storage order, not the order of the recursive walk.

Number the sites from one.  List the internal triples from the root
down, each in start, midpoint, end order.  Then list the input and
output trees, each by length and lexicographic address, including
its root just once.  For each visit list the update and, unless the
layer is last at its height, the connector after its forward index.
After all these sites append the mediators by visit, empty then full
end, in flag order.  This finishes the $t_*$ stages.  Append banks
from height zero through $h$, each with data, program and, at size
at least $64$, the two scratch arrays in order.  Finish with the
controls: $p_0,\ldots,p_{h-1}$, then the flags in layer order, $A$
before $B$.  Type and indices distinguish the names.  This table of
length $q$ permits address lookup by a full scan.

For a reduced fraction $a/v$ let $\nu(a/v)$ be the least integer
$k\ge0$ for which $\abs{a},v\le 2^k$.  Heights add as upper bounds for
products and quotients with nonzero divisor.  A sum costs at most one
bit more than the sum of the heights by cross multiplication;
reduction can only help.

Compute $b_*\le r$ from high bits to low: a positive trial $z$ satisfies
$z\le b_*$ exactly when $(z-1)^4<r$.  For the binomial factors start at
$u_0'=1$ and compute
\[
 u_{j+1}'=\frac{2(2j+1)u_j'}{j+1},\qquad \beta_j=\frac{u_j'}{4^j}.
\]
The integer division is exact since $u_j'=\binom{2j}{j}\le4^j$.
Thus $\nu(\beta_j)\le2j$ and
$\nu(a_j^2)=\nu(\beta_j\beta_{r-j}/\beta_r)\le4r$.
Only squared amplitudes enter the sums.  The remaining factors use a
fixed number of operations on $O(1+\log r)$-bit integers, omitting
zero-denominator mediator fractions.  Each summand has height $O(r)$,
so every partial sum and each layer total has height $O(r^2)$,
including both contacts in $R_r^+$.

Multiply each stored layer's contributions $1+S_r,R_r^+$ by
$4\cdot2^{h-1-t}$ and add the ordinary terms $1+13n,104n$,
respectively.  This gives $S,R$ without repeatedly adding the same
fractions.  The multipliers use $O(H)$ bits and
$Q_2\le T_0^2=O(N^2H^2)$.  Thus $S,R,D=SR$ have height
$O(Q_2+JH)=O(N^2H^2)$.

In contrast, their \emph{values} are between one and a polynomial in
$N$ by \S\ref{sub:footprint}.  For $X_*,d,\eta,\alpha,\gamma$ compare
$32D,6/R,12/R,64/D,128/R$, respectively, with powers of two,
allowing negative exponents.  Doubling or halving from one brackets
each argument in $O(H)$ steps.  Take the least power at least
as large as the argument.  In particular, as in~\eqref{eq:headline-scale},
$32D\le X_*<64D$ and $X_*$ is a positive integer.  The numerator
$\ceil{19X_*/(8D)}$ of $c$ before reduction is at most $152$.  All
these printed or local parameters have height $O(H)$, as does
$C_{\rm res}=r_*\ceil{r_*^{1/4}}^4$ since $r_*\le T_0$.

\Needspace{10\baselineskip}
\subsection{Integer arithmetic for the endpoint tests}
Build the two paths of Appendix~\ref{app:profiles} bottom up.  Start
with thirteen links of conductance $1/8$ between unit masses.  For
one half at the next height concatenate a load, the previous path
and the unload in reverse layer order; concatenate two such halves.
At every join keep just one ordinary mass.  A layer has its $r+1$
slice masses, the two $1/r$ contacts and the $r$ internal conductances
$c_j^+$ or $c_j^-$.  Reflection preserves $M_{r,j}$ and reverses the internal
links without changing their values (use $\beta_{j+1}/\beta_j=(2j+1)/(2j+2)$),
so the same slice order works on return.  For the lower test only,
attach new zero-mass endpoints by links of conductance $\gamma$ on the
left and $1$ on the right.  There are $h$ rounds and at most
\[
 13n+\sum_{r\in\mathcal O}(r+2)+2=O(NH^2)
\]
edges at any round, by Lemma~\ref{lem:widths}.  This time we do copy
the traversed lists; each entry has polynomial height.

Use the notation of Appendix~\ref{app:profiles} for a test on $L$
edges at $\sigma=k/(4096D)$.  Here $w_i$ denotes a scaled conductance,
not a price.  The common denominator $C$ is the product of the reduced
denominators of all $\mu_i$, all $\kappa_i$ and $\sigma$.  Its bit length
is at most the sum of the factor lengths, hence polynomial.  It has
separate factors for $\sigma$ and $\mu_i$ even if their denominators
agree.  Thus $w_i=C\kappa_i$ and $z_i=w_{i-1}+w_i-C\sigma\mu_i$
are computed by integer arithmetic with exact divisions, taking missing
$w_i$ to be zero.

Run the fraction-free recurrence of that appendix for $L-1$ steps.
Keep two consecutive values of each of $\Delta,\Gamma$ and the
running product $U_i=\prod_{j=0}^i w_j$.  Remember any
$\Delta_i\le0$ at $1\le i<L$ as a permanent failure.  Take one
more step for $\Delta_L$ only.  For overlap $t=a/v$ pass just if
there was no failure and
\[
 \Gamma_{L-1}>0,\qquad
 (a U_{L-1})^2<v^2\Gamma_{L-1}\Delta_L .
\]
Indeed the successive interior pivots are
$\Delta_i/(C\Delta_{i-1})$ until failure.  If none fails, the endpoint
diagonals and unsigned coupling before the overlap factor have
common positive denominator $C\Delta_{L-1}$ and numerators
$\Gamma_{L-1},\Delta_L,U_{L-1}$, respectively.  These comparisons
are precisely the strict Schur conditions; equality fails.

Put $M=\max(1,\max_i\abs{z_i},\max_i\abs{w_i})$.  For either
sequence the update is $f_i=z_i f_{i-1}-w_{i-1}^2 f_{i-2}$.
From initial pairs $(0,1)$ and $(1,z_0)$ at indices $-1,0$,
induction bounds $\abs{\Delta_i}$ by $(2M)^i$ and
$\abs{\Gamma_i},\abs{U_i}$ by $(2M)^{i+1}$ for $i\ge0$ where
defined.  The two recurrence terms use at most $1/2$ and $1/4$
of the next bound.  This holds even after failure.  The recurrence
and final comparisons use integers of $O((L+1)(1+\ell(M)))$ bits
since the overlaps are fixed rationals.  No loop runs to the value
of a minor.

For $h\ge2$ use $t_Y=2041/2500$ on the upper path and
$t_N=2887/5000$ on the lower.  In each case start with grid
indices $0,4096$.  The upper search checks zero first, returning
zero if it fails.  Here zero passes in both tests.  Test the midpoint,
replacing the left bound on a pass and the right on a failure.
By the endpoint tests in \S\ref{sub:grid} and monotonicity in
\S\ref{sub:schur}, twelve halvings give adjacent passing and failing
indices.  Take the upper search's right index $k_Y$
and the lower search's left index $k_N$.  At $h=1$ set $k_Y=0$
without testing $t_Y=1$; use $t_N=0$ and fourteen halvings of
$[0,16384]$ to get $k_N=9612$ (\S\ref{sub:small-grid}).  The lower
index is always positive.  Compute
\[
 A_0=\frac{\min(19/50,k_Y/4096)}{D},\qquad
 B_0=\left(\frac{4096D}{k_N}+\alpha^{-1}+C_{\rm res}\right)^{-1}.
\]
Only the indices survive from the tests.  Both thresholds thus have
height $O(N^2H^2)$ regardless of the sizes of the intermediate minors.

\Needspace{9\baselineskip}
\subsection{Ordered matrix-unit words}
We specify the expansion because changing the order of commuting
factors can change the printed addresses.  Use $E_{uv}=\ket{u}\bra{v}$
on a named bit, $P_a^x=E_{aa}^x$, $n_u=P_1^u$ and the empty product
for $\id$.  Concatenate sums in written order.  Distribute products
with the left word outermost, concatenating factors without
cancellation.  An adjoint conjugates coefficients, reverses each
word and transposes its units;
it does not reverse the list of words.  Write
\[
 X=E_{01}+E_{10},\qquad Y=\mathrm i E_{10}-\mathrm i E_{01},\qquad
 \swap_{xy}=\sum_{u,v=0}^1 E^x_{uv}E^y_{vu}.
\]
Use lexicographic bit pairs and write a control on $x$ as
$P_0^x+P_1^x U$, first control outermost for Toffoli.  The rational
Hadamard and phase gates use their nonzero entries in row order.

For a switch with mark $z$, sender $x$ and receiver $y$, abbreviate
$E_{uv,ab}=E^x_{ua}E^y_{vb}$.  With $\zeta=(1+\mathrm i)/2$ use
\[
 \mathsf B=E_{00,00}
   +\zeta(E_{01,01}+E_{10,01}+E_{01,10}-E_{10,10})+E_{11,11}.
\]
The three successive layers of a color take, respectively,
$\mathsf B^*$, $P_0^z+P_1^z(P_0^x-P_1^x)$ and $\mathsf B$.
In particular $\mathsf B^*$ puts the receiver before the sender in
each word.  For child $a=0,1$, take the switches in mark
order, starting at parent program offset $aE_b$.  Direct switches go
from parent data to child data.  The six shear steps go from parent
data through the two parent scratch arrays alternately, first array
first.  The two fold colors send $2i$ then $2i+1$ from the second
array to child slot $i$.

Program swaps put the parent first, pairing parent offset
$2E_b+aP_{b/2}+i$ with child slot $i$.  At $b=2$ append swaps
$2j,2j+1$ to the two switches in sublayer $j=0,1,2$ of the last
color, giving twelve width-four layers in all.  Otherwise put all
swaps in a last layer of width $u_b$, padding after the $P_{b/2}$
swaps with identities.  Thus the direct rows above the bottom give
$6(3b/4+1)$ layers of width $2b$ before the swaps; the large tables
give $144$ of width $4b$ then six of width $2b$.  Use these same
forward gate lists even for unload visits: it is the traversal that
runs backward.

\subsection{From signed pieces to records}
Use the prices of Appendix~\ref{sec:physical}, one per grouped piece,
not per word.  For a square of coordinates $(x_i,a_i,U_i)$ with
multiplier $\xi$, run through $i\le j$ in row order, writing
\[
 \xi a_i a_j \Lambda_{x_i x_j} U_i^* U_j,\qquad
 \Lambda_{xy}=E^x_{10} E^y_{01},
\]
appending the adjoint immediately when $i<j$.  Keep even the two
factors of $\Lambda_{xx}$.  Here $a_i$ is real and $U_i$ may be a
projection or a selector.  All groups below take consecutive entries,
including the last short group if any.

\emph{Centers.}  Make one pass over all visits.  At update $u$ take
the $r^2$ cross pieces in $(i,j)$ order.  For the gate $U_i$ assigned
to flag $A_i$, use its controlled form $\mathcal U_i$ from
Definition~\ref{def:center}:
\[
 \frac{n_u}{r^2} \mathcal U_i
 \left[4(\id-\swap_{A_i B_j})+\tfrac12 Y_{A_i}Y_{B_j}
         +\tfrac12\ind{i=j}\id\right]\mathcal U_i^* .
\]
Omit the last summand for $i\ne j$.  Then take
$n_uY_{B_i}Y_{B_j}/r^2$ for $i<j$ in lexicographic order.

\emph{Contacts.}  Restart the visit scan.  For each visit take the
empty end then the full end.  Use the adjacent ordinary site $o$ and
selector $W_e$: identity at a connector, $P_0^{p_t}$ at the parent,
$E_{0a}^{p_t}$ at the child.  For direction bit $\delta$ (one on
unload) these node neighbors are $v_{t+1,a+\delta}$ and
$v_{t,2\delta}$, respectively.  Let $z_i$ be the private mediator
of flag $i$ and $E_i$ the flag projection onto disagreement with
the end.  In order, take:
\begin{itemize}
\item One base square on $(o,b_*,W_e),(u,-1,\id)$ with multiplier
$1/(rb_*^2)$.  Append $\eta n_o P_1^{p_t}$ in this piece only at
the parent (empty end of the first layer).
\item One piece per flag $i$: take $\Lambda_{o z_i}W_e^*E_i/(rb_*^2)$
and its adjoint, then $-\Lambda_{u z_i}E_i/(rb_*^3)$ and its adjoint,
then $(\eta+b_*^4\alpha)n_oE_i$.
\item Again for each $i$, erase $i$ from the flag list and group the
rest by threes.  For each group take one piece, concatenating
$n_{z_i}(E_iE_j+\id/(2r-1))/(rb_*^4)$ in group order $j$.
\end{itemize}

\emph{Trees and gates.}  Take the input tree before the output tree,
parents in address order by length then lexicographically.  For
parent $x$ and child $y_a$, use leaf program bit $z$ indexed by the
parent address length.  For $a=0$ then $1$ take the square on
$(x,1,P_a^z),(y_a,-1,P_a^z)$ followed by $n_{y_a}P_{1-a}^z$.
Combine both branches in one piece scaled by $1/8$.
Then take the $64$ codes in order, one square per code with multiplier
$1/8$, output leaf $(y,1,\id)$ first, input leaf $(x,-1,U)$ second,
where $U$ is its menu action.

\emph{Pins and star.}  At $v_{h,0}$ then $v_{h,2}$ group the entire
control list by fours, root occupation before each control's projection
onto one, at rate $\eta$.  Next take individual initial work tests
at rate $\gamma$, start occupation before each incorrect-bit projection.
Scan retained tags in rank order, omitting free tags; blank root data
only beyond all survivors.  Pin the root program in order, blank its
scratch, then blank the lower banks in site order.  Take unit rejection
with end occupation first and the zero projection at the retained
output rank second.  Next take $cP_0^{m_*}$.  Finally erase $m_*$
from the stage list and group the remainder by fours.  For each group
concatenate $d n_{m_*}n_i$ then $-c n_i$ for each member $i$.
At height one this puts site two before site one in the first group,
giving precisely the example in the output format.

These are scans over stored visits, not over ancestor prefixes.
Each visit uses $O(r^2)$ iterations for its pieces; the remaining
families use $O(1+q)$ pieces.  The lists of gates and names can be
rescanned at each iteration.  The word count per piece is bounded
independently of all widths.  Indeed a switch gate has at most six
words, hence $\mathcal U_i$ at most seven.  The cross bracket has at most
$5+4+1=10$, giving at most $490$ in the dressed piece.  Each square
has two coordinates with at most four words each, hence at most
$4\cdot4^2$ words including adjoints.  Even two such squares and two
pins fit the same $490$ bound; the other groups have at most eight
words.  Each word has bounded length.  Prices and complex coefficients
take a bounded number of rational operations on the short gate,
width and rate fields, so have height $O(H)$ componentwise.

\emph{Replication.}  Count the $s$ pieces and sum their prices.  The
price sum has height $O(sH)$ by repeated cross multiplication.  Compute
\[
 \begin{gathered}
 W=H+\ceil{\sum_i w_i},\qquad \lambda=\max(8,s/W),\\
 k_i=\ceil{\lambda w_i},\qquad m=\sum_i k_i,\qquad Z=m/\lambda .
 \end{gathered}
\]
By Lemma~\ref{lem:prices} and Appendix~\ref{sec:physical},
$W=O(H)$ and $1\le s\le m<2s$, with $m=O(N^2H^2)$.  Thus $W,\lambda$,
$m,Z$ and every $k_i$ have height $O(H)$, and $1\le k_i\le m$ lets
us count copies by tallies.  In list order form $k_i$ consecutive copies
of $(\id+\lambda B_i/k_i)/2$.  The prepended empty word contributes
no site, and scaling leaves the words in place, so the support scan
agrees exactly with that on the signed piece.

Even a word whose product vanishes contributes to the support scan.
To evaluate an entry, start each word at the column and apply its factors
from right to left.  The unit $E_{uv}$ kills just this word if the
named bit differs from $v$, otherwise replacing it by $u$.
Sum coefficients exactly for words reaching the row.  This implements
matrix multiplication on the declared support of at most five bits,
with component heights $O(H)$.
The coefficient sum has this height because it has at most $491$
summands.  Distinct names give distinct addresses by the register
list, and the added empty word contributes $1/2$ precisely on the
diagonal.
Thus resolving before replication or after it gives identical ordered
tables, including repetitions.

Use the same $m$ in $Z$ for both $A=1/2+A_0/(2Z)$ and
$B=1/2+B_0/(2Z)$.  Their heights are $O(N^2H^2)$.
To write a positive field reverse the working digits and prefix the
length marks and separator.  Since
\[
 \abs{\rho(a/v)}=2\bigl(\ell(\abs{a}+1)+\ell(v)\bigr)+3
 \le 4\nu(a/v)+9,
\]
the header and each check cost $O(H)$ bits, including site numbers:
$q=O(NH)$ and each table has at most $4^5$ entries.  The endpoints
are written once only, giving
\[
 O(H+mH+N^2H^2)=O(N^2H^3)
\]
bits in all.  Each table scan and arithmetic loop uses polynomial
space and polynomially many iterations in $\inlen$.  No large numerator
or denominator becomes a tally.  Thus on every input frame $[x]$ the
three-stack program returns a single frame $[b\,y]$, where $b$ is
the saved header bit and $y$ the selected output word.  Its cost is at
most $c_0(1+\inlen)^{a_0}$ stack operations for fixed integers $c_0>0$,
$a_0\ge0$.

\Needspace{10\baselineskip}
\subsection{The monitored run}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:printer}]
Each stack occupies one register, top bit least significant.  Implicit
high zeros agree with the empty-stack convention.  A push doubles
and optionally increments, a pop halves, and a test reads parity.

Between logical operations the fourth register stores $2r+1$ for
logical value $r$, initially zero.  A parity branch on the marked
register always jumps.  Halving exposes $r$ before an instruction or
test; doubling and incrementing restore the mark on either continuing
branch.  We use this convention throughout setup and simulation.

To prepare the stack allowance in the fourth register, start with
$c_0$ ones.  In each of $a_0$ rounds copy the register, clear it and, for
each old one, scan from zero through the first end signal, appending
one per read.  The other two registers hold the cursor and read value;
halving the latter detects the end.  This multiplies the length by
$1+\inlen$.

Reset the cursor.  Test for end as above, rereading each actual bit.
Push marker then bit onto a temporary register initially one, then
reverse into a zero register until only the sentinel
one remains (a halved copy tests zero).  Clear the temporary registers.
An implicit zero ends the frame.

Each stack action or test checks for a nonzero allowance and consumes
one digit.  The bound prevents exhaustion, and each stack step costs
boundedly many fetches.

Shift off the first marker of the result.  Branch on the exposed bit
to two copies of the output routine.  Place the fall-through (false)
arm and its halt before the true arm.  Only the true arm starts at the
checkpoint.  Both drop the bit, then while the marker is one,
drop it, emit the payload bit and drop that bit.  Each halts at the
zero marker.  The whole program is store-free.  Only the bounded header
governs the latch: a bad operand after a good header still takes the
true branch and prints the malformed record.  An empty input takes
the false branch and prints the same record.

Setup, loading, computation, output and halt thus take polynomially
many fetches $t$.  Per fetch the maximum register length grows by at most
two and output length by at most one.  With no heap entries and fixed
code including both arms, total work is $O(t(1+\inlen+t)^2)$, covered
by a single $C_0(1+\inlen)^a$ with fixed integers $C_0>0$, $a\ge0$.  This pays
for every prefix of the run and bounds the fetch count, so neither clock
can stop it early.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Proof of Theorem~\ref{thm:main}}\label{proof:main}

\begin{proof}
Fix the searches and orders above for all inputs.
Lemmas~\ref{lem:routing} and~\ref{lem:compiler} give the program
used in the walk, and Proposition~\ref{prop:printer} gives one
monitored machine printing the corresponding checks and thresholds.
For each signed piece, $\lambda\norm{B_i}\le k_i$ by
Lemma~\ref{lem:prices}.  The pieces are Hermitian, so every copy
is a positive contraction on at most five qubits.  Summing the $k_i$
copies cancels $k_i$ in the signed part.  Appendix~\ref{sec:physical}
therefore gives exactly
the mean in~\eqref{eq:printed}, with the half-identity paid inside
each check.  Proposition~\ref{prop:yes} gives the YES vector and
Lemmas~\ref{lem:boundary} and~\ref{lem:sectors} give the NO bound
on every unit vector.  Theorem~\ref{thm:ceiling} concerns the minimum
for this same list, with no promise.

By Appendix~\ref{app:profiles},
$0\le A_0<B_0<c\le77/(32D)$ and $B_0-A_0>17/(50D)$.
Since $D\ge120T_0^2$, $T_0\ge48$ and $Z\ge W\ge H\ge1$, this gives
$0\le A<B\le1$ and
\[
 \frac{17}{100DZ}<B-A<\frac{77}{64DZ}.
\]
In particular $N=1,2$ both use the height-one counts of
\S\ref{sub:small-costs}, proved in Appendix~\ref{sec:physical},
including the maximum incidence $568$.
With $Z=960-f/4$ and $k_N=9612$ the endpoints reduce to
$A=1/2$ and $B=1/2+7209/(10282669184Z)$.

\emph{One constant for all sizes.}
Write $G=N^2H^5$.  Since $N\le n\le2N$ and $H\le h+1\le2H$,
\S\ref{proof:widths}, \S\ref{sub:footprint} and
Lemma~\ref{lem:prices} give
\[
 \begin{aligned}
 48NH^2&\le S\le65600NH^2, & 90NH^2&\le R\le64000NH^2,\\
 H&\le Z<21444H, & T_0&\le3136NH .
 \end{aligned}
\]
Thus $4320G\le DZ\le 90\,030\,489\,600\,000G$, so
$10^{-15}<G(B-A)<1$.  Also $Q_2\le T_0^2$ and
$9m<2(76Q_2+128T_0^2)$ give $m<46T_0^2$.
The register formula, $D_{\rm work}\le2T_0+10$ and $4J\le T_0$
give $q\le264+22T_0$.  In particular $10^{15}$ suffices as the
upper constant for both $m/(N^2H^2)$ and $q/(NH)$.

At a widest layer one update site occurs in all $r_*^2$ cross
pieces of its visit, each copied at least once.  For $h=1$,
$r_*=4\ge NH$; otherwise $r_*\ge4n(h+1)\ge NH$ by
\S\ref{proof:widths}.  Hence the maximum incidence is between
$N^2H^2$ and $m$.  Take $C$ to be the larger of $10^{15}$ and
an integer upper constant for output length in
Proposition~\ref{prop:printer}.  This one choice covers both
occurrence bounds, the incidence lower bound, qubits, bits and
both gap bounds, starting at $N=1$.

\emph{Comparison with the unary clock.}
Now $N\ge2$ gives $h+1=H$, so the sharper bounds in
\S\ref{sub:footprint} are $S\le8200nH^2$ and $R\le8000nH^2$.
Set $C_{\rm u}=100\cdot4\cdot8200\cdot8000\cdot21444$.
On each full dyadic interval $2^k\le N<2^{k+1}$ with $k\ge69$,
$H\le k+2$, whence
\[
 120N^3(B-A)>\frac{17\cdot120N}{C_{\rm u} H^5}
 \ge \frac{17\cdot120\cdot2^k}{C_{\rm u}(k+2)^5}=:y_k .
\]
At $k=69$ the numerator exceeds the denominator by
$188\,980\,629\,249\,132\,969\,492\,480$.  For $k\ge69$,
$((k+4)/(k+2))^5\le(73/71)^5<2$, so $y_{k+1}>y_k$ and
$y_{k+2}>2y_k$.  Thus $B-A>1/(120N^3)$ for all $N\ge2^{69}$.
This beats the unshifted guarantee in \S\ref{app:unary} because
$T_{\rm c}\ge N$ and $m_0\ge2T_{\rm c}$.

Finally, given any integer $a\ge0$, take $N\ge2^{69+2(a+7)}$.
Then $y_k>2^{a+7}>120a$, using $2^a>a$.  Consequently
$N^3(B-A)>a$ for every verifier at or above this cutoff.  Rounding
a fixed real factor up to a nonnegative integer suffices as well.
\end{proof}

\Needspace{25\baselineskip}
\bibliographystyle{amsalpha}
\bibliography{references}
\end{document}